\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Clustering of zeta a-points at extreme values}
\newcommand{\TitleLines}{Clustering of zeta $a$-points at extreme values}
\newcommand{\ShortTitle}{Clustering of zeta $a$-points at extreme values}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\N}{\mathbb N}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\usepackage{tikz}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,d}
\newcommand{\area}{\,dA}

\newcommand{\cL}{\mathcal L}

\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}

\newcommand{\cF}{\mathcal F}
\newcommand{\disk}{\mathbb D}

\newcommand{\Arg}{\operatorname{Arg}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\grad}{\nabla}

\newcommand{\Gau}{\mathcal N}

\newcommand{\Ft}{\widetilde F}
\newcommand{\rap}{O_{\mathrm{rap}}}
\newcommand{\hF}{\mathfrak r_h}

\begin{document}
\frontmatterRMF
\begin{abstract}
Does a close pair of solutions of $\zeta(w)=a$ force
a nearby zero of $\zeta'$? When $|\log|a||$ grows,
two different configurations compete. A small change
in the allowed distance can take the proportion of pairs
with a nearby critical point from nearly one to nearly zero.

Fix $1/2<s<1$. Count solutions in a vertical strip with
left edge $s$, at heights between $Y$ and $2Y$, having
at least $m-1$ other solutions within distance $h$. Write
$|\log|a||=D^{1-s}/(\log D)^m$, with $D\to\infty$.
For $h=cD^{s-1}$, with $c$ in a compact subinterval of
$(0,\infty)$, we give the leading exponential rate,
an asymptotic equivalent and a logistic transition
between the two configurations, in explicit ranges of $D$.
For pairs the equivalent holds for $D=o((\log Y)^s)$.
We also treat smaller radii under a condition involving $h$.
The first correction to the transition radius changes
sign at a unique abscissa $1/2<s_m<3/4$. We find a second
logistic transition as the abscissa passes near $s_m$
and show that $s_m-1/2\sim1/(4\log m)$ as $m\to\infty$.

In the first configuration all the solutions use one
value of the logarithm. When $Dh\to\infty$, the neighbours
concentrate near the left edge of the disc. Their tangent
coordinates have the eigenvalue law of a Gaussian unitary
ensemble. We describe the intervening critical points
and a common Gaussian fluctuation in their positions.
In the second configuration the logarithm crosses
several levels spaced by $2\pi\ii$. The solutions are
nearly equally spaced, and there is no critical point
at this scale. We prove the laws first for random Euler
products and transfer them to height by a local comparison
of measures on rare events.

We also count zeros of $\zeta'$ where the nonzero value
of $\zeta$ is extremely large or small. For $D$ a sufficiently
small fixed multiple of $\log Y$, at $Y^{1-o(1)}$ simple
critical points in the strip, $\log|\zeta|$ is within
$O(D^{-s})$ of $\pm D^{1-s}/(\log D)^2$, for either sign.
The phase can be prescribed to the same accuracy.
\end{abstract}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\small\linespread{.98}\selectfont
\tableofcontents
\endgroup

\section*{Which estimate applies?}
For $\zeta$ at heights $Y$ to $2Y$, put $L=\log Y$.
Fix $1/2<s<1$ and an integer $m\ge2$. Write
\[
  |\log|a||=\frac{D^{1-s}}{(\log D)^m},\qquad
     D\to\infty,\qquad h=cD^{s-1}.
\]
Take $c$ in a compact subset of $(0,\infty)$. Count
a solution of $\zeta(w)=a$ in the strip with left edge
$s$ if at least $m-1$ other solutions lie within distance
$h$, counting multiplicities. Split the count by
\eqref{eq:test}. The flat class typically uses one
logarithm of $a$ and the rotating class uses several.
Here are sufficient conditions for each precision.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Where & Condition in height \\
\midrule
Both exponential rates & \eqref{eq:costs} &
    $D\le\kappa L$, $D^{(m-1)(1-s)}\le\kappa L^s$ \\
Rotating equivalent & \eqref{eq:Rot} &
    $D=o(L)$ \\
Flat equivalent & \eqref{eq:S} &
    $D^{m-1-s(m-2)/2}=o(L^s)$ \\
Transition in the radius & \eqref{eq:logistic} &
    $D^{m-1-s(m-2)/2}=o(L^s)$ \\
Critical values, $m=2$ & \eqref{eq:critcost} &
    $D\le\kappa L$ \\
\bottomrule
\end{tabular}
\end{center}
Here $\kappa$ is sufficiently small and fixed.
For pairs the rate conditions reduce to $D\le\kappa L$
after decreasing $\kappa$, while both equivalents hold
if $D=o(L^s)$. The last row counts zeros of $\zeta'$
directly and uses no radius.

For smaller radii use \eqref{eq:sharp}.
For shorter intervals start with Section~\ref{sec:intervals}.
For the random Euler product the counts are expectations
and the height conditions drop out.
\newpage
\section{Can two nearby solutions miss every critical point?}
\label{sec:pairs}

Let $a$ be large and positive. Find a solution $w$ of
$\zeta(w)=a$ in
\[
      \tfrac34\le\Re w\le\tfrac78,\qquad Y<\Im w\le2Y,
\]
and suppose that there is a second solution within
distance $h$. If $w$ is chosen uniformly among solutions
with this property, how likely is it that the same disc contains
a zero of $\zeta'$? Only $w$ has to lie in the rectangle.

A quadratic approximation suggests a critical point near
the midpoint. There is another possibility. Suppose we can
write $\zeta=\exp g$ throughout the disc. For the second
solution $w+hu$ we have
\begin{equation}\label{eq:period}
                 g(w+hu)-g(w)=2\pi\ii k,\qquad k\in\Z .
\end{equation}
If $k=0$, the quadratic picture can still work. But the
linear function $g(w+hZ)=g(w)-2\pi\ii Z$ gives two
neighbours on the circle and has no critical point anywhere.
An exact pair of ties is unstable. A small quadratic term in
$g$ can move one neighbour inside and the other outside
the disc.

\begin{thm}[A change in the number of critical points]
\label{thm:pairs}
Take $D\to\infty$, $D=o((\log Y)^{3/4})$, and put
\[
       a=\exp\!\left(\frac{D^{1/4}}{(\log D)^2}\right),
       \qquad h=cD^{-1/4},\qquad N=D/\log D .
\]
Let $B_Y(c)$ be the number of eligible starting points above,
with multiplicities. For fixed $c>0$,
\begin{equation}\label{eq:example}
   B_Y(c)=Y\exp\!\left(-N\left[
        \min\{C_2,C_1(2\pi/c)^4\}+o(1)\right]\right).
\end{equation}
Here $C_1,C_2>0$ are given by \eqref{eq:dual} at $s=3/4$.
Write $c_*=2\pi(C_1/C_2)^{1/4}$. With probability
tending to one the selected disc contains exactly two
solutions of $\zeta=a$, both simple.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $0<c\le c_*$ the other solution is at $w-h+o(h)$.
There is exactly one critical point in the disc, at
$w-h/2+o(h)$.
\item For $c>c_*$ the other solution is at $w-h+o(h)$.
For any fixed $B>0$ there is no critical point within
distance $Bh$ of $w$.
\end{enumerate}
There is a centre $c_D\to c_*$ such that for fixed $x\in\R$,
at $c=c_D+c_*x/(4C_2N)$ the probability of a critical
point in the disc tends to $1/(1+\e^x)$.
\end{thm}

The small exponent in the hypothesis on $D$ still allows
the density in \eqref{eq:example} to be much smaller than
any negative power of $\log Y$. The logarithmic estimate
itself holds up to $D\le\kappa\log Y$ for sufficiently
small fixed $\kappa>0$ depending on $c$. Obtaining
the transition probability requires keeping much more
than the leading exponential rate. Replacing $c_D$ by $c_*$ in the last assertion gives
a different answer. At $c_*$ the two leading costs
agree, but their first corrections already force the
critical point to be present with high probability.
Section~\ref{sec:threequarters} proves the needed sign
without numerical estimates.

\subsection{The two local calculations}

Put $R=\log D$ and first imagine that $g$ returns to the
same logarithm. If the two solutions have scaled separation
$u$, the model
\[
        g(w+hZ)-g(w)=-\tfrac12 D^{1/4}h^2 Z(Z-u)
\]
gives a critical point at $u/2$. Its oscillation on the
disc tends to zero. In particular $h|\zeta'(w)/a|\to0$.
Why should $u$ be close to $-1$? There is a large cost
for imposing an extreme value further to the right.
In Section~\ref{sec:flat} we compute the first variation
of the cost. Moving just one member of a pair to the left
by $h$ saves about half the cost saved by moving both.
In the present example that saving tends to infinity.

For a change of logarithm write the first two terms of
the increment as $A_1Z+A_2 Z^2$. When
$|A_1|\asymp1$ and $A_2$ is small, solving for the two
neighbours gives
\[
   u_\pm=\frac{\pm2\pi\ii}{A_1}
             \left(1\mp\frac{2\pi\ii A_2}{A_1^2}
                             +O(|A_2|^2)\right)
\]
for the quadratic model. The cost favours the smallest
possible $|A_1|$, which is $2\pi+o(1)$.
If $A_2/A_1^2$ is approximately $1/(2g(w))$ and $g(w)$
is large and nearly imaginary, the two distances split
at relative order $1/|g(w)|$. This is much larger than the
typical margin to the circle for the closer neighbour.
Here $h|\zeta'(w)/a|\to2\pi$. We will prove the two
approximations, determine how often each occurs and use
the derivative as a test that requires no choice of logarithm.

The first calculation also suggests a way to find
extreme values at zeros of $\zeta'$. At the critical
point near the midpoint the change in $g$ from the
start is small. Theorem~\ref{thm:criticalvalues}
makes this use of the double constraint precise,
giving a frequency even when the phase is prescribed
to a shrinking tolerance.

\section{The count and the range of heights}\label{sec:problem}

Fix $1/2<s<1$, $0<b\le\infty$, $\alpha>0$ and
an integer $m\ge2$. Put
\[
           n=m-1,\qquad l=\lfloor m/2\rfloor,
              \qquad d=m(m+1)-2 .
\]
We use planar Lebesgue measure $dA$ and the closed unit
disc $\disk$. Let $a\in\C\setminus\{0\}$ vary with
\[
     t=\log |a|,\qquad T=|t|\to\infty,\qquad
     e=t/T,\qquad \phi=\Arg a\in(-\pi,\pi] .
\]
Thus large and small values are included. We distinguish
$e=\pm1$ from the base $\e$ of natural logarithms.

\subsection{What is counted}
For a holomorphic function $F$, a start is an index of a
solution $F(w)=a$ with
\begin{equation}\label{eq:strip}
       s\le\Re w\le s+b,\qquad U<\Im w\le U+Y.
\end{equation}
It qualifies if there are at least $m$ indices of solutions
in $|v-w|\le h$, including the chosen index. Indices at a
multiple point are counted separately throughout. There is
no restriction \eqref{eq:strip} on the other indices.
Divide the qualifying starts into two classes,
\begin{equation}\label{eq:test}
  \begin{array}{ll}
    \text{flat}      & h|F'(w)/a|\le\pi,\\
    \text{rotating}  & h|F'(w)/a|>\pi .
  \end{array}
\end{equation}
The terms refer to the behaviour of a local logarithm,
explained by Proposition~\ref{prop:geometry} below. Count
a start just once in its class however many choices of
neighbours it has. Write $\rho_{\rm f},\rho_{\rm r}$ for
these counts per unit height and
$\rho=\rho_{\rm f}+\rho_{\rm r}$.

We use the following two conventions for averages and
for the law seen from a start.

\begin{enumerate}[label=\textup{(\Alph*)}]
\item\label{case:torus} For independent random variables
$(U_p)_p$ uniform on the unit circle, indexed by the primes,
take
\begin{equation}\label{eq:model}
          F=G=\exp g,\qquad
          g(w)=\alpha\sum_p\sum_{k\ge1}
                          \frac{U_p^k}{k p^{kw}},
                    \qquad \Re w>1/2 .
\end{equation}
The series converges almost surely locally uniformly.
Indeed the higher powers converge absolutely. On a compact
rectangle with a margin, the first powers have summable
expected squared norms in the space of square integrable
holomorphic functions on the larger rectangle. Use the
martingale maximal inequality there and subaveraging on
the smaller rectangle, then a countable exhaustion.
Equivalently one can apply the scalar maximal inequality
at each point before integrating. The law is stationary
under vertical translation. Take expectations of the
counts over a unit height interval. For a test of a start
divide the expected sum by the expected count of its class.

\item\label{case:height} For $F=\zeta$ take $\alpha=1$ and
use the actual counts divided by $Y$. Choose a start
uniformly among the indices of its class. We give the
same results for the sections
\begin{equation}\label{eq:section}
    F(w)=\sum_{j\le X}\frac{d_\alpha(j)f(j)}{j^w},
  \quad \zeta(w)^\alpha=\sum_{j\ge1}\frac{d_\alpha(j)}{j^w}
                         \quad(\Re w>1),
\end{equation}
where $f$ is completely multiplicative, $|f|=1$, with
arbitrary phases, and the power is positive on the real
axis to the right of one. We also include the exponential
of the sum in \eqref{eq:model} with $U_p=f(p)$, restricted
to $p^k\le Y^\delta$, for any fixed $0<\delta<1/2$.
\end{enumerate}

The laws in \ref{case:torus} concern expected counts.
They do not require any assertion about a worst interval
on one random trajectory. All the estimates in
\ref{case:height} are uniform in the allowed interval
and phases.

\subsection{Intervals}\label{sec:intervals}

For \eqref{eq:section} let $X,Y\to\infty$,
$Y\ge X^{2(1-s)+\eps}$ and $X\ge Y^\eps$ for fixed
$\eps>0$. The origin $U$ is arbitrary, also for the
truncated exponential. For $\zeta$ put $Y\to\infty$,
$Y\le U$. The reader interested only in $Y=U$ can use
the direct argument in Section~\ref{sec:criterion}.
More generally any of the following suffices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{case:bw} $Y\ge U^{2\nu(1-s)+\eps}$ with
$\nu=1273/4053$ and fixed $\eps>0$.
\item\label{case:lh} Under the Lindel\"of hypothesis,
$Y\ge U^\eps$ for fixed $\eps>0$.
\item\label{case:rh} Under the Riemann hypothesis,
$Y\ge(\log U)^B$ for fixed $B>4(1-s)/(2s-1)$.
\item\label{case:almost} For $V\to\infty$ and
$Y_{\min}\to\infty$, $Y_{\min}\le V$, all
$Y_{\min}\le Y\le V$ and $V\le U\le 2V$ outside
one exceptional set of origins of measure
$O(VY_{\min}^{-\delta_0})$ for some $\delta_0>0$
depending only on $s$. This set is independent of
$Y$, the target and the radius.
\end{enumerate}
These are the intervals of
\cite[Theorem~3.4 and Sections~36--37]{PoulyMax}.
In using \ref{case:lh} and \ref{case:rh} we keep the
analytic hypotheses explicit.

\subsection{Parameters and precision}\label{sec:precision}

Define $D$ by the \emph{large} solution of
\begin{equation}\label{eq:scales}
 \begin{aligned}
   T&=\frac{\alpha D^{1-s}}{R^m}, &R&=\log D, &N&=\frac D R,\\
   q&=\alpha D^{-s},& H&=qN=TR^{m-1}, &\Omega&=q\sqrt N .
 \end{aligned}
\end{equation}
The two scales for the radius that enter the count are
\begin{equation}\label{eq:radii}
         h\asymp D^{-1},\qquad h\asymp(RH)^{-1}.
\end{equation}
The first measures the effect of the edge of the strip.
At the second a new mechanism becomes competitive.
Throughout,
\[
          0<h,\qquad c=h RH=\alpha h D^{1-s}\le C
\]
for a fixed constant $C$. We allow $c\to0$. All
statements are uniform in $\phi$ and the sign $e$.
For an assertion about rotating starts separately we
require $c$ bounded away from zero.

In \ref{case:torus} there is no further condition.
In \ref{case:height} write $L=\log Y$. For asymptotic
equivalents and limiting laws we assume
\begin{equation}\label{eq:sharp}
          L^s \hF\longrightarrow\infty,\qquad
                 \hF=\frac{RH h^m}{(1+Dh)^{m/2}} .
\end{equation}
This condition is sufficient. We do not assert its
necessity. The quantity $\hF$ measures how much one can
perturb the function while resolving the shape of the
group. When $c\asymp1$, \eqref{eq:sharp} says
\begin{equation}\label{eq:sharpcritical}
                 D^{m-1-s(m-2)/2}=o(L^s).
\end{equation}
For the rotating class alone it suffices that $D=o(L)$.
For both leading exponential rates at $c\asymp1$
we first use
\begin{equation}\label{eq:weak}
                  D=o(L),\qquad D^{(m-1)(1-s)}=o(L^s).
\end{equation}
We then reach, for the rates, the larger range
\begin{equation}\label{eq:frac}
       D\le\kappa L,\qquad D^{(m-1)(1-s)}\le\kappa L^s
\end{equation}
for a sufficiently small fixed $\kappa>0$. It may depend
on $s,b,m,\alpha$, the compact range of $c$ and the
fixed interval parameters. When $s\ge1-1/m$ one
can impose just $D\le\kappa L$, reducing $\kappa$
if necessary. Indeed the second ratio is then at most
$(D/L)^{(m-1)(1-s)}$ for $L\ge1$. In the earlier
conditions all comparisons to zero and infinity may
be arbitrarily slow.

\section{Costs and the change of mechanism}\label{sec:price}

The constants are defined by an optimization with just $m$
real coefficients. To see why a polynomial enters, consider a
prime near $D$ and write $x=\log(D/p)$. Differentiation
multiplies its first harmonic by $-\log p$. The operation
$\partial+R$ multiplies it by $x$, so successive applications
give a basis that stays independent on primes comparable
to $D$. If $g(w)=z$ and $g',\ldots,g^{(n)}$ vanish, the same
operations give $R^j z$ for $0\le j\le n$. The last has
size $H$ when $|z|=T$. This is the reason for the power
$R^m$ in \eqref{eq:scales}.

\subsection{The constants}

Put
\begin{equation}\label{eq:bessel}
     f_0(v)=\log I_0(v),\qquad
     I_0(v)=\frac1{2\pi}\int_{-\pi}^{\pi}
                      \exp(v\cos u)\dd u .
\end{equation}
For $P(x)=\sum_{j=0}^{k-1}P_jx^j$ define
\begin{align}
  \cF(P)&=\int_\R \e^{-x} f_0(\e^{sx}|P(x)|)\dd x,
                                                     \label{eq:functional}\\
  C_k&=\max_{P\in\R^k}\{P_{k-1}-\cF(P)\}
                  =(1-s)\beta_k .                    \label{eq:dual}
\end{align}
Here $\beta_k$ is the leading coefficient of the unique
maximizer of degree $k-1$. We prove these facts in
Section~\ref{sec:optimize}. The constants depend only on $s$
and $k$. For a pair the polynomial of degree one has
opposite signs on the two sides of a single real number.
This is how a large value with small derivative is
produced by the prime phases.

\begin{thm}[Exponential rates]\label{thm:price}
Assume $c$ stays in a compact subset of $(0,\infty)$,
and in height assume \eqref{eq:frac}. Then
\begin{equation}\label{eq:costs}
  -\frac{\log\rho_{\rm f}}{N}=C_m+o(1),\qquad
  -\frac{\log\rho_{\rm r}}{N}=
             C_1\left(\frac{2\pi l}c\right)^{1/(1-s)}+o(1).
\end{equation}
In particular $-N^{-1}\log\rho$ is the smaller of the
two main terms up to $o(1)$. The change of mechanism
is at
\begin{equation}\label{eq:cstar}
             c_*=2\pi l\,(\beta_1/\beta_m)^{1-s}.
\end{equation}
For the rotating rate alone, $D\le\kappa L$ suffices
in height for sufficiently small fixed $\kappa>0$.
\end{thm}

\subsection{Relative estimates}

The rates leave out effects large enough to change a
predicted count by an unbounded factor. For example, the
choice of $k$ in \eqref{eq:period} leaves a lattice of possible
values for $\Im g(w)$. Typically a single one dominates
within each sign of $\Im g(w)$, but two can have comparable
weights.

\begin{thm}[Relative counts]\label{thm:sharp}
In the ranges of Section~\ref{sec:precision}, with
\eqref{eq:sharp} in height,
\begin{align}
                  \rho_{\rm f}&\sim\cS,
                               &&0<c\le C,\label{eq:flatmain}\\
                  \rho_{\rm r}&\sim\cR,
                               &&c\asymp1.\label{eq:rotmain}
\end{align}
Here $\cS$ is given by \eqref{eq:S} and $\cR$ by
\eqref{eq:Rot}. They use, respectively, an optimization
in $m$ complex coefficients and one in just two.
If $c\to0$, $\rho_{\rm r}=o(\rho_{\rm f})$.
In \eqref{eq:rotmain} one needs only $D=o(L)$ in height.
With this last condition, $\rho\sim\cR$ also holds
whenever $c\ge c_*+\eps$ for fixed $\eps>0$.
\end{thm}

The formulas are the same for \ref{case:torus} and
\ref{case:height}. Their inputs are integrals and
convergent prime sums. They are useful even when a
low-order expansion of the exponent cannot locate the
dominant logarithm.

\begin{thm}[Transition]\label{thm:transition}
There is a centre $c_D$ depending on the target, $s$,
$\alpha$, $b$ and $m$, with $c_D\to c_*$, such that
for $x$ in any fixed bounded interval,
\begin{equation}\label{eq:logistic}
       c=c_D+\frac{c_* x}{\beta_m N}\quad\Longrightarrow\quad
       \frac{\rho_{\rm r}}{\rho}=\frac{1}{1+\e^{-x}}+o(1).
\end{equation}
In height assume \eqref{eq:sharpcritical}.
One may take any centre near $c_*$ giving equal expected
counts in the two classes in \ref{case:torus}. Equivalently
one can use $\cR/\cS=1+o(1)$ at the centre. All these choices
agree up to $o(1/N)$.

For fixed $s$ one has
\begin{equation}\label{eq:drift}
            \frac{c_D}{c_*}=1+\frac{\gamma_m(s)}{R}+o(R^{-1})
\end{equation}
with the continuous coefficient in \eqref{eq:gamma}. For
every fixed $m\ge2$,
\begin{align}
   \lim_{s\downarrow1/2}(2s-1)\gamma_m(s)
               &=-(n^2+n+1),\label{eq:left}\\
   \lim_{s\uparrow1}
    \frac{(1-s)\gamma_m(s)}{\log(1/(1-s))}
               &=(n+1)^2. \label{eq:right}
\end{align}
\end{thm}

Is there more than one sign change between these
limits? What happens at a zero of $\gamma_m$?
The answer to the second question requires one more
term in the cost.

\begin{thm}[The critical abscissa]\label{thm:criticalabscissa}
For each $m\ge2$ the derivative of $(1-s)\gamma_m(s)$
is strictly positive. Thus $\gamma_m$ has a unique zero
$s_m$ in $(1/2,1)$ and this zero is simple. In fact
$1/2<s_m<3/4$ for every $m\ge2$. There is
a strictly positive function $G_m$ given by
\eqref{eq:secondpositive} such that
\begin{equation}\label{eq:logdrift}
 \log(c_D/c_*)=\frac{\gamma_m(s)}R+
  \frac1{R^2}\left(G_m(s)+\frac{m+1-s}{1-s}\gamma_m(s)\right)
                         +o(R^{-2}).
\end{equation}
The expansion continues to every fixed order in $1/R$.
In the ranges of Theorem~\ref{thm:transition}, at
$c=c_*(s)$ the proportion of rotating starts tends
to one for fixed $s<s_m$ and to zero for fixed
$s\ge s_m$, including equality.
\end{thm}

In particular even at $s_m$ the displacement of the
centre is much larger than the width of the transition.
For orientation, numerical quadrature gives $s_2$ near
$0.56049$. No numerical value of a zero is used in
the proofs.

\subsection{Moving along the leading threshold}

A second experiment keeps $D$ fixed while comparing
different left edges $s$ of the strip. Keep $m,\alpha,b$,
the sign $e$ and the argument $\phi$ fixed. At every
abscissa adjust both the target and the radius by
\begin{equation}\label{eq:path}
    a(s)=\exp\!\left(e\,\frac{\alpha D^{1-s}}{R^m}
                                 +\ii\phi\right),\qquad
    h(s)=\frac{c_*(s)}{\alpha D^{1-s}} .
\end{equation}
We now cross the transition by varying $s$.

\begin{thm}[A second transition]\label{thm:path}
Along \eqref{eq:path} there are centres $s_{m,D}\to s_m$
of equality of the two expected counts in
\ref{case:torus}. They agree up to $o(R/N)$ and satisfy
\begin{equation}\label{eq:spath}
    s_{m,D}=s_m-\frac{G_m(s_m)}{\gamma_m'(s_m)R}
                                      +o(1/R).
\end{equation}
Again there is an expansion to every fixed order in $1/R$.
Uniformly for $x$ in compact intervals,
\begin{equation}\label{eq:secondwindow}
   s=s_{m,D}+\frac{xR}{\beta_m(s_m)\gamma_m'(s_m)N}
       \quad\Longrightarrow\quad
         \frac{\rho_{\rm r}}{\rho}=\frac1{1+\e^x}+o(1).
\end{equation}
In height impose \eqref{eq:sharpcritical} at the tested
abscissa and the conditions of Section~\ref{sec:intervals}
with fixed margins in a neighbourhood of $s_m$.
\end{thm}

The dependence of $s_m$ on $m$ is itself quite slow.
In Sections~\ref{sec:order}--\ref{sec:zeros} we prove
the following result about the constants alone.

\begin{thm}[Large orders]\label{thm:order}
Put $v=\log(m-1)$ and $B=\log v+\log2-1/2$.
As $m\to\infty$,
\begin{equation}\label{eq:orderlimit}
   \frac1{4(s_m-1/2)}
        =v+B+\frac{B+\pi^2/12}{v}
               +O\left(\frac{(\log v)^2}{v^2}\right).
\end{equation}
In particular $s_m-1/2\sim 1/(4\log m)$.
\end{thm}

Here $m$ varies only after the constants have been
defined. We do not claim count estimates uniform for
$m$ growing with $D$.

\section{Neighbours and critical points}\label{sec:laws}

Use the sampling conventions of Section~\ref{sec:problem},
and assume \eqref{eq:sharp} in height except where noted.
In each class we sample only qualifying starts, with
the normalization for that class. A mixture uses
the two class counts as weights.
The local variable at the start $w$ is $Z$, so a
neighbour $w_j$ has coordinate $u_j=(w_j-w)/h$. Order
the neighbours uniformly when a symmetric density is given.
The assertions on sampled starts concern events of probability
tending to one or convergence in distribution. Variables
that require simple points or a local logarithm can be
filled in arbitrarily on the exceptional event. In height
we take the local logarithm by continuation from the
right on a rectangle free of zeros, with the normalization
specified in Section~\ref{sec:criterion}.

\subsection{One logarithm}

Write
\begin{equation}\label{eq:A}
   A=\frac{\beta_m Dh}{m},\qquad
   \Delta(z_0,\ldots,z_k)=\prod_{0\le i<j\le k}(z_j-z_i).
\end{equation}

\begin{thm}[Flat starts]\label{thm:flatshape}
For a flat start the disc contains exactly $m$ solutions
of $F=a$, all simple, with probability tending to one.
They use the same logarithm $z=t+\ii y$ of $a$. The depth
$\beta_m D(\Re w-s)$ converges to an exponential of mean
one. The neighbours have the following laws, asymptotically
independent of the depth.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $A$ stays bounded, use on $\disk^n$ the density
proportional to
\begin{equation}\label{eq:disklaw}
          |\Delta(0,u_1,\ldots,u_n)|^2
                     \exp\!\left(-A\sum_{j=1}^n\Re u_j\right)
\end{equation}
with respect to planar area in each coordinate. The error
against any bounded continuous test tends to zero.
\item If $A\to\infty$, let $u_*=-\e^{\ii\vartheta_h(y)}$
be the minimizing direction in \eqref{eq:optangle}.
It tends to $-1$. Write
\begin{equation}\label{eq:marks}
       u_j=u_*(1-r_j/A)\exp(\ii v_j/\sqrt A),
                \qquad -\pi\sqrt A<v_j\le\pi\sqrt A .
\end{equation}
The $r_j$ tend to independent exponentials of mean one.
Independently, the $v_j$ tend jointly to the eigenvalue
law of the Gaussian unitary ensemble of size $n$ with
density proportional to
\begin{equation}\label{eq:gue}
        \Delta(v_1,\ldots,v_n)^2\exp(-\tfrac12\sum_j v_j^2)
                         \quad\text{on }\R^n .
\end{equation}
\end{enumerate}
In both cases, on each fixed compact set in $Z$,
\begin{equation}\label{eq:flatgerm}
   \frac{F(w+hZ)/a-1}{RHh^m}
         =-\frac{e}{m!}Z\prod_{j=1}^n(Z-u_j)+o_{\PP}(1).
\end{equation}
\end{thm}

At $Dh\to0$ a pair has limiting probability $x^4$ of
separation at most $xh$, $0\le x\le1$. This follows by
integrating $|u|^2$ over the disc of radius $x$.
At $Dh\to\infty$ the conditional probability tends to
zero for every $x<1$. There is already a transition in
the shape of a flat pair long before rotation can compete.

\subsection{Several logarithms}

\begin{thm}[Rotating starts]\label{thm:rotshape}
Let $c\asymp1$. For the rotating class require only
$D=o(L)$ in height. With probability tending to one there
are exactly $m$ solutions in the disc, all simple, using
different logarithms. Conjugate the normalized function
$Z\mapsto F(w+hZ)/a$ by $f(Z)\mapsto\overline{f(\bar Z)}$
when the imaginary part of the starting logarithm is negative.
The resulting function converges in probability, locally
uniformly, to
\begin{equation}\label{eq:rotgerm}
                              \exp(-2\pi\ii l Z).
\end{equation}
There is no critical point within distance $Bh$ of $w$,
for any fixed $B$, with probability tending to one.

The limiting positions of the neighbours are $\pm j/l$
for $1\le j<l$, together with the two endpoints $\pm1$
if $m$ is odd. For even $m$ there is just one endpoint,
always $-1$. The change of sign of the starting imaginary
part reverses the change of level, preserving this endpoint.
Section~\ref{sec:spacing} gives the joint law of the
logarithm, the depth and the fluctuations of the neighbour
that decides inclusion.
\end{thm}

The limit function alone has a solution at each endpoint
and does not decide the assertion for even $m$.

\subsection{Critical points of a flat group}

A critical point in the next theorem means a zero of $F'$.
For $m=2$, formulas involving $n-1$ points are empty.
Write a bar over the real coordinates in \eqref{eq:marks}
for their arithmetic mean.

\begin{thm}[Radial and tangential positions]\label{thm:crit}
At a flat start, with probability tending to one, the disc
contains exactly $n$ critical points, all simple. No further
one lies within distance $Bh$ of $w$ for any fixed $B>1$.
For bounded $A$ their scaled positions differ by
$o_{\PP}(1)$, after matching, from the zeros of the derivative
of $Z\prod(Z-u_j)$.

For $A\to\infty$ one of the critical points has scaled
position $\xi\to-1/m$ in probability. It satisfies
\begin{equation}\label{eq:interior}
 m|\xi|-1=\frac1A\left(-\bar r+
    \frac{m+1}{2n}\overline{(v-\bar v)^2}\right)
    +\frac{n Rh}{m(m+1)}+o_{\PP}(A^{-1}+Rh).
\end{equation}
The other $n-1$ tend to $-1$. For each zero $p$ of the
derivative of $\prod_j(x-v_j)$ there is one of them,
of scaled position $\xi_p$, satisfying
\begin{align}
   \sqrt A\,\Arg(\xi_p/u_*)&=p+o_{\PP}(1),\label{eq:interlace}\\
   A(1-|\xi_p|)&=
    \frac{1+n/2+\sum_j r_j/(p-v_j)^2}
         {\sum_j 1/(p-v_j)^2}+o_{\PP}(1).\label{eq:depthcritical}
\end{align}
\end{thm}

Here $p$ uses the observed $v_j$. For $m=3$ the critical
point near the edge has limiting depth in \eqref{eq:depthcritical}
given by
\[
             \frac{r_1+r_2}{2}+\frac{(v_1-v_2)^2}{4}.
\]
The two terms in the limit are independent gamma variables,
with shape and rate $(2,2)$ and $(3/2,1)$ respectively,
by \eqref{eq:gue}. For the interior point, the two terms in
\eqref{eq:interior} balance at
$h\asymp(DR)^{-1/2}$, strictly between the radii
in \eqref{eq:radii}.

There is a finer dependence among the critical points.
Once we subtract the locations calculated from a mean
function fitted to the observed neighbours, a single
complex Gaussian describes all the leading displacements.
We give the precise normalization in
Theorem~\ref{thm:common}.

Together Theorems~\ref{thm:price}--\ref{thm:crit} imply
Theorem~\ref{thm:pairs}. In that example $\beta_2=4C_2$,
$A\to\infty$ and $3/4>s_2$. In a mixture, a test bounded in modulus
by one incurs an error $o(1)$ if the two class weights
are replaced by $\cS/(\cS+\cR)$ and $\cR/(\cS+\cR)$.

\subsection{Extreme values at critical points}

We can also reverse the question in the opening example.
Start with a zero of the derivative. How often is the
value there extreme? How much does it cost to prescribe
its argument as well? For this question we need no
qualifying disc.

\begin{thm}[Critical values in a small disc]\label{thm:criticalvalues}
Use the scales \eqref{eq:scales} for $m=2$. Fix
$\lambda_0>0$. Within \eqref{eq:strip} count the
indices of zeros of $F'$ for which
\begin{equation}\label{eq:critlarge}
               F(w)\ne0,\qquad e\log|F(w)|\ge T .
\end{equation}
Denote their count per unit height by $\rho_1'$,
in expectation in \ref{case:torus}. For $\rho_2'$
require in addition that the zero of $F'$ be simple
and that
\begin{equation}\label{eq:critclose}
           s\le\Re w\le s+R/D,\qquad
                        |F(w)/a-1|\le\lambda_0 q .
\end{equation}
Then, uniformly in the sign and argument of the target,
\begin{equation}\label{eq:critcost}
       -N^{-1}\log\rho_i'=C_2(s)+o(1),\qquad i=1,2 .
\end{equation}
In \ref{case:height} assume only $D\le\kappa\log Y$
for sufficiently small fixed $\kappa>0$, which may
depend on $\lambda_0$ and the fixed parameters.
\end{thm}

For example take $\zeta$, $U=Y$ and $D=\kappa\log Y$.
For either sign and any prescribed phase, in this
dyadic interval the number $Y\rho_2'$ is
\[
    Y\exp\!\left(-(\kappa C_2(s)+o(1))
                            \frac{\log Y}{\log\log Y}\right).
\]
Writing $\beta'=\Re w$ and $\gamma'=\Im w$, at each
of these critical points
\begin{equation}\label{eq:criticalapplication}
  e\log|\zeta(w)|=(\kappa^{1-s}+o(1))
           \frac{(\log\gamma')^{1-\beta'}}{(\log\log\gamma')^2}.
\end{equation}
Indeed $(\beta'-s)\log\log Y=o(1)$ by
\eqref{eq:critclose}. The argument of the value is
within $O((\log Y)^{-s})$ of $\phi$ modulo a turn.
This is an estimate on a family of values, with no
claim that they attain the maximum or minimum.
For the proof in Section~\ref{sec:criticalvalues} the
key steps are the cost of the double jet in
Section~\ref{sec:primes} and the small box in
Section~\ref{sec:cost}. The laws of the neighbouring
points are not needed.

\section{How the two calculations fit together}\label{sec:map}

Figure~\ref{fig:two} illustrates a distinction important
for counting. For one logarithm we can count ordered
lists of $m$ solutions and divide by $n!$. For different
logarithms we will count just the start and one decisive
neighbour. For $m=4$, three neighbours are needed. Two
come from the levels $k=\pm1$ in \eqref{eq:period}.
It is enough that the closer of the levels $k=\pm2$
also be reached. For $m=5$ it is the further one that
matters. Counting the two signs with the same rule would
give a wrong answer, even in the exponential factor.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.85cm,y=1.85cm]
\definecolor{rust}{HTML}{AB4518}
\foreach \x in {0,3.17}{
 \begin{scope}[shift={(\x,0)}]
 \fill[link!4] (0,0) circle [radius=1];
 \draw[link!30] (-1.32,0)--(1.32,0);
 \draw[link!30] (0,-1.07)--(0,1.07);
 \draw[ink] (0,0) circle [radius=1];
 \fill[ink] (0,0) circle [radius=.048];
 \node[below right] at (0,0) {$0$};
 \end{scope}}
\foreach \x/\y in {-.86/.40,-.96/.03,-.88/-.38}{
 \fill[link] (\x,\y) circle [radius=.043];}
\foreach \x/\y in {-.89/.23,-.90/-.19,-.25/.01}{
 \draw[rust,very thick] (\x-.034,\y-.034)--(\x+.034,\y+.034)
   (\x-.034,\y+.034)--(\x+.034,\y-.034);}
\node[ink] at (0,-1.29) {One logarithm};
\begin{scope}[shift={(3.17,0)}]
\foreach \x/\k in {-.95/2,-.49/1,.52/{-1}}{
 \fill[link] (\x,0) circle [radius=.043];
 \node[above] at (\x,.05) {\small $\k$};}
\draw[link,thick] (1.08,0) circle [radius=.043];
\node[above right] at (1.06,.02) {\small $-2$};
\node[ink] at (0,-1.29) {Different logarithms};
\end{scope}
\end{tikzpicture}
\caption{Schematic view for $m=4$ in units of $h$.
Filled dots are solutions counted in the disc. Crosses
indicate critical points. On the right, for a positive
imaginary part of the starting logarithm, the labels are
the integers $k$ in \eqref{eq:period}. The open dot does
not qualify as a neighbour. The splitting of distances
has been enlarged.}
\label{fig:two}
\end{figure}

Three steps carry most of the proof.
\begin{enumerate}
\item We keep the cost as an exact Legendre transform
of a finite vector of random variables. Changing the
basis to divided differences of an exponentially weighted
function makes the covariance regular through collisions.
This allows a density calculation before any two
positions are identified. Sections~\ref{sec:optimize}--\ref{sec:lists}
supply the common tools.
\item For one logarithm the minimum is at a configuration
where some neighbours coincide and the density of lists
vanishes. For rotation the angular minimum is regular,
but the imaginary part of the logarithm is restricted to
a lattice coarser than the Gaussian width. We treat these
obstructions separately in Sections~\ref{sec:flat}--\ref{sec:spacing}.
Section~\ref{sec:transition} gives the width of the
transition. For the critical points one can then go
directly to Sections~\ref{sec:free}--\ref{sec:common}.
The intervening sections study the location of the
two transitions and the behaviour of the constants
at large orders.
\item One cannot discard a small absolute error in a
height distribution when measuring these events. Instead
we compare two locally weighted measures, using positive
kernels, and remove the weights only in a small ball.
At the concentrated edge we measure the size of a
neighbourhood in the space of polynomial coefficients.
This avoids a uniform separation hypothesis on the
neighbours. Sections~\ref{sec:criterion}--\ref{sec:cost}
implement the transfer. Section~\ref{sec:criticalvalues}
then uses the same comparison to count extreme
critical values directly.
\end{enumerate}

\section{Relation to earlier results}\label{sec:previous}

\subsection{The value and its repetitions}

Borchsenius and Jessen \cite{BorJes} obtained the limiting
density of $a$-points for a fixed nonzero $a$ in a strip
strictly inside $1/2<\Re w<1$. For their formula in terms
of the mean logarithmic potential and a later quantitative
estimate see Lamzouri, Lester and Radziwi\l\l\
\cite[(1.2) and Theorem~1.3]{LamLR}. The discrepancy
and characteristic function estimates of
\cite[Theorems~1.1 and 2.1]{LamLR} compare a distribution
in height with a random Euler product. The exponential
cost of a large projection of $\log\zeta$ on a line to
the right of $1/2$ is central to Lamzouri
\cite[Theorem~1.1 and Remark~1]{Lam}. His integral of
$\log I_0$ is related by a change of variable to the
constant-polynomial case of \eqref{eq:functional}.
In the present problem the constraint for several solutions
of one logarithm produces a polynomial of degree $m-1$
in that integral.

For the specific point of departure here, compare the
following two results.
\begin{itemize}
\item For $T\to\infty$, \cite[Theorems~3.4 and 3.5]{PoulyMax}
gives an equivalent for the single count in height and a
description of neighbours at distance of order
$1/(T\log T)$. For $m\ge2$ the radii here are smaller
by at least a factor of order $(\log T)^{m-1}$.
\item For close neighbours at a fixed value,
\cite[Theorems~3.1 and 3.2]{PoulyPoints} gives the power
$h^d$, a coefficient $M_m(a)$ and the limiting polynomial.
Its absolute estimate is uniform in $a$. The coefficient
can itself be exponentially small, and the error need not
be small compared to the answer. Section~\ref{sec:coincident}
evaluates this coefficient at extreme targets and identifies
the region where the formula with the coalesced coefficient
still gives an equivalent.
\end{itemize}

The two comparisons concern typical configurations under
different restrictions. We count the exceptional starts
selected by a shrinking disc at an extreme value, including
the region where two different local functions have
comparable frequencies.

\subsection{Values at zeros of the derivative}

Gonek and Montgomery \cite{GonMont} studied large and
small values of $\zeta$ at critical points to the right
of one. Inside the critical strip Chorge
\cite[Theorems~2 and 4]{Chorge} proved that for each
$1/2<\sigma_1<1$ and $\eps>0$, for either choice of
sign there are infinitely many zeros
$\beta'+\ii\gamma'$ of $\zeta'$ with $\sigma_1<\beta'<1$
and
\[
  \pm\log|\zeta(\beta'+\ii\gamma')|
     \gg_{\sigma_1,\eps}
     \frac{(\log\gamma')^{1-\beta'}}
          {(\log\log\gamma')^{5-3\beta'+\eps}} .
\]
In \eqref{eq:criticalapplication} we may fix any
$s\in(\sigma_1,1)$. For the points found there
$\beta'\to s$, so the denominator with power two
gives a larger order of magnitude. We also count
these points by dyadic interval and restrict the
phase of the value. The estimate is for fixed $s$.

With fixed target values and discs of fixed radius,
Nagoshi \cite[Theorem~9]{Nagoshi} gives a positive lower
density of discrete translations with at least a
prescribed number of simple points, simultaneously for
$\zeta$ and its derivatives. In
Theorem~\ref{thm:criticalvalues} the constraint on the
value and the vanishing of the derivative concern the
same point, with the target moving and the relative
error tending to zero.

\subsection{Zeros of random functions}

For the zeros of a $2m$-nondegenerate Gaussian analytic
function, Nazarov and Sodin \cite[Theorem~1.1]{NazSod}
give upper and lower bounds for the $m$-point function
on compact sets by constant multiples of the squared
Vandermonde. Integrating it in $n$ relative positions
gives the power $d$. For extreme minimum distances in
Gaussian models see Feng and Yao
\cite[Theorems~1--3]{FengYao}. Here the random function
is an Euler product and the count is a frequency of
starts. No assertion on the minimum distance in an
entire rectangle is needed.

For the use of simultaneous jets and divided differences
to handle collisions we refer to Ancona and Letendre
\cite[Theorems~1.1, 1.6 and 1.11]{AnconaLet} and Michelen and
Yakir \cite[Sections~1.4.4 and 3.2]{MichYak}.
The extra exponential in our divided differences both
selects the relevant jet and gives an exact cancellation
in the area formula. The Gaussian unitary density
\eqref{eq:gue} arises here by concentration at a curved
boundary. The critical points we track are zeros of the
ordinary complex derivative. For a different notion using
the covariant derivative of a Gaussian entire function,
see Haimi, Odelius and Romero
\cite[Theorem~1.1]{HaimiOR}.

\section{An extremal polynomial from prime phases}
\label{sec:optimize}

We start the proof in the random model. Vectors in
$\C^k$ are real vectors of dimension $2k$ with
$P\cdot v=\Re\sum_j\overline{P_j}v_j$.
All Hessians, determinants of covariance matrices and
Lebesgue densities of complex vectors use these real
coordinates. Write $e_j$ for the vector of the $j$-th
monomial, starting with $e_0$. In computations at a
single degree we use $k=m$, also allowing $m=1$.

\subsection{The circular integral}

Write $\mu=f_0'$. For $v\ge0$ we have
\begin{equation}\label{eq:basicbessel}
  0\le f_0(v)\le\min(v,v^2/4),\quad
  0\le\mu(v)\ll\min(v,1),\quad
             0<\mu'(v)\ll(1+v)^{-2}.
\end{equation}
The quadratic bound follows by comparing the power
series of $I_0(v)$ and $\exp(v^2/4)$. The other two
functions are the mean and variance of the cosine
under the weight $\e^{v\cos u}$. On $[-\pi,\pi]$,
$1-\cos u\asymp u^2$, so its second moment is
$O((1+v)^{-2})$ by comparison of Gaussian integrals.
The same comparison gives $f_0(v)=v+O(\log(2+v))$ at
infinity. At zero, $\mu(v)/v$ and $\mu'(v)$ have
limiting value $1/2$.

\begin{lem}\label{lem:dual}
The functional \eqref{eq:functional} on $\C^m$ is finite,
continuously differentiable, strictly convex and superlinear.
There is a unique $P_*$ with $\grad\cF(P_*)=e_n$.
It is real of degree $n$, with positive leading
coefficient $\beta_m$ and $n$ simple real roots. If
$\cF^*$ denotes the Legendre transform, then
\begin{equation}\label{eq:power}
       \cF(P_*)=s\beta_m,\qquad
       \cF^*(u e_n)=(1-s)\beta_m |u|^{1/(1-s)}
                              \quad(u\in\C).
\end{equation}
\end{lem}

\begin{proof}
Use the linear and quadratic bounds of
\eqref{eq:basicbessel} on the positive and negative
half-lines, respectively. They give integrability with
any fixed polynomial factor, locally uniformly in the
coefficients, also for the first derivatives. The
function $\log I_0(|z|)$ on $\C$ is the logarithmic
moment generating function of a uniform point on the
circle. Every projection in a nonzero direction has
positive variance under any finite tilt. Two different
polynomials differ almost everywhere, giving strict
convexity after integration.

For a unit polynomial in coefficient norm,
$\cF(rP)/r$ increases to
$\int_\R \e^{-(1-s)x}|P(x)|\dd x=\infty$ by monotone
convergence. This divergence is uniform by monotonicity
and compactness. Thus the maximum defining the transform
at $e_n$ is attained, uniquely. Conjugation gives real
coefficients. With $v=\e^{sx}|P_*(x)|$, the equations are
\begin{equation}\label{eq:orthog}
 \int_\R x^j P_*(x)\,\e^{(2s-1)x}\frac{\mu(v)}{v}\dd x
             =\one_{\{j=n\}},\qquad 0\le j\le n .
\end{equation}
Test with $P_*$ itself to see that its leading
coefficient is positive. If there were fewer than $n$
changes of sign, the product of the linear factors at the
changes of sign would give a test of degree $<n$ whose
integral has constant strict sign off a finite set.
This proves the root assertion.

For $b_0\in\R$ let $P_{[b_0]}(x)=\e^{s b_0}P(x+b_0)$.
Then $\cF(P_{[b_0]})=\e^{b_0}\cF(P)$. Differentiating
at zero for $P=P_*$ gives $s\beta_m=\cF(P_*)$.
The same substitution sends the maximizer at $e_n$ to
the one at $\e^{(1-s)b_0}e_n$, since the leading
coefficient of the translated polynomial is unchanged
before the multiplication. Rotation and continuity give
\eqref{eq:power}.
\end{proof}

\subsection{The two covariance matrices}

Near any polynomial of degree exactly $n$, the second
derivatives of $\cF$ are continuous. Indeed
$|P(x)|\gg(1+|x|)^n$ for $|x|$ large, uniformly in a
small neighbourhood. The two eigenvalues of the Hessian
of $\log I_0(|z|)$ are $\mu'(|z|)$ and $\mu(|z|)/|z|$.
The bounds in \eqref{eq:basicbessel} give an integrable
majorant. At $P_*$ the Hessian $K_m$ has a real and an
imaginary block with $(i,j)$ entries, $0\le i,j\le n$,
\begin{equation}\label{eq:K}
 \int_\R x^{i+j}\e^{(2s-1)x}\mu'(v)\dd x,\qquad
 \int_\R x^{i+j}\e^{(2s-1)x}\frac{\mu(v)}v\dd x ,
             \qquad v=\e^{sx}|P_*(x)|.
\end{equation}
Both are positive definite and the mixed block vanishes.
The bottom right entries of their inverses are
\begin{equation}\label{eq:Kinv}
                \frac{s\beta_m}{1-s},\qquad \beta_m .
\end{equation}
Indeed the derivative of the inverse gradient is the
inverse Hessian. Differentiate \eqref{eq:power} twice
at $u=1$ in the two coordinate directions. We will
also use the moment matrices in \eqref{eq:K} with indices
extended beyond $n$, keeping $P_*$ fixed. This extension
only concerns the integrals. A polynomial of degree $n$
need not have a neighbourhood of polynomials of the same
degree in a larger coefficient space.

\section{The cost of a prescribed jet}\label{sec:primes}

\subsection{The shift in the derivatives}

For the logarithm in \eqref{eq:model} put
\begin{equation}\label{eq:X}
        X_j(w)=(\partial+R)^j g(w)
             =\alpha\sum_{p,k\ge1}(R-k\log p)^j
                                \frac{U_p^k}{k p^{kw}},
\end{equation}
where the summation in $p$ is over primes.
Use $X=(X_0(s),\ldots,X_n(s))$ and define
\[
        F_D(P)=\frac1N\log\EE\exp(P\cdot X/q).
\]
The first harmonic of $X_j(s)/q$ at a prime $p$ is
$\e^{sx}x^j U_p$ with $x=\log(D/p)$. On a fixed interval
of $x$ the number of primes per unit of $N$ converges
weakly to $\e^{-x}\dd x$ by the prime number theorem.
This gives both factors in \eqref{eq:functional}.

\begin{lem}\label{lem:primes}
The functions $F_D$ and their gradients converge to
$\cF$ and its gradient uniformly on compact sets. The
convergence holds through two derivatives in a
neighbourhood of every polynomial of degree exactly
$n$. These assertions are locally uniform in $1/2<s<1$.
\end{lem}

\begin{proof}
The sum of the absolute majorants of all terms of order
$k\ge2$ in $X_j(s)$ is $O((1+R)^j)$. Hence their effect
on $F_D$ on compact sets is $O((1+R)^n/H)$. This uses
only that two exponents differing by at most $b_0$
have log integrals differing by at most $b_0$.

For the linear harmonics we obtain
$N^{-1}\sum_p f_0(\e^{sx}|P(x)|)$. In intervals of length
one with left endpoint $x\le R/2$, there are
$O(N\e^{-x})$ primes. Use \eqref{eq:basicbessel} to see
that the contributions from $x<-B$ and from $B<x\le R/2$
are bounded by integrals of a polynomial times a decreasing
exponential in $|x|$, uniformly in $D$. For $p<\sqrt D$,
even counting all integers costs only
$O(R^{n+1}D^{-(1-s)/2})$. On the remaining compact
interval the prime number theorem gives the asserted
limit, uniformly by equicontinuity. Convergence of the
gradients follows by bounding each directional derivative
between the two difference quotients with a small fixed
step and then letting that step tend to zero.

For the Hessian we must retain the higher harmonics.
Write $X_{j,p}$ for the summand grouped by prime. Under
the probability with density
\begin{equation}\label{eq:tilt}
               \exp(P\cdot X/q-N F_D(P))
\end{equation}
the prime phases are still independent and $N$ times the
Hessian is the covariance of $X/q$. These assertions
follow first for finite products. Passage to the limit
with derivatives follows from square summability of
the uniform prime bounds in the tail for fixed $D$.
Indeed, subtracting the untilted mean zero gains a second
factor of the size of the prime term in the tilted mean.
One can integrate the covariance along the segment from
zero to $P$. This also justifies the termwise derivatives
of the log integral.

Take $P$ in a small compact neighbourhood of a polynomial
of degree $n$. For $x$ large positive the first harmonic
of the local exponent has amplitude
$v_p=\e^{sx}|P(x)|$. After division by $v_p$ and an angular
translation it is a cosine. For large $p$ the remaining
terms have angular $C^3$ norm at most
\begin{equation}\label{eq:smallharmonics}
 C\sum_{k\ge2} k^2p^{-(k-1)s}
              \left(1+\frac{k\log p}{1+x}\right)^n=o(1)
                    \qquad(p\to\infty).
\end{equation}
For bounded $p$ the ratios
$P(R-k\log p)/P(R-\log p)$ tend to one for fixed $k$.
The limiting curve before real projection, up to rotation,
is $-\log(1-\eta \e^{\ii u})/\eta$, $\eta=p^{-s}$.
Its derivative has modulus bounded above and below and
the derivative of its tangent angle is
$\Re(1-\eta\e^{\ii u})^{-1}>0$. Its tangent turns once.
Every unit real projection therefore has a unique maximum
with uniformly negative second derivative there, and
a loss comparable to the squared angular distance to
that maximum. These properties persist under sufficiently
small $C^2$ perturbations, by the strict curvature near
the maximum and the gap away from it. The convergence
used here is in $C^3$ by the geometric tail in $k$.
The same argument applies to a perturbed cosine.
This proves the uniform assertion for all the small
primes as well as for the large ones.

Under \eqref{eq:tilt} the angular distance has norm
$O_b((1+v_p)^{-1/2})$ in every fixed $L^b$, $b\ge1$,
by integration of the quadratic bounds. With $j$ now any
fixed nonnegative integer, the Lipschitz bound for
$X_{j,p}/q$ gives
\begin{equation}\label{eq:localmoment}
 \left\|\frac{X_{j,p}-\EE_P X_{j,p}}q\right\|_{L^b(P)}
      \ll_b \frac{\e^{sx}(1+x)^j}{\sqrt{1+v_p}}
                        \qquad (x\ge B).
\end{equation}
Here and below $\EE_P$ denotes expectation under the
specified tilt. For $x\le B$ we may simply use the bound
$C_b \e^{sx}(1+|x|)^j$, increasing the constant near
the origin. For this last estimate use the geometric
decay in $p$ of all the higher harmonics, which absorbs
the extra powers of $\log p$.

The sum of the squares of these bounds is $O(N)$, with
uniformly small tails after division by $N$. On the
positive side use $v_p\gg\e^{sx}(1+x)^n$ and again
allow an extra power of $R$ below $\sqrt D$. On compact
intervals of $x$ the local tilted covariances converge
to those of the first harmonic uniformly, including
near the real roots of $P$. The prime number theorem
now proves the Hessian assertion.
\end{proof}

We record three consequences used repeatedly. They hold
for any subset of the primes, with the centring taken on
that subset. For each fixed $j,b$, $b\ge2$,
\begin{equation}\label{eq:globalmoment}
  \sum_p|\EE_P X_{j,p}|\ll H,\qquad
  \|X_j-\EE_P X_j\|_{L^b(P)}\ll_b\Omega,\qquad
  \max_p\|X_{j,p}-\EE_P X_{j,p}\|_{L^b(P)}=o(\Omega).
\end{equation}
For the first bound use the absolute sum below $D$
and the extra amplitude in the tilted mean above $D$.
For the other bounds observe that the largest bound
in \eqref{eq:localmoment} is
$O_b(D^{s/2}(1+R)^{j})=o(\sqrt N)$.
Expand an even moment of the centred sum. Indices occurring
just once give zero, and the sum of the products for any
remaining pattern is bounded by a constant times the
appropriate power of the sum of squared bounds. This
proves \eqref{eq:globalmoment} and also the Lyapunov
condition after division by $\Omega$.

\subsection{The exact cost}

Let $J_m(s,z)$ be the Legendre cost of
$(g(s),g'(s),\ldots,g^{(n)}(s))$ at $(z,0,\ldots,0)$.
In the shifted basis
\begin{equation}\label{eq:J}
 J_m(s,z)=N\sup_{P\in\C^m}
        \{P\cdot b-F_D(P)\},\qquad b_j=R^{j-n}z/T .
\end{equation}
Here $b_j$ denotes a target coordinate and the unindexed
$b$ in \eqref{eq:strip} denotes the strip width.
The cost is independent of the basis and of the
normalization used to compute it.

For $|z|/T$ in a compact subinterval of $(0,\infty)$,
\begin{equation}\label{eq:Jlimit}
      J_m(s,z)=N\{C_m|z/T|^{1/(1-s)}+o(1)\}.
\end{equation}
Indeed superlinearity and local uniform convergence give
a sphere on which the dual objective is strictly negative.
By concavity the maximizer lies inside, and any limit of
maximizers is the unique one for the limiting target.
The Hessian there is invertible, so the exact maximum
is unique for large $D$. When $z/T\to e=\pm1$ the
optimizer tends to $eP_*$. Inverting the Hessian in
\eqref{eq:J} and using \eqref{eq:Kinv} gives
\begin{equation}\label{eq:transverse}
       \partial_y^2 J_m(s,t+\ii y)
                  =(\beta_m+o(1))N/T^2\qquad(y=o(T)).
\end{equation}
In particular $N/T^2\to\infty$. A bounded displacement
in the imaginary part can have a large cost.

At the exact tilt $\EE_P X_j=R^j z$ for $j\le n$.
By \eqref{eq:globalmoment} the next derivative satisfies
\begin{equation}\label{eq:firstfree}
       \EE_P g^{(m)}(s)=-R^m z+O(H).
\end{equation}
The minus sign holds in every degree. Differentiate
the dual maximum in the real part of the evaluation
point, keeping $R$ and $q$ fixed during the differentiation.
The derivatives of the tilted means with the weight
held fixed are zero for $X_j$, $j<n$, and
$\EE_P g^{(m)}(s)$ for $X_n$, by the binomial formula.
The envelope identity gives
\begin{equation}\label{eq:depthcost}
           \partial_s J_m(s,z)=(\beta_m+o(1))D
                    \qquad (|z|/T\to1).
\end{equation}
For a nonreal limiting direction rotate $P_*$ by the
same phase as $z$ and use the real scalar product. At
any other evaluation point in a compact subinterval of
$(1/2,1)$ these estimates hold with the scales recalculated
there.

\section{Only two local configurations are possible}
\label{sec:control}

\subsection{A common event of high probability}

We shall work on rectangles of bounded height with a
margin in $\Re w>1/2$. The right boundary can be a fixed
large number, since there $F$ is bounded above and away
from zero by absolute convergence. In this section $F=G$.
All controls can be imposed on any fixed finite enlargement
in height.

\begin{lem}\label{lem:control}
Fix $A_0>0$, $B_0>0$ and an integer $J\ge m+2$. Given
$\eta>0$, there are constants $C_0,B_1$ such that,
outside an event of probability $O(\exp(-A_0N))$,
simultaneously for $0\le j\le J$ on the rectangle,
\begin{align}
     |X_j(w)|&\le C_0H &&(\Re w\ge s-B_0/R),\label{eq:control}\\
     |X_j(w)|&\le\eta H &&(\Re w\ge s+B_1/R).\label{eq:far}
\end{align}
The same assertions hold after removal of any fixed
finite number of primes.
\end{lem}

\begin{proof}
For $\sigma\ge s-(B_0+1)/R$ and bounded $\omega\in\C$
we have
\[
   N^{-1}\log\EE\exp(\Re(\omega X_j(\sigma))/q)=O(1).
\]
The proof is the first paragraph of estimates in
Lemma~\ref{lem:primes}. The first harmonic at $p$ now
has the extra factor $p^{s-\sigma}$, costing at most
$\exp((B_0+1)(1+|x|/R))$. Higher powers cost $o(1)$.
For $\sigma\ge s+(B_1-1)/R$ the left side can be
made arbitrarily small for any given bound on $\omega$
by first taking $B_1$ large. On compact intervals of
$x$ we gain the factor $\e^{1-B_1+o(1)}$ and the tails
remain uniformly small. The same holds after vertical
translation.

Use the four directions of the coordinate axes in
the complex plane. First choose the test lengths large
enough for the desired rates in \eqref{eq:far}, then
$B_1,C_0$ large enough. To pass to suprema, use the
area submean inequality on discs of radius $1/R$ for
the exponential of a real part and integrate on the
enlarged rectangle. The extra factor $O(R^2)$ is
absorbed by increasing the initial rate.
\end{proof}

We call a cell of bounded height good when the indicated
bounds hold there and on the required enlargements.
An exceptional cell is one on which at least one of
these bounds fails. Always take $\eta$ sufficiently small in terms of the
fixed parameters and the upper bound for $c$.
By $X_j'=X_{j+1}-RX_j$, all fixed rescalings of a disc
of radius $h$ about a start have the same bounds.

\subsection{The geometry on a good cell}

We use divided differences $[z_0,\ldots,z_j]f$,
including repeated nodes with their Hermite convention.
For a function holomorphic on a convex neighbourhood of
the nodes we use the identity
\begin{equation}\label{eq:simplex}
   j![z_0,\ldots,z_j]f
       =\EE_\Delta f^{(j)}\!\left(\sum_{i=0}^j a_i z_i\right)
\end{equation}
where the weights are uniform of total mass one on the
simplex $a_i\ge0$, $\sum a_i=1$.
Indeed integrate first along the line on which
$a_0+a_j$ and the other coordinates are fixed.
The fundamental theorem of calculus gives the divided
difference recursion after division by $j!$.
Continuity gives the identity at collisions.

\begin{prop}\label{prop:geometry}
At a qualifying start $w$ on a good cell put
$z=g(w)=t+\ii y$. Then $\Re w\le s+B/R$ for a fixed
$B$. Exactly one of the following holds for large $D$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All indices use $z$, there are exactly $m$ indices
in the disc, $|z|\ll T$ and $h|g'(w)|=o(1)$.
\item There are several logarithms, $c\gg1$, $|y|\asymp H$
and $h|g'(w)|\ge2\pi l-o(1)$. For $c$ bounded below
and $|y|/H$ bounded below, with the other good-cell
bounds, qualification in this case is equivalent to
the presence of the solution of
\begin{equation}\label{eq:decisive}
      g(w+\xi)=z+\ii(-1)^m\,2\pi l\,\sgn y,\qquad |\xi|\le h .
\end{equation}
There is at most one such solution. For each fixed $B'>0$
the logarithm is injective in $|v-w|\le B'h$ once
$D$ is sufficiently large.
\end{enumerate}
\end{prop}

\begin{proof}
Suppose first that $m$ indices, the start included, use
$z$. Denote their displacements by $\xi_i$, $\xi_0=0$.
For any initial segment of $j+1$ indices apply
\eqref{eq:simplex} to $\e^{Rv}g(w+v)$ and to $z\e^{Rv}$.
Their divided differences agree, also with multiplicity.
We obtain, writing $v=\sum a_i\xi_i$,
\begin{equation}\label{eq:controlDD}
        \EE_\Delta \e^{Rv} X_j(w+v)
                 =zR^j\EE_\Delta \e^{Rv}.
\end{equation}
The last expectation is $1+O(Rh)$. Take $j=n$ to
deduce $|z|\ll T$. Taking $j=m$ for one further index
would contradict $R^mT=RH$. The variation of $g$ on
the disc is $O(h(H+RT))=o(1)$, by integrating
$(\e^{Rv}g(w+v))'=\e^{Rv}X_1(w+v)$. No different
logarithm occurs. The same bound gives $h|g'(w)|=o(1)$.
For later use, \eqref{eq:controlDD} and the bound for
$X_{j+1}$ give
\begin{equation}\label{eq:jetatstart}
     X_j(w)=R^jz\,\EE_\Delta\e^{Rv}+O(hH)
            =R^j z+O(RhH),\qquad 0\le j\le n .
\end{equation}
Indeed differentiating $\e^{Rv}X_j(w+v)$ costs only
$O(H)$, while replacing the average on the right by
one costs $O(RhH)$.

If two logarithms occur, the same integration gives
\begin{equation}\label{eq:affine}
 g(w+hZ)-z=-c Z z/H+O_{B'}(R^{-1}+H^{-1})
                                      \quad (|Z|\le B').
\end{equation}
Here $|z|\ll H$ and $Rh=c/H$.
The expansion holds with any fixed number of derivatives
on smaller discs. Thus a change of $2\pi\ii$ or more
requires $c\gg1$ and $|y|\gg H$ since $T/H\to0$.
The derivative in \eqref{eq:affine} is uniformly close
to a nonzero constant bounded away from zero. Integration
along line segments gives injectivity.
For bounded integers $k$ the solutions at level
$z+2\pi\ii k$ are at
\[
     Z_k=-\frac{2\pi\ii k H}{cz}+o(1).
\]
Take $B'$ large enough and use Rouch\'e's theorem.
Only bounded $k$ can occur in the unit disc and the
distances are ordered by $|k|$ up to the choice of sign.
In particular $c|y|/H\ge2\pi l-o(1)$ for qualification.

To settle the sign write $b_0=2\pi l$,
$A_1=hg'(w)$, $A_2=h^2g''(w)/2$. Then
\begin{align*}
 A_1&=-cz/H+O(R^{-1}),&
 A_2&=\frac{c^2z}{2H^2}+O((RH)^{-1}),&
 \frac{A_2}{A_1^2}&=\frac1{2z}+O((RH)^{-1}).
\end{align*}
The cubic remainder on bounded discs is $O(H^{-2})$ by
\eqref{eq:control}. Hence
\begin{equation}\label{eq:signsplit}
 Z_{\pm l}=\frac{\pm\ii b_0}{A_1}
        \left(1\mp\frac{\ii b_0 A_2}{A_1^2}
                                       +O(H^{-2})\right).
\end{equation}
For $y>0$, $\Re(\ii/z)=y/|z|^2\gg1/H$.
The positive sign is closer, with a distance gap
$\gg1/H$. For $y<0$ the negative sign is closer.
When $m=2l$ one needs the closer sign, and when
$m=2l+1$ one needs the further sign. This proves
\eqref{eq:decisive} in both directions. Finally,
\eqref{eq:far} precludes \eqref{eq:controlDD} at $j=n$
or $|y|\gg H$ sufficiently far to the right, increasing
$B$ by one to allow the neighbours.
\end{proof}

\subsection{Exceptional groups on the torus}\label{sec:exception}

For moment bounds, one can anchor a disc at a sufficiently
large real part $b_0$, with $|g|\le1$ on the line
$\Re w=b_0$. Increase $b_0$ until a disc centred there,
of outer radius $b_0-s+\delta$ and inner radius
$b_0-s+\delta/2$, covers the desired cell with a margin
at the left, where $0<2\delta<s-1/2$ is fixed.
Apply Jensen's formula, in its bound for the number of
zeros, to $1-G/a$ or $1-a/G$ according to the sign of
$t$. On a fixed enlarged rectangle let $B_2=1+\sup|g|$.
The count on the cell is $O(B_2)$, uniformly in the target.
All fixed moments of $B_2$ are finite by subaveraging
and the bounded independent prime terms with summable
squares on the enlargement.

We need a stronger statement for very small $h$.
Even the cost $\exp(-A_0 N)$ might be large compared
to $h^d$. A bounded number of prime phases will supply
the missing powers of $h$.

\begin{lem}\label{lem:bad}
On the exceptional cells in Lemma~\ref{lem:control},
the expected count of starts with $m$ neighbours
including themselves, even multiplied by any fixed
power of the cell count, is $O(h^d\e^{-A_2N})$.
Here $A_2$ can be taken arbitrarily large by choosing
the control constants accordingly. This also bounds
ordered lists of $m$ solutions of one logarithm there.
For pairs of different logarithms on these exceptional
cells one can use any fixed power of $h$.
\end{lem}

\begin{proof}
Two levels in a disc of radius $O(h)$ require
$B_2\gg1/h$ by Cauchy's estimate. Apply
Cauchy--Schwarz to the indicator of the exception
and use arbitrarily high moments of $B_2$.

In the other case integrate over centres $v$ within
$h$ of a start, dividing by $\pi h^2$. All the $m$
nodes are then within $2h$ of $v$. Remove the $m$
linear factors from $g-z$, using the maximum principle
on a circle of fixed radius. Since $|z|\le B_2$, this
gives
\begin{equation}\label{eq:jetbox}
       |(g-z)^{(j)}(v)|\ll B_2 h^{m-j},
                             \qquad 0\le j<m .
\end{equation}
For instance use Cauchy's estimates on a circle of
radius $3h$ after restoring the factors.

Reserve a fixed finite set of primes giving a bounded
density for these $m$ complex coordinates uniformly in
$v$. We prove this assertion in Lemma~\ref{lem:block}
below. Their contribution to $B_2$ is bounded, and to
each $X_j$ is $O_j((1+R)^j)=o(H)$. The exception thus
implies an exception for the remaining primes with the
thresholds halved. Apply Lemma~\ref{lem:control} to that
complement, choosing the original thresholds with this
in mind. Condition on the complement, bounding $B_2$
by a constant times its counterpart there. There are
$O(B_2)$ possible levels and each box has volume
$O(B_2^{2m} h^{m(m+1)})$. The count and the weight
are bounded by fixed powers of $B_2$. After taking
expectations with Cauchy--Schwarz, the factor $h^{-2}$
from the averaging leaves $h^d$, as required.
\end{proof}

\section{Moving nodes and a regular system of coordinates}
\label{sec:differences}

We now evaluate the cost of putting several solutions
at given positions. If the positions nearly coincide,
the covariance of their values is nearly singular.
The following coordinates address this problem while
retaining the shift $\partial+R$.

\subsection{The transform}

Translate the common ordinate vertically to zero.
For displacements $\xi_0,\ldots,\xi_n$ from $s$ put
$\eta_i=R\xi_i$ and
\begin{align}
 Y_j(\xi)&=j![\xi_0,\ldots,\xi_j]\{\e^{Rv}g(s+v)\},
                                  \label{eq:Y}\\
 b_j(\xi,z)&=\frac{j!}{H}
                 [\xi_0,\ldots,\xi_j]\{\e^{Rv}z\}.
                                  \label{eq:b}
\end{align}
For all nodes having logarithm $z$, the target is $Y=Hb$.
We write $Y(\xi)$ with an argument to distinguish this
vector from the interval length. Define
\begin{align}
   F_\xi(P)&=N^{-1}\log\EE\exp(P\cdot Y(\xi)/q),
                                             \label{eq:Fxi}\\
   I(\xi,z)&=N\sup_P\{P\cdot b(\xi,z)-F_\xi(P)\}.
                                             \label{eq:Ixi}
\end{align}
In particular $I(0,z)=J_m(s,z)$. Permuting the nodes
does not change $I$. The two Newton bases are bases
of the same space of interpolation data, also for
Hermite interpolation. The coordinate change and its
inverse act on both the vector and the target. This
argument also proves symmetry at confluences without
division by a vanishing determinant.

\begin{lem}\label{lem:moving}
Let $z=t+\ii y$, $\upsilon=y/T$. In a neighbourhood
of the diagonals $\eta_0=\cdots=\eta_n=b_0$ with $b_0$
in a fixed bounded real interval, and for $\upsilon$
bounded, the exact maximum exists and
\begin{equation}\label{eq:movinglimit}
 \frac{I(\xi,z)}N
   = C_m\left|(e+\ii\upsilon)
             \EE_\Delta\exp\!\left(\sum_{i=0}^n a_i\eta_i\right)
        \right|^{1/(1-s)}+o(1)
\end{equation}
uniformly with two derivatives in the real coordinates
of $\eta,\upsilon$. The neighbourhood can be chosen
with a fixed positive width on each such compact set.
The optimizing $P$ stays in a compact set of polynomials
of degree $n$.
\end{lem}

\begin{proof}
By \eqref{eq:simplex} the $j$-th coordinate of $Y$
is the average of $\e^{Rv}X_j(s+v)$, where
$Rv=\sum_{i\le j} a_i\eta_i$. Thus the $k$-th harmonic
at $p$ in \eqref{eq:X} acquires the multiplier
\begin{equation}\label{eq:multip}
   \EE_\Delta \exp\!\left(\frac{R-k\log p}{R}
                              \sum_{i\le j}a_i\eta_i\right).
\end{equation}
The target coordinate is
$R^{j-n}(e+\ii\upsilon)\EE_\Delta\exp(\sum_{i\le j}a_i\eta_i)$.
In particular only the top target survives in the limit.
On compact intervals of $x=\log(D/p)$ the first harmonic
multiplier tends to one with two derivatives. The higher
harmonics and their derivatives vanish there in the units
$q$. We justify convergence of $F_\xi$ to $\cF$ with
two derivatives near the limiting optimizers.

For $x<0$, two derivatives of the first harmonic in
$\eta$ cost at most a polynomial in $1+|x|$ times
$\exp(C|x|/R)$. The higher harmonics obey the same
majorant for the whole sum, since $p^{-s+C/R}$ gives
geometric decay, absorbing additional powers of $\log p$
on the higher terms. A derivative of the log integral
is a tilted mean, and a second derivative is a covariance
plus the mean of the corresponding second derivative
of the exponent. The untilted means vanish. Thus each
term gains a second amplitude, giving summable tails
uniformly after division by $N$.

For positive $x$ large, $x/R\le1$. The multiplier of
the top degree in the first harmonic is bounded away
from zero because it is near the positive quantity
$\e^{b_0 x/R}$. The terms of lower degree cost
$O((1+x)^{n-1})$ before the factor $\e^{sx}$, and
the leading coefficient stays away from zero. The
shape argument for \eqref{eq:localmoment} continues
to hold. For growing primes one can use
\eqref{eq:smallharmonics} with $s-C/R$ in the geometric
factor. For each fixed prime the top-degree multipliers
for all fixed harmonics approach the same nonzero limit
along converging parameter sequences. Hence the limiting
projected curve is again the logarithmic curve used in
Lemma~\ref{lem:primes}. The angular Lipschitz estimates
for derivatives of \eqref{eq:multip} have only extra
fixed polynomial factors. The covariance tails are
therefore controlled by \eqref{eq:localmoment}, and
a single absolute amplitude suffices for the mean term.
This proves the claimed convergence of the transforms.
In particular \eqref{eq:globalmoment} holds under these
tilts for the moving coordinates and for any fixed
$X_j(s+\xi_i)$. The same proof allows an extra evaluation
point within $O(1/R)$ of $s$.

Convergence in value on arbitrary compact sets of $P$
only needs the linear and quadratic majorants in
Lemma~\ref{lem:primes}; no leading coefficient restriction
is needed there. The nonzero limiting top target has
a unique optimizer by \eqref{eq:power}, a translated,
dilated and rotated $P_*$. Localize the maximum by a
sphere as in \eqref{eq:J}. In a neighbourhood of the
limiting optimizer the positive Hessian has a uniform
lower bound. The implicit function theorem applied to
the gradient and the formula for the derivative of a
maximum now give \eqref{eq:movinglimit} with two
derivatives. In particular the tilted means of each
fixed extra coordinate $X_j(s+\xi_i)/H$ have bounded
first derivatives in $\eta$ there, by the mixed
covariance estimates just proved.
\end{proof}

There are two useful scales of variation in this lemma.
A common real displacement of all nodes changes the cost
near the origin at rate $\beta_m D$ when $\upsilon=o(1)$.
A real displacement of just one node has rate
$\beta_m D/m$ there. The limiting rates follow by
differentiating \eqref{eq:movinglimit}, since
$\EE_\Delta a_i=1/m$. We will use the approximation
to compute changes of cost. In an exponential the cost
itself will always be the exact cost \eqref{eq:Ixi}.

\section{A density estimate that survives collisions}
\label{sec:density}

\subsection{A block of primes for smoothing}

Here is the Fourier estimate used both for the local
limit and for the comparison in height. A block will
mean the primes in a fixed interval of positive length
of $x=\log(D/p)$. Several disjoint such intervals can be
specified in advance.

\begin{lem}\label{lem:block}
Consider a vector of $k$ complex coordinates obtained
by \eqref{eq:Y}, allowing repeated nodes, on a fixed
bounded set of $\eta$. One may instead adjoin to the
first $m$ coordinates in \eqref{eq:Y} the coordinates
$X_m(s+\xi_0),\ldots,X_{k-1}(s+\xi_0)$ for $k>m$.
On a block suppose the phases are independent with
angular densities bounded below by a positive constant
and of uniformly bounded $C^1$ norm. For the sum over
this block let $\chi$ be the characteristic function
after division by $\Omega$. Then for every fixed $u\ge0$
\begin{equation}\label{eq:fourierintegral}
   \int_{\R^{2k}}(1+|\lambda|^u)|\chi(\lambda)|\dd\lambda
                  \ll_u 1 ,
\end{equation}
and the integrals over $|\lambda|\ge B$ tend to zero
as $B\to\infty$ in the limit superior as $D\to\infty$.

In particular at a single point in any fixed compact
strip $\Re w>1/2$, a sufficiently large fixed finite
set of primes supplies a continuous bounded density
for $(g,g',\ldots,g^{(k-1)})$, uniformly in the point,
with uniform phases.
\end{lem}

\begin{proof}
In the units $q$ the first harmonics paired with a unit
real direction have amplitudes
\[
               \e^{sx}|Q(x)|+o(1),
\]
where $Q$ ranges over polynomials of degree at most
$k-1$ with coefficient norm bounded above and bounded
away from zero. Indeed the multipliers \eqref{eq:multip}
tend to one, and for an extra coordinate the multiplier
is $\e^{-\eta_0+o(1)}$. The remaining harmonics tend
to zero in the angular $C^2$ norm. Choose $k$ distinct
interior points in the interval of $x$. Interpolation
and the derivative bound for $Q$ give $k$ small fixed
subintervals such that on at least one of them the
amplitude is uniformly bounded below. There are
$\gg N$ primes there.

Put $r=|\lambda|/\sqrt N$. For these primes the
individual characteristic factors are bounded by
\begin{equation}\label{eq:threezones}
 \begin{cases}
       1-c_1r^2,&0\le r\le c_2,\\
       1-c_3,&c_2\le r\le C_1,\\
       C_2r^{-1/2},&r\ge C_1.
 \end{cases}
\end{equation}
For the first range the variance is bounded below by
the lower bound on the density and the first harmonic.
Use the Taylor expansion at zero after centring.
For the second, the uniform component of the angular
measure already gives a strict gap by compactness and
nonconstancy of the projected cosine. For the last,
the projected phase has exactly two nondegenerate
stationary points with derivative bounded below in
modulus by a constant times distance to those points.
Delete intervals of length $O(r^{-1/2})$ about them
and integrate by parts on the remainder. The integral of
the reciprocal squared distance is $O(\sqrt r)$, giving
the stated bound. The constant is independent of $C_1$.

Multiply over the selected primes. Take $C_1$ so large
that $C_2/\sqrt{C_1}<1/2$. The first range is bounded
by a Gaussian, the next two have exponentially small
integrals even with the polynomial weights and the
Jacobian of rescaling. This proves \eqref{eq:fourierintegral}.
The bound persists under convolution with any independent
law. To get the fixed block assertion, take a large fixed
$D$ in this proof and replace $s$ in the single-point
first harmonics by the real part of the point.
On a bounded interval of $x$ the estimates are uniform
on every compact interval of real parts in $(1/2,\infty)$.
The triangular change from the shifted to the ordinary
derivatives has determinant one. The imaginary part only
rotates the unweighted prime phases.
\end{proof}

\subsection{Local Gaussian approximation and weights}

\begin{prop}\label{prop:clt}
For the tilt attaining \eqref{eq:Ixi} in
Lemma~\ref{lem:moving}, the density of
$(Y(\xi)-Hb)/\Omega$ differs uniformly on $\C^m$
by $o(1)$ from the centred Gaussian density with the
same covariance. The covariance is the Hessian in $P$
of $F_\xi$ at the optimizer. If $\eta_i\to0$ and
$z/T\to e=\pm1$ it tends to $K_m$.
In this last case one can adjoin any fixed number of
the centred coordinates $X_j(s+\xi_0)/\Omega$, starting
at $j=m$. The limiting covariance is given by
\eqref{eq:K} with the indices extended.
\end{prop}

\begin{proof}
Under the tilt the block densities meet the hypotheses
of Lemma~\ref{lem:block} because the local exponents
are bounded in angular $C^1$ norm there. The centred
summands in the units $\Omega$ have sum of absolute
third moments $o(1)$ by \eqref{eq:localmoment} and
\eqref{eq:globalmoment}. The characteristic functions
therefore differ by $o(1)$ on bounded sets from the
Gaussian ones, by Taylor expansion of the factors.
The covariance assertion follows from the calculation
in Lemma~\ref{lem:moving}, using the same prime bounds
for extra monomials of fixed degree. The positive lower
bound for the covariance also follows directly from
the block. Fourier inversion using \eqref{eq:fourierintegral}
proves the proposition.
\end{proof}

We use the following density convention. If $V$ has a
density and $W$ is a weight, let $p_V(x;W)$ denote
the density of the measure $\EE[W\one_{\{V\in dx\}}]$.
Write $p_V(x)$ for $W=1$. At an optimal tilt with
coordinate vector $Y$, a weighted density at $Hb$
is multiplied by $\exp(-I)$ on returning to the
original measure. The weight itself is unchanged.

Here is a useful way of bounding its size. Divide the
primes into two sets, each containing a smoothing block.
If $W=|B_1+B_2|^u$, $u\ge1$, with $B_i$ depending on
the $i$-th set, the tilted weighted density is bounded by
\begin{equation}\label{eq:twoblocks}
             C_u\Omega^{-2m}
              \big(\EE_P|B_1|^u+\EE_P|B_2|^u\big).
\end{equation}
For the term $|B_1|^u$, condition on the first set
and apply the density bound to the other one.
The estimate holds as an inequality of measures and
hence pointwise for continuous versions. One may also
use products of weights by H\"older's inequality, first
on balls and then on their densities. In particular
fixed moments of $X_j/H$ and of the centred $X_j/\Omega$
are bounded in this sense, with the common factor
$\Omega^{-2m}$. Averages of the same coordinates over
the simplex are allowed by the integral triangle
inequality. This argument is why the local theorem for
a vector with a few coordinates will suffice even when
several derivatives enter the weight.

\section{From a list of levels to its density in space}
\label{sec:lists}

\subsection{An area formula}

Let $w_i=s+\xi_i$, after a common vertical translation.
For distinct positions and prescribed logarithms $z_i$
of $a$, the density, with respect to the product of
areas, of the expected number of ordered lists of
solutions $g(w_i)=z_i$ is
\begin{equation}\label{eq:rice}
      p_{(g(w_i))_i}\left((z_i)_i\,\mathrel{;}
                                  \prod_i |g'(w_i)|^2\right).
\end{equation}
We use this formula on the region $\Re w_0=s+O(1/R)$,
$|w_i-w_0|=O(h)$, for either $m$ positions or two.
The semicolon in the density separates the point and
the weight.

We give details because averaging a formula in several
independent levels does not by itself justify setting
all those levels equal. Test first on a continuous
function supported on a product of disjoint compact
position boxes in this region. The area formula for a
holomorphic function at each position and Fubini give
\eqref{eq:rice} after integration in the levels. The
tested count is continuous in the levels, counting
multiplicities. Indeed one can surround the finitely
many roots near the support by small disjoint circles
and apply Rouch\'e's theorem. Jensen's bound for $g-z_i$
with the same anchor as before gives an integrable
majorant for the product, locally in the levels.

For continuity on the density side use all the values
and first derivatives together. They give invertible
coordinates for interpolation with the positions each
taken twice, off the diagonals. The transformation to
divided differences of the exponentially weighted
function through order at most $2m-1$ is continuous and
invertible there. Lemma~\ref{lem:block} gives a continuous
density for a finite set of primes in these coordinates.
It is jointly continuous in the positions by Fourier
inversion, with a uniform integrable majorant on compact
sets off the diagonals. Its support for this fixed finite
set of primes is bounded on such compact sets. The
remaining variables have every required moment uniformly
on the position boxes. Condition on them and integrate
the first derivatives against the weight to obtain the
continuous weighted density. This proves the identity at
the desired levels. The same proof permits a bounded
continuous test of additional ordinary derivatives at
the start by including the extra repeated nodes.
Exhaust the complement of the diagonals by boxes and
use equality of the resulting measures.

At a fixed level there are almost surely no multiple
solutions on a compact set. Indeed on bounding the first
two derivatives by a large constant, a double solution
would give a grid point at mesh $\epsilon$ with both
$|g-z_i|$ and $|g'|$ of order $O(\epsilon)$. The density
bound on two coordinates gives probability $O(\epsilon^4)$
per point and there are $O(\epsilon^{-2})$ points. Let
the bound tend to infinity afterwards. A countable union
treats all the levels of $a$. Segments at the edges of
the strip and boundaries at fixed relative distance
have zero expected count by the one- and two-point
area formulas.

\subsection{The cancellation for a single logarithm}

Take $z_i=z$. The modulus of the complex determinant
from the $m$ values to \eqref{eq:Y} is
\[
          \frac{\prod_{j=0}^n j!}{|\Delta(\xi)|}
                      \exp\!\left(R\sum_i\Re\xi_i\right).
\]
This follows from the triangular matrix of Newton
interpolation. Define
\[
        L_i=[\xi_0,\ldots,\xi_n,\xi_i]
                        \{\e^{Rv}(g(s+v)-z)\}.
\]
On the fibre $Y=Hb$, differentiating the interpolation
remainder at $\xi_i$ gives
\[
        g'(w_i)=\e^{-R\xi_i}L_i\prod_{j\ne i}(\xi_i-\xi_j).
\]
The real Jacobian is the squared modulus of the complex
one. The exponential factors cancel exactly, leaving
\begin{equation}\label{eq:listdensity}
    \left(\prod_{j=0}^n(j!)^2\right)|\Delta(\xi)|^2
                     p_{Y(\xi)}\left(Hb\,\mathrel{;}\prod_i|L_i|^2\right).
\end{equation}
In particular no estimate of an additive error in a
value needs to be divided by a separation.

Define the constant
\begin{equation}\label{eq:B}
 B_m=\frac{\prod_{j=0}^{m-1}(j!)^2}
         {(2\pi)^m (m!)^{2m}\beta_m\sqrt{\det K_m}} .
\end{equation}
\begin{prop}\label{prop:list}
If $\max|\eta_i|=o(1)$ and $|z|/T\to1$, the intensity
\eqref{eq:listdensity} is
\begin{equation}\label{eq:list}
       (1+o(1))\beta_m B_m (R\sqrt N)^{2m}
                      |\Delta(\xi)|^2\e^{-I(\xi,z)} .
\end{equation}
The error is uniform down to arbitrarily small nonzero
separations. A constant times the main term is an upper
bound throughout the region of Lemma~\ref{lem:moving}.
\end{prop}

\begin{proof}
In \eqref{eq:simplex} for the $m+1$ nodes defining $L_i$
we have
\begin{equation}\label{eq:Li}
     m!L_i=\EE_\Delta\e^{Rv}\left(X_m(s+v)-R^m z\right).
\end{equation}
The first term on the right has moments in units $H$
bounded in the weighted density sense of \eqref{eq:twoblocks}.
The second has size $O(RH)$ and is $-R^mz(1+o(1))$
in the main region, including its sign in the difference.
Expand the weight, bounding each term with at least
one random factor by \eqref{eq:twoblocks} and H\"older.
One can do this on balls about the target first and then
pass to the continuous densities just constructed.
A bounded mark in a remainder can be replaced on each
ball by its supremum in modulus. No choice of conditional
measure on a null fibre is needed.
After factoring out $(RH/m!)^{2m}$ the error in the
tilted density is $o(\Omega^{-2m})$. The unweighted
density at the tilted mean is asymptotic to
$(2\pi)^{-m}\Omega^{-2m}(\det K_m)^{-1/2}$ by
Proposition~\ref{prop:clt}. Returning to the original
measure costs $\exp(-I(\xi,z))$. Use $RH/\Omega=R\sqrt N$
in \eqref{eq:listdensity}. The same bounds without
replacement give the asserted majorant.
\end{proof}

\section{One logarithm and the best positions in the disc}
\label{sec:flat}

For a start of depth $x=\Re w-s$ let
\[
 \xi(x,u)=(x,x+hu_1,\ldots,x+hu_n),\qquad
              I_x(u,y)=I(\xi(x,u),t+\ii y).
\]
The imaginary coordinates are relative to the start.
Define
\begin{align}
 E_h(y)&=\min_{u\in\disk^n} I_0(u,y),
                                          \label{eq:envelope}\\
 V_n(A)&=\int_{\disk^n}|\Delta(0,u)|^2
       \exp\!\left(-A\sum_{j=1}^n(1+\Re u_j)\right)\area^n(u).
                                          \label{eq:V}
\end{align}
In $I_x(u,y)$ the subscript denotes depth, while the
one-argument $I_0$ in \eqref{eq:bessel} denotes the
Bessel function. The precise flat term in Theorem~\ref{thm:sharp}
is
\begin{equation}\label{eq:S}
 \boxed{\displaystyle
 \cS=\frac{B_m}{n!} D^{m-1}R^m h^d V_n(A)\,
    \e^{-E_h(\phi)}
     \left(1+\exp\!\left(-\frac{2\pi\beta_m N}{T^2}
                                      (\pi-|\phi|)\right)\right).}
\end{equation}
The minimization in $E_h$ is continuous, in marked contrast
to the choice of the level $y$. Even the exponent for
the principal level is kept exact.

\subsection{Removing the depth}

On good cells a flat start gives one unordered set of
$n$ neighbours by Proposition~\ref{prop:geometry}.
Thus integrate \eqref{eq:listdensity} in the relative
positions and in $x\ge0$, divide by $n!$ and sum over
$y\in\phi+2\pi\Z$. Vertical stationarity accounts for
the starting ordinate. It suffices to take $x\le B/R$,
$|y|\le C_0T$ with large fixed constants. Indeed
Proposition~\ref{prop:geometry} gives these restrictions,
and Lemma~\ref{lem:bad} bounds the cost of their use and
of replacing a count by a list integral by
$O(h^d\e^{-A_2 N})$ for any prescribed $A_2$.

In units $N$, the cost on these compact ranges is
\begin{equation}\label{eq:flatlimit}
 C_m\exp\!\left(\frac{Rx}{1-s}\right)
            |e+\ii y/T|^{1/(1-s)}+o(1),
\end{equation}
uniformly, by Lemma~\ref{lem:moving}. Outside any fixed
neighbourhood of $Rx=y/T=0$ this gives a strict gap
over $C_m$. In making a comparison with \eqref{eq:S},
keep the factor $h^d$ on both sides. It is precisely
the factor from the relative areas and the Vandermonde,
$h^{2n+m(m-1)}$. All the other factors outside the
exponential in \eqref{eq:S} are bounded above and below
by powers of $D$, since $A=O(N/H)$ and $V_n$ has the
power asymptotic \eqref{eq:Vlarge} below. A polynomial
lower bound for $V_n$ also follows by restricting the
$u_j$ to disjoint discs near $-1$ of radii and mutual
separations comparable to $(1+A)^{-1}$. A gap in
\eqref{eq:flatlimit} therefore gives a negligible term.

For $Rx=o(1)$, $y/T=o(1)$ the derivative in $x$ is
$(\beta_m+o(1))D$, uniformly in $u$, with a positive
lower bound times $D$ in a fixed small neighbourhood.
Consequently the depth integral at such $y$ contributes
\begin{equation}\label{eq:depthfactor}
           \frac{1+o(1)}{\beta_m D}\,\exp(-I_0(u,y))
\end{equation}
to the integral of the exponential. This follows by
dominated convergence after the change to $\beta_m D x$,
with the part outside the neighbourhood bounded by
\eqref{eq:flatlimit}. The same argument with a bounded
continuous test gives the exponential depth law. We can
now use \eqref{eq:list} in the main region. Its prefactor
combined with \eqref{eq:depthfactor} gives
$B_mD^{m-1}R^m$.

\subsection{Why the minimum is a collision}

Put $\upsilon=y/T$, and first take $|\upsilon|$ at most
a small fixed constant. Subtract the cost at $u=0$
and divide by $NRh$. By Lemma~\ref{lem:moving},
\begin{equation}\label{eq:variation}
 \frac{I_0(u,y)-I_0(0,y)}{NRh}
       =\frac{\beta_m|e+\ii\upsilon|^{1/(1-s)}}{m}
                       \sum_j\Re u_j+o(1).
\end{equation}
This holds with two derivatives in $u$ and with one
$\upsilon$ derivative of the $u$ gradient. To see why
there is no loss for very small $h$, integrate the first
derivative along the segment from zero to $Rh u$ in
the variables of \eqref{eq:movinglimit}. A second
$u$ derivative of the quotient has an extra factor
$Rh=o(1)$.

In particular all minima are near the point with all
coordinates $-1$, and the nonzero normal derivative
forces every coordinate onto its boundary circle.
On that product of circles, in a fixed angle neighbourhood,
the Hessian of the quotient is uniformly positive.
The minimum is unique and permutation symmetry gives
\begin{equation}\label{eq:optangle}
        u_1=\cdots=u_n=u_*=-\e^{\ii\vartheta_h(y)},
             \qquad \vartheta_h(y)=o(1).
\end{equation}
Thus the best positions in the cost make the Vandermonde
zero when $n\ge2$. The concentration in the angles must
be computed before replacing the positional factor by
its value at the minimum.

\subsection{Which logarithm?}

For $y=o(T)$,
\begin{equation}\label{eq:Epp}
             E_h''(y)=(\beta_m+o(1))N/T^2.
\end{equation}
Indeed the second derivative of the minimized cost in
$\upsilon$ is the second derivative with angles fixed,
minus the quadratic term from the mixed derivatives
and the inverse angular Hessian. The first term is
$(\beta_m+o(1))N$ by \eqref{eq:movinglimit}.
The mixed derivatives are $O(NRh)$, and the inverse
angular Hessian has norm $O(1/(NRh))$, by
\eqref{eq:variation}. This identifies the error as
$O(NRh)=o(N)$ even when $Dh$ tends to zero.
We have the corresponding lower bound $E_h''(y)\gg N/T^2$
for sufficiently small fixed $|y|/T$.

By conjugation $E_h$ is even. For
$0\le y_1\le y_2\le2\pi$,
\begin{equation}\label{eq:fold}
  E_h(y_2)-E_h(y_1)
       =(\beta_m+o(1))\frac{N}{2T^2}(y_2^2-y_1^2).
\end{equation}
Only $y=\phi$ and the next closest level to zero
need be retained. For definiteness take the latter
to be $\phi-2\pi$ for $\phi\ge0$ and $\phi+2\pi$
otherwise. Beyond them the curvature lower bound gives
a cost gap $\gg N/T^2$ and then at least linear growth
in the number of steps, until \eqref{eq:flatlimit}
gives a fixed gap in units $N$. Here $N/T^2$ grows
faster than $\log D$. The two position integrals have
the same prefactor by the next section. By \eqref{eq:fold}
their relative weights, in this order, are proportional to
\begin{equation}\label{eq:weightsflat}
          1,\qquad
          \exp\!\left(-2\pi\beta_m(\pi-|\phi|)N/T^2\right)
\end{equation}
up to $o(1)$ in the normalized probabilities. This use
of \eqref{eq:fold} is valid even if the gap tends to
infinity, since then the second term is negligible.
At a negative real target the two contributions agree.

\section{The boundary integral and its limiting law}
\label{sec:boundary}

\begin{lem}\label{lem:disk}
For $y=o(T)$,
\begin{equation}\label{eq:diskcomparison}
  \int_{\disk^n} |\Delta(0,u)|^2
       \exp(E_h(y)-I_0(u,y))\area^n(u)\sim V_n(A).
\end{equation}
As $A\to\infty$,
\begin{equation}\label{eq:Vlarge}
     V_n(A)\sim A^{-n(n+2)/2}(2\pi)^{n/2}
                                \prod_{j=1}^n j! .
\end{equation}
After normalization the integrals in
\eqref{eq:diskcomparison} give the laws of
Theorem~\ref{thm:flatshape}, in their respective
angular coordinates.
\end{lem}

\begin{proof}
When $A$ is bounded the difference from the minimum
in \eqref{eq:variation}, restored to its original scale,
is $A\sum_j(1+\Re u_j)+o(1)$. This gives the result
by uniform comparison of the integrands.

Suppose $A\to\infty$. Use \eqref{eq:marks}. Integration
of the radial derivatives and of the angular Hessian
based at the exact minimum gives
\begin{equation}\label{eq:edgecost}
       I_0(u,y)-E_h(y)=\sum_j(r_j+v_j^2/2)+o(1)
\end{equation}
for bounded $r,v$. Indeed dividing the inward derivatives
by $A$ gives $1+o(1)$ near the minimum, and the angular
Hessian divided by $A$ tends to the identity there.
In a small fixed neighbourhood the cost difference
is bounded below by $c_1\sum_j(r_j+v_j^2)$. Outside it
there is a gap $\gg A$ by \eqref{eq:variation}.
The same statements hold for \eqref{eq:V} with $u_*=-1$.

The area factor for each neighbour is
$A^{-3/2}(1-r_j/A)\dd r_j\dd v_j$. Also
\[
     A^{n(n-1)/2}|\Delta(0,u)|^2\longrightarrow
                            \prod_{i<j}(v_i-v_j)^2.
\]
The scaled Vandermonde is bounded by a fixed polynomial
in $r,v$ since $\sqrt A |u_i-u_j|$ is at most
$|v_i-v_j|+|r_i-r_j|$ for $A\ge1$.
The resulting power of $A$ is $-n(n+2)/2=-(m^2-1)/2$.
The exponential bound gives dominated convergence and
the part with gap $\gg A$ is negligible even after
multiplying by this power of $A$ in the denominator.
For the Gaussian integral expand the Vandermonde as
a determinant of monic Hermite polynomials of degrees
$0,\ldots,n-1$. By their Rodrigues formula and integration
by parts their squared norms for the weight
$\e^{-x^2/2}$ are $\sqrt{2\pi}\,j!$. Expanding both
determinants now gives $(2\pi)^{n/2}\prod_{j=1}^n j!$.
This proves both assertions and the independent laws
for $r$ and $v$.
\end{proof}

\begin{proof}[Conclusion for flat starts on the torus]
Use \eqref{eq:depthfactor}, \eqref{eq:weightsflat}
and Lemma~\ref{lem:disk} in the list calculation. The
factors are exactly those of \eqref{eq:S}. The
localizations and limits hold jointly with bounded
continuous tests of depth and positions, by the same
integrable majorants. If $c\asymp1$,
$-N^{-1}\log\cS=C_m+o(1)$ by \eqref{eq:flatlimit}
and the power bounds on $V_n$. When $c\to0$, on the
good cells there is no rotation by
Proposition~\ref{prop:geometry}. The last assertion
of Lemma~\ref{lem:bad} gives
$\rho_{\rm r}=o(\rho_{\rm f})$ for arbitrary $h$
in this range.

For \eqref{eq:flatgerm} factor the normalized logarithm
on the good cell,
\begin{equation}\label{eq:Bfactor}
 \frac{g(w+hZ)-z}{RH h^m}
         =B(Z)Z\prod_{j=1}^n(Z-u_j).
\end{equation}
Apply \eqref{eq:simplex} to the $m$ nodes and one
more node at $hZ$. Let $W$ be a barycentre with uniform
simplex weights of $0,u_1,\ldots,u_n,Z$. Then
\begin{equation}\label{eq:Bformula}
 B(Z)=\frac{\e^{-Rh Z}}{m!RH}\EE_\Delta
           \e^{Rh W}\big(X_m(w+hW)-R^m z\big).
\end{equation}
On fixed discs this is $-z/(Tm!)+o(1)$ uniformly,
including at the nodes, by \eqref{eq:control}.
Since $RHh^m=o(1)$ and $z/T\to e$ in probability,
exponentiating proves the assertion.
\end{proof}

For later use these estimates continue to hold when
the lower depth boundary is moved by $o(1/D)$ in either
direction. For bounded $A$ one may also move the
relative radius by $o(1)$, and for $A\to\infty$ by
$o(1/A)$. The proof uses \eqref{eq:depthfactor}
and \eqref{eq:edgecost} with the lower limits changed
by $o(1)$ in the scaled variables. The continuous
limiting densities charge none of the boundaries.

\section{Two corrections in the disc integral}\label{sec:disk}

The disc integral can be calculated without a $2n$-fold
quadrature. If $I_k$ denotes the modified Bessel function
of integral order $k$, then
\begin{equation}\label{eq:Vdet}
  V_n(A)=n!\det\left(2\pi\int_0^1
         r^{j+k+3}\e^{-A}I_{|j-k|}(Ar)\dd r\right)_{0\le j,k<n}.
\end{equation}
Indeed expand the Gram determinant of $u,\ldots,u^n$
with weight $\exp(-A(1+\Re u))$ in the disc. The signs
$(-1)^{j-k}$ in the angular integrals cancel by diagonal
conjugation. In particular $V_n(0)=\pi^n/(n+1)$.

\begin{prop}\label{prop:corrections}
For fixed $n$, at the two ends of the range of $A$,
\begin{align}
   \frac{\e^{nA}V_n(A)}{V_n(0)}
       &=1+\frac{n+1}{4(n+2)}A^2+O_n(A^4)
                               &&(A\to0),\label{eq:Vsmall}\\
   \frac{A^{n(n+2)/2} V_n(A)}
        {(2\pi)^{n/2}\prod_{j=1}^n j!}
       &=1-\frac{19n}{8A}+O_n(A^{-2})
                               &&(A\to\infty).\label{eq:Vcorrection}
\end{align}
These are corrections to the integral. The relative
error in \eqref{eq:flatmain} need not be smaller than
the displayed corrections.
\end{prop}

\begin{proof}
At zero the ratio on the left is the Laplace transform
of $-\Re\sum u_j$ in the untilted disc law. By rotational
invariance only even powers contribute. Multiplying
$\det(u_i^j)_{1\le i,j\le n}$ by $\sum_i u_i$
raises each column in turn by one degree and sums
the results. Only the last column survives. Integrating
the squared determinant therefore gives
\[
                \EE|\textstyle\sum_j u_j|^2
                     =\frac{\|u^{n+1}\|_2^2}{\|u^n\|_2^2}
                     =\frac{n+1}{n+2}.
\]
The real part has half this variance, proving
\eqref{eq:Vsmall}.

At infinity use \eqref{eq:marks} with $u_*=-1$.
In addition to the factors in the limiting density,
each point contributes at order $A^{-1}$ the coefficient
\[
               -3r_j+r_jv_j^2/2+v_j^4/24 .
\]
The first term is from the area and the factor $|u_j|^2$,
and the other two are from the exponential. For each
pair, with $d_{ij}=v_i-v_j$,
\begin{align*}
   A|u_i-u_j|^2
      &= d_{ij}^2+A^{-1}\big((r_i-r_j)^2
           -(r_i+r_j)d_{ij}^2-d_{ij}^4/12\big)\\
      &\hspace{2em} +O\big(A^{-2}(1+r_i+r_j+|d_{ij}|)^8\big).
\end{align*}
Expand the products before dividing by a Vandermonde.
For $r_j\le A/2$ the exponent gives an integrable
majorant $\exp(-c_1\sum_j(r_j+v_j^2))$ on
$|v_j|\le\pi\sqrt A$. On replacing $A^{-1}$ by
$0\le t_0\le A^{-1}$, the functions
$\cos(\sqrt{t_0}v)$ and $(1-\cos(\sqrt{t_0}v))/t_0$
and their first two $t_0$ derivatives have polynomial
bounds in $v$ there, by the power series on a bounded
interval of $\sqrt{t_0}v$. The majorant for the whole
product and two derivatives thus gains only polynomial
factors. If any $r_j>A/2$ the cost is exponentially
large in the sense that the integrand is $O(\e^{-c_2 A})$
up to powers of $A$. The omitted parts of the limiting
integrals have the same bound. This proves the integrated
Taylor remainder, including at collisions.

To compute the coefficient put
$L_i=\sum_{j\ne i}(v_i-v_j)^{-1}$, $S_k=\sum_i v_i^k$
under \eqref{eq:gue}. The logarithmic derivative in
$v_i$ is $2L_i-v_i$. Integration by parts with
$v_i$ and $v_i^3$ gives
\[
          \EE S_2=n^2,\qquad \EE S_4=2n^3+n .
\]
Here $\sum v_i L_i=\binom n2$,
$\sum v_i^3L_i=(n-3/2)S_2+S_1^2/2$, and
$\EE S_1^2=n$ by separating the constant direction.
Consequently $\EE\sum_{i<j} d_{ij}^2=n^3-n$.
Also $\sum_i L_i^2=2\sum_{i<j}d_{ij}^{-2}$ since
all terms with three distinct indices cancel by partial
fractions. Integrating the derivative of $L_i$ times
the density, with the derivative acting on the product,
and summing gives
\[
           \EE\sum_{i<j}d_{ij}^{-2}=n(n-1)/4 .
\]
The products at issue are polynomials times a Gaussian
after the density is inserted, so there is no internal
boundary term. Using also the first two moments of the
independent exponentials, the total coefficient is
\[
   -3n+\frac{n^2}2+\frac{2n^3+n}{24}
    +\frac{n(n-1)}2-n(n-1)-\frac{n^3-n}{12}
       =-\frac{19n}8 .
\]
\end{proof}

\section{Matching the coefficient for a fixed target}
\label{sec:coincident}

There is an overlap with the small-radius law at a fixed
target. To describe it use the density $p_{\sigma,m}$
of $(g^{(j)}(\sigma)/j!)_{0\le j\le m}$ and recall
the coefficient of \cite[(3.1)--(3.5)]{PoulyPoints},
\begin{equation}\label{eq:Mm}
 M_m(a)=\int_s^{s+b}\sum_{y\in\phi+2\pi\Z}
   \int_\C |v|^{2m}p_{\sigma,m}(t+\ii y,0,\ldots,0,v)
                                     \area(v)\dd\sigma .
\end{equation}
For $m=1$ this is the intensity of individual starts
in \ref{case:torus}. For fixed $a\ne0$ and $m\ge2$
the leading small-radius term for $\rho$ there is
$h^d\pi^n M_m(a)/m!$.

\begin{prop}\label{prop:Mm}
For $m\ge1$ and $T\to\infty$, using \eqref{eq:scales}
with the given $m$,
\begin{equation}\label{eq:Mmasymp}
 M_m(a)\sim B_mD^{m-1}R^m\e^{-J_m(s,t+\ii\phi)}
        \left(1+\exp\!\left(-\frac{2\pi\beta_m N}{T^2}
                                      (\pi-|\phi|)\right)\right).
\end{equation}
For $m\ge2$, if $Dh$ is bounded, then on the torus and
under \eqref{eq:sharp} in height
\begin{equation}\label{eq:match}
      \frac{\rho}{h^d\pi^n M_m(a)/m!}
                 =\frac{\e^{nA}V_n(A)}{V_n(0)}+o(1).
\end{equation}
In particular the ratio tends to one for $Dh\to0$.
\end{prop}

\begin{proof}
At $\sigma$ on a compact subinterval of $(1/2,1)$
recalculate $D,R,N,q,H,\Omega$ using $|z|$ for $T$
and $\sigma$ for $s$, where $z=t+\ii y$. The density
of the ordinary derivatives is the density in the
shifted coordinates, since the triangular matrix has
diagonal one. Passing to Taylor coefficients of the
constrained coordinates contributes $\prod_{j=0}^n(j!)^2$.
On the fibre, $g^{(m)}=X_m-R^m z$. Thus
\eqref{eq:twoblocks} and Proposition~\ref{prop:clt},
allowing a rotation of the limiting optimizer, give
the integrand at $z$ in \eqref{eq:Mm} as
\[
       (1+o(1))\beta_m B_m (R\sqrt N)^{2m}
                  \exp(-J_m(\sigma,z)).
\]
The constants here use $\sigma$ as their parameter.
The error is uniform as $|z|\to\infty$.

Integrate first from $s$ to a fixed
$s_1\in(s,\min(1,s+b))$. By \eqref{eq:depthcost}
the result is equivalent to the left endpoint
integrand divided by $\beta_m D$ there. For domination
use $v_0=J_m(\sigma,z)-J_m(s,z)$. The derivative
of $\log D$ in $\sigma$ is $O(R)$ by \eqref{eq:scales},
while $dv_0/d\sigma\gg D$. Thus the change in the
power factor after substitution is bounded by a
constant times $\e^{v_0/2}$, and for bounded $v_0$
the scales have ratios tending to one.

For $\sigma\ge s_1$ only a compact interval up to a
large fixed abscissa is needed. Condition on all but
a fixed smoothing block as in Lemma~\ref{lem:bad}.
The weighted density is bounded by a constant times
a moment of the remaining variables restricted to
$|g_{\rm rest}|\ge |z|-O(1)$. For $s<s_0<s_1$,
the log moment generating function of any unit real
projection of this remainder at parameter $u\ge1$
is $O(u^{1/s_0})$. Split at $p=u^{1/s_0}$ and sum
the linear and quadratic bounds on the two sides.
H\"older and exponential Markov give
$O(\exp(-c|z|^{1/(1-s_0)}))$, negligible after summation.

At the left edge, $y\mapsto J_m(s,t+\ii y)$ is even
and convex. Use \eqref{eq:transverse} as in
\eqref{eq:fold}. Beyond $|y|=2\pi$ the resulting
linear lower bound on further growth of cost absorbs
the power factors in $D(s,|z|)$, which grow at most
polynomially in $|z|$. For bounded $y$ the scales can
be put back in terms of $T$ with relative error $o(1)$
outside the exact cost. This proves \eqref{eq:Mmasymp}.

Finally, by \eqref{eq:variation}, for bounded $A$,
$E_h(\phi)=J_m(s,t+\ii\phi)-nA+o(1)$.
Use $V_n(0)=\pi^n/m$ and $\rho_{\rm r}=o(\rho_{\rm f})$
in \eqref{eq:S} to obtain \eqref{eq:match}.
The height case uses the transfer proved below.
\end{proof}

\section{A pair integral for rotation}\label{sec:rotation}

Assume $c$ stays in a compact subinterval of $(0,\infty)$.
Recall that when the two logarithms differ,
Proposition~\ref{prop:geometry} reduces the count to
one prescribed neighbour. Its inclusion is a boundary
condition, so the density at the boundary will matter.
We give the formula first, and prove that the extrema
in it are well defined in Sections~\ref{sec:slope}--\ref{sec:locate}.

\subsection{The two levels}

Conjugate the configuration for $y<0$. Set
\begin{equation}\label{eq:rotparams}
 \delta_m=(-1)^m,\quad b_0=2\pi l,\quad
 a_0=b_0/c,\quad \tau=t/H,\quad \omega=|y|/H,\quad
                  \lambda=\beta_1 a_0^{s/(1-s)}.
\end{equation}
In these coordinates $z=H(\tau+\ii\omega)$.
The real part of the start is $\sigma=s+v/R$.
The decisive displacement and the two variables are
\begin{align}
       \xi&=-\delta_m h r\e^{\ii\theta},\qquad
                     0<r\le1,\quad-\pi<\theta\le\pi,\label{eq:decangle}\\
       Y_0&=g(\sigma),\qquad
       Y_1=\frac{\e^{R\xi}g(\sigma+\xi)-g(\sigma)}{\xi}.
                                                    \label{eq:Yrot}
\end{align}
At the two levels $z$ and $z+\ii\delta_m b_0$, the
target $Y/H$ is $B=(B_0,B_1)$, where
\begin{equation}\label{eq:Brot}
 B_0=\tau+\ii\omega,\qquad
 B_1=\frac{(\e^{R\xi}-1)B_0+
                         \ii\delta_m b_0\e^{R\xi}/H}{\xi}.
\end{equation}
Define the normalized transform and cost
\begin{align}
 F_{v,\xi}(P)&=N^{-1}\log\EE\exp(P\cdot Y/q),\qquad P\in\C^2,
                                                          \label{eq:rotF}\\
 j(v,r,\theta,\omega)&=\sup_{P\in\C^2}
                     \{P\cdot B-F_{v,\xi}(P)\}.           \label{eq:rotcost}
\end{align}
The dependence on $c$ is suppressed. In particular it
will be important that $r$ and $c$ occur in $j$ only
through their product.

\subsection{The lattice formula}

Use the two moment matrices of size two from
\eqref{eq:K}, with the Bessel argument replaced by
$\lambda\e^{sx}$. Call the block with $\mu'$ the
parallel block $K_\parallel$ and that with $\mu(v)/v$
the perpendicular block $K_\perp$. The tilt will be
imaginary, so the perpendicular block refers to the
real coordinates. Put
\[
 K=K_\perp\oplus K_\parallel,\qquad
 \kappa_\perp=(K_\perp^{-1})_{11},\qquad
 \kappa_\parallel=(K_\parallel^{-1})_{11}
\]
with indices $0,1$. For $\omega$ near the minimum let
\begin{equation}\label{eq:rotJ}
  J(\omega)=\min_\theta j(0,1,\theta,\omega),
       \qquad \theta(\omega)=\arg\min_\theta j(0,1,\theta,\omega).
\end{equation}
Use the unique minimum $\omega_*$ of $J$ near $a_0$,
specified in Proposition~\ref{prop:locate}. From each
of the two lattices
\begin{equation}\label{eq:lattices}
                      \frac{\pm\phi+2\pi\Z}{H}
\end{equation}
take consecutive points bracketing $\omega_*$. In case of
equality take that point and either of its two neighbours.
Let $\mathcal W$ be these four points with multiplicity.
For large $D$ all are positive. The two lattices record
the sign before conjugation. Even when they agree, the
two copies represent different starting levels.

The rotating term of Theorem~\ref{thm:sharp} is
\begin{equation}\label{eq:Rot}
 \boxed{\displaystyle
 \cR=\frac{R^2}{\sqrt N}\,
     \frac{a_0}{(2\pi)^{3/2}\lambda^2
                    \sqrt{\det K}\sqrt{\kappa_\perp}}\,
             \sum_{\omega\in\mathcal W}\e^{-N J(\omega)}.}
\end{equation}
The exact values in the sum are needed. The nearest
lattice point can already be many Gaussian widths from
the continuous minimum.

\subsection{Why direct use of the flat calculation fails}

At the optimum the coefficient of $Y_1$ in the tilt
tends to zero. The limiting polynomial in the exponent
has degree zero, although there are two constraints.
The neighbourhood used in Lemma~\ref{lem:primes}
would require a nonzero leading coefficient of degree
one. Moreover the linear polynomial at finite $D$
nearly vanishes at the smallest primes. We first locate
the extremum with a scalar tilt, then prove covariance
control in a shrinking neighbourhood of that tilt.
Only after this step will we use the full pair integral.

\section{Finding the tilt from the slope}\label{sec:slope}

It suffices, by Proposition~\ref{prop:geometry}, to consider
\begin{equation}\label{eq:rotcompact}
     0\le v\le B_2,\quad r_0\le r\le1,\quad
              \omega_{\min}\le\omega\le B_2,\quad -\pi<\theta\le\pi
\end{equation}
for sufficiently small fixed $r_0,\omega_{\min}>0$ and
sufficiently large fixed $B_2$, with room at the limiting
values $a_0$ of $\omega$. In particular $r$ is bounded
below by the derivative bound and the fixed change
$b_0$ in logarithm. When comparing with an integral on
all cells we use the moment bound on the discarded
cells in Lemma~\ref{lem:bad}.

Write $\rap$ for a quantity $O_B(R^{-B})$ for every
fixed $B>0$. These errors are used in locating the
extrema, not as additive errors in a final exponent.
With $u_\theta=\ii\e^{-\ii\theta}$, we have uniformly
with two derivatives in the parameters in \eqref{eq:rotcompact},
\begin{equation}\label{eq:Bslope}
              B_1=R(B_0-a_0u_\theta/r)+O(R/H).
\end{equation}
The error is $\rap$. The combination $B_0-B_1/R$
is thus almost independent of the starting level.

\subsection{The auxiliary problem}

Use only the first harmonics of $g$ and $X_1$ at $s$,
calling them $g_{\rm lin}$ and $X_{1,\rm lin}$. Write
$\Ft$ for their joint normalized log moment generating
function, with the normalization of \eqref{eq:rotF}.
Then
\begin{equation}\label{eq:slopevariable}
  g_{\rm lin}-X_{1,\rm lin}/R
      =-g_{\rm lin}'/R
      =\alpha\sum_p p^{-s}(\log p/R)U_p .
\end{equation}
The first two terms and this combination have a joint
law invariant under common rotation. There is a unique
$\lambda_D>0$ for which the parameter
\begin{equation}\label{eq:aux}
                  P_\theta=\lambda_D u_\theta(1,-1/R)
\end{equation}
gives the combination in \eqref{eq:slopevariable} mean
$H a_0 u_\theta$. Indeed the derivative of the scalar
normalized cumulant converges locally uniformly for
positive parameters to that of $\cF$ on constants.
This follows from Lemma~\ref{lem:primes} for the values
and gradients on compact sets. The scalar derivative
is strictly increasing, and the limiting equation has
solution $\lambda$ by \eqref{eq:power}. Bracketing the
solution gives $\lambda_D=\lambda+o(1)$.

For real $M_0,M_1$ independent of $\theta$ write
\begin{equation}\label{eq:means}
     \grad\Ft(P_\theta)=u_\theta(M_0,M_1),
     \qquad M_0-M_1/R=a_0,\qquad M_1=O(1).
\end{equation}
In the approximation \eqref{eq:Bslope} the mean equations
at $v=0$, $r=1$ are solved by
\begin{equation}\label{eq:roughcentre}
    \sin\theta_0=\tau/M_0,\qquad |\theta_0|<\pi/2,\qquad
                     \omega_0=M_0\cos\theta_0 .
\end{equation}
In particular $\theta_0=o(1)$ and $\omega_0=a_0+o(1)$.
Define the auxiliary cost
\begin{equation}\label{eq:j0}
       j_0=\lambda_D a_0-\Ft(P_\theta)
                   =C_1 a_0^{1/(1-s)}+o(1).
\end{equation}

\subsection{Precision of this approximation}

On any fixed compact set of $P$,
\begin{equation}\label{eq:rapF}
                 F_{0,\xi}(P)-\Ft(P)=\rap .
\end{equation}
The higher harmonics in \eqref{eq:Yrot} have sum of
absolute bounds $O((1+R)^C)$ before division by $H$.
Use the integral formula on the segment in the divided
difference. The displacement changes the first harmonic
of $Y_1/q$ by at most
$C h\e^{sx}x^2\exp(h|x|)$. For $p\le D$ the sum divided
by $N$ is $O(h)$ by the estimates of
Lemma~\ref{lem:primes}. For $p>D$ use the extra amplitude
in the response to a centred change in the exponent.
Indeed interpolate linearly between the two exponents.
The tilted mean of their difference, which is centred
under the original measure, is bounded by a constant
times the product of its supremum and the supremum of
the interpolated exponent. This follows by integrating
a covariance from zero to the given tilt. The resulting
sum divided by $N$ is again $O(h)$.
This proves \eqref{eq:rapF}. The same reasoning gives
the analogous statement for bounded $v$ if the auxiliary
linear harmonics are evaluated at $\sigma$ with the
shift $R$ kept fixed.

To obtain a gradient estimate at $P_\theta$, a bound
for the two Hessians on a ball of radius $R^{-3}$
is enough. Indeed take a difference quotient of length
$R^{-B-4}$ for any desired precision $O(R^{-B})$
and use \eqref{eq:rapF} to a sufficiently high power.
We supply these bounds next.

\section{The small primes in the slope calculation}
\label{sec:circle}

\begin{lem}\label{lem:rotreg}
For $P$ with $|P-P_\theta|\le R^{-3}$ and parameters
in \eqref{eq:rotcompact}, the Hessian of $F_{v,\xi}$
in $P$ is bounded above and below by fixed positive
multiples of the identity. As $v,\theta\to0$ it differs
by $o(1)$ from $K$ in Section~\ref{sec:rotation}.
The first and second derivatives in $v$ and the mixed
derivatives with $P$ are bounded. Derivatives through
order two involving $r$ or $\theta$ through the
displacement $\xi$, with $P$ held fixed when varying
the displacement, are $\rap$. In particular,
\begin{equation}\label{eq:auxgrad}
   \grad_P F_{0,\xi}(P_\theta)
                =u_\theta(M_0,M_1)+\rap .
\end{equation}
Proposition~\ref{prop:clt} and the weighted bounds
\eqref{eq:globalmoment}, \eqref{eq:twoblocks} hold in
this region for the two coordinates, centring at the
actual tilted means. The moment bounds include
$X_j$ at either position for fixed $j$.
\end{lem}

\begin{proof}
At $\xi=0$ and $P=P_\theta$ the coefficient in the
angular projection of the $k$-th harmonic at $p$ is
proportional to
\[
         \frac1k\left(1-\frac{R-k\log p}{R}\right)
                               =\frac{\log p}{R}.
\]
All harmonics share the same multiplier. Put
$x_k=R-k\log p$. For $\xi\ne0$ the factor $x_k$ in
$Y_1$ is replaced by
$x_k\int_0^1 \exp(t_0 x_k\xi)\dd t_0$.
In taking a real scalar product its complex multiplier
on the parameter is conjugated. Before division by $k$,
the change in the projected coefficient due to the
displacement and the variation of $P$ is at most
\begin{equation}\label{eq:multchange}
  C\big(R^{-3}(1+|x_k|)+h|x_k|^2/R\big)
                                      \exp(h|x_k|).
\end{equation}
For $p\le D$ the right side, relative to $k\log p/R$,
is $o(1)$ at $k=1$, uniformly even at $p=2$.
The full first-harmonic amplitude under the tilt
is thus comparable to
\begin{equation}\label{eq:rotintensity}
                  \e^{sx}\frac{\log p}{R},\qquad p\le D .
\end{equation}
Here $p^{-v/R}$ is bounded above and below.

At a bounded prime, after dividing by the first-harmonic
scale and removing the direction of projection, the
limiting curve is now
\[
                     \frac{\e^{\ii u}}{1-p^{-s}\e^{\ii u}} .
\]
It is a regular parametrization of a circle. This follows
also from the fractional linear map of the unit circle,
whose pole is outside the closed disc. The convergence
holds with two angular derivatives, since
\eqref{eq:multchange} after normalization allows a
polynomial in $k$ times $p^{O(kh)}$ and the geometric
decay remains. For growing $p\le D$ the curve is
uniformly close to a unit circle in $C^2$: the normalized
higher harmonic bounds including the angular derivatives
sum to at most
$C\sum_{k\ge2}(1+k)^C p^{-(k-1)(s-O(h))}$.
Hence the argument at a single maximum in
Lemma~\ref{lem:primes} gives \eqref{eq:localmoment}
with \eqref{eq:rotintensity} in place of $v_p$ for
large positive $x$.

Above $\sqrt D$ the factor $\log p/R$ in
\eqref{eq:rotintensity} is at least $1/2$. Below
$\sqrt D$ the additional loss in summing the variance
bounds is at most a power of $R$, absorbed by
$D^{-(1-s)/2}$. For $p>D$ the direct square bounds
of Lemma~\ref{lem:moving} apply. The argument is unchanged
for the auxiliary linear cumulant, with all higher
harmonics removed. In particular both Hessians are
bounded, so \eqref{eq:auxgrad} follows from
\eqref{eq:rapF}.

As in Lemma~\ref{lem:moving}, differentiating once or
twice in $v$ introduces only powers of $k\log p/R$.
Differentiating in either displacement parameter also
introduces a factor $h$ times a polynomial in
$1+R+k\log p$ with the exponential allowance in
\eqref{eq:multchange}. For the covariance terms use
angular Lipschitz estimates with the concentration just
proved, and for single means use the extra amplitude
above $D$. Consequently the $v$ derivatives are bounded
and all derivatives involving displacement are $\rap$.
These calculations at fixed $P$ do not differentiate
$P_\theta$.

On the fixed prime blocks the two coordinates divided
by $q$ have first harmonic vector tending uniformly to
$\e^{sx-v}(1,x)U_p$. The covariance lower bound follows
by interpolation as in Lemma~\ref{lem:block}. When
$v,\theta\to0$ we get the matrix $K$ from the two
angular projections at the imaginary parameter
$\ii\lambda$. The tails just estimated justify integration
of the limiting moments against $\e^{-x}\dd x$.
This argument only uses the moment integrals at that
parameter. The largest centred prime contribution in
units $q$ remains $o(\sqrt N)$, since the new loss is
at most a power of $R$. The block proof, the Lyapunov
argument and the two-block moment calculation apply
verbatim with the new bounds.
\end{proof}

Another consequence used in the localization is
\begin{equation}\label{eq:vaux}
 -\partial_v F_{v,\xi}(P_\theta)=
    \lambda\e^{-v} f_{\rm c}'(\lambda\e^{-v})+o(1),
                     \qquad f_{\rm c}(r)=\cF(r e_0).
\end{equation}
Indeed on fixed blocks the tilt sees only the first
coordinate to leading order and the extra factor is
$\e^{-v}$. The bounds in the proof allow the derivative
to pass to the limit. The right hand main term is
bounded below on \eqref{eq:rotcompact} and at $v=0$
equals $\lambda a_0$.

\section{Localization before the Gaussian calculation}
\label{sec:locate}

Set $\eta=R^{-12}$ in this section. Angular differences
are measured on the circle near $\theta_0$.
A box of radius $\eta$ means
\[
      v,\ 1-r,\ |\theta-\theta_0|,\ |\omega-\omega_0|
                                                   \le\eta .
\]

\begin{prop}\label{prop:locate}
On \eqref{eq:rotcompact} outside this box a bounded test
parameter $P$ in the region of Lemma~\ref{lem:rotreg}
gives
\begin{equation}\label{eq:outside}
           P\cdot B-F_{v,\xi}(P)\ge j_0+c_1\eta^2.
\end{equation}
Inside the box, also with any fixed enlargement factor,
the true optimizer is unique,
$P=P_\theta+O(R\eta)$, and
\begin{align}
 j_v&=\lambda a_0+o(1),\qquad
                 j_r=-\lambda a_0+o(1),\label{eq:vr}\\
 R^{-2}\grad^2_{\theta,\omega} j &=
        \begin{pmatrix}a_0^2\kappa_\perp&0\\
                         0&\kappa_\parallel\end{pmatrix}
                       +o(1).\label{eq:rotH}
\end{align}
At $v=0$, $r=1$ there is a unique minimum in
$(\theta,\omega)$ in the box. Its coordinates
$(\theta_*,\omega_*)$ differ from $(\theta_0,\omega_0)$
by $\rap$, and the cost there is $j_0+\rap$.
For $|\omega-\omega_0|\le\eta$ the minimizing angle
in \eqref{eq:rotJ} is unique and
\begin{equation}\label{eq:latticeH}
              J''(\omega)=(\kappa_\parallel+o(1))R^2 .
\end{equation}
\end{prop}

\begin{proof}
The test $P_\theta$ gives
\begin{equation}\label{eq:roughbound}
  P_\theta\cdot B-F_{v,\xi}(P_\theta)
       \ge j_0+c_2(1-r+v)-\rap
\end{equation}
by \eqref{eq:Bslope}, \eqref{eq:rapF} and
\eqref{eq:vaux}. Indeed the target term is
$\lambda_D a_0/r+\rap$. If $1-r+v\ge\eta^2$ we are done
with the outside bound. Otherwise \eqref{eq:auxgrad}
and the mixed derivative bound give
\[
          \grad_{P_0}F_{v,\xi}(P_\theta)
                         =M_0u_\theta+O(\eta^2)+\rap .
\]
When either angle or level is outside the box,
$|B_0-M_0u_\theta|\gg\eta$. Near \eqref{eq:roughcentre}
this is the inverse function theorem in two real variables,
since $M_0$ stays away from zero and $\theta_0=o(1)$.
Away from that neighbourhood use compactness and
$\omega\ge\omega_{\min}>0$. Vary $P_0$ in the direction
of the discrepancy by a small fixed multiple of $\eta$.
The Hessian upper bound in Lemma~\ref{lem:rotreg} then
gives a gain $\gg\eta^2$. This proves \eqref{eq:outside}
with no need to exhibit the optimizer at distant points.

In the enlarged box,
$|\grad_P F_{v,\xi}(P_\theta)-B|=O(R\eta)$
by \eqref{eq:means}, \eqref{eq:Bslope} and
\eqref{eq:auxgrad}. The Hessian lower bound on the
$R^{-3}$ ball places the maximum in its interior at
distance $O(R\eta)$ from $P_\theta$. Indeed the value
on a sphere of sufficiently large constant times $R\eta$
is lower than at the centre, and concavity excludes
the exterior. Strict concavity on this sphere and its
interior gives uniqueness. The envelope derivative in
$v$ follows from \eqref{eq:vaux}, with the mixed bound
for the change in $P$. For $r$, use
\[
          \partial_r B_1=R a_0u_\theta/r^2+O(R/H),
            \qquad P_1=-\lambda_Du_\theta/R+o(1/R).
\]
The displacement derivative of the cumulant is $\rap$.
This proves \eqref{eq:vr}.

For a parameter $b_1=\theta$ or $\omega$, differentiating
the mean equation gives
\[
 \partial_{b_1}P=(\grad_P^2F_{v,\xi})^{-1}
             \big(\partial_{b_1}B-\partial_{b_1}\grad_P F_{v,\xi}\big)
\]
where the last derivative holds $P$ fixed. All such mixed
derivatives of the cumulant are zero or $\rap$.
The derivatives of $B_0$ are bounded and
\[
    R^{-1}\partial_\theta B_1=-a_0+o(1),\qquad
    R^{-1}\partial_\omega B_1=\ii+o(1).
\]
Second derivatives of $B$ paired with $P$ contribute
$o(R^2)$. Inverting the limiting covariance gives
\eqref{eq:rotH} since the two displayed directions are
in different blocks.

At $(0,1,\theta_0,\omega_0)$ the mean discrepancy at
$P_{\theta_0}$ is $\rap$. Consequently the exact optimizer
there differs by $\rap$ from that test. The cost differs
from $j_0$ by $\rap$, and both the $\theta$ and the
$\omega$ derivative are $\rap$. For the latter two
assertions differentiate the target with $P$ held at
$P_{\theta_0}$, using $B_0-B_1/R=a_0u_\theta+\rap$
at $r=1$. The angular derivative is perpendicular to
$u_{\theta_0}$ and the level derivative vanishes in
the approximation. Strict convexity from \eqref{eq:rotH}
now gives the stated minimum, and \eqref{eq:outside}
separates the other positions in \eqref{eq:rotcompact}.

For clarity, when $|\omega-\omega_0|\le\eta$ the angle
minimizer is first found within a fixed multiple of
$\eta$ by the positive second derivative in $\theta$
and the $o(R^2)$ mixed derivative. To exclude more
distant angles even at these fixed levels, observe
that the cost at this local minimizer is at most
$j_0+C_3 R^2\eta^2$. Repeat the outside argument at
angular distance $C_4 R\eta$, varying $P_0$ by a
small multiple of $C_4R\eta$. It gives a larger cost
for $C_4$ large. In between, \eqref{eq:rotH} still
applies since its proof only needs the discrepancy
$O(R^2\eta)$ in the mean equation to be $o(R^{-3})$
and $o(1/R)$. This proves global angular minimality.
Eliminating the angular coordinate from \eqref{eq:rotH}
by the Schur complement gives \eqref{eq:latticeH}.
\end{proof}

The last angular argument is useful when one needs
uniformity even near the sides of the box. In the
actual sum the leading lattice points are much closer
to the optimum than any fixed power of $1/R$.

\section{Integrating the pair and summing the levels}
\label{sec:spacing}

\subsection{Three continuous variables}

By \eqref{eq:decisive} the desired expected count equals
the integral for pairs at the indicated levels, summed
over the two lattices and restricted to \eqref{eq:rotcompact},
up to $O(\e^{-A_2 N})$ for $A_2$ as large as needed.
A pair seen from a different start is a different
contribution, as prescribed in \eqref{eq:test}. There is
no list factorial. The real Jacobian of \eqref{eq:Yrot}
in the two values is $\e^{2R\Re\xi}/|\xi|^2$.
The volume element from the two positions after vertical
averaging is $(\dd v/R)h^2 r\dd r\dd\theta$.

On the complement of the box in
Proposition~\ref{prop:locate} use the test in
\eqref{eq:outside} to bound the weighted density
\eqref{eq:rice}. Lemma~\ref{lem:rotreg} bounds its
nonexponential factors by powers of $D$ by splitting
into two blocks. In particular this does not assume a
local limit at a point far from the mean. There are
$O(H)$ levels in the compact region. Their total outside
the box is at most
\begin{equation}\label{eq:outsiderot}
            D^{O(1)}\exp(-N(j_0+c_1\eta^2)).
\end{equation}

In the box tilt with the true optimizer. At the two
positions $g'=X_1-Rg$ has leading term $-Rz$ in
the weighted density, since $|z|\sim H a_0$,
the difference in the two logarithms is bounded and
$X_1$ has bounded moments in units $H$ by
\eqref{eq:twoblocks}. Thus the density times the volume
element for a fixed $\omega$ is
\begin{equation}\label{eq:pairdensity}
  (1+o(1))\frac{(RH a_0)^4}{(2\pi)^2\Omega^4\sqrt{\det K}}
      \e^{-N j(v,r,\theta,\omega)}
                        \frac{\dd v}{R}\frac{\dd r}{r}\dd\theta .
\end{equation}
We used $R|\xi|=o(1)$. The two real coordinates of the
start are treated differently. The real part is integrated
at an endpoint and the imaginary part gives the unit
height by stationarity.

At $|\omega-\omega_0|\le\eta/2$, integration of the
exponential around $(0,1,\theta(\omega))$ multiplies
$\exp(-NJ(\omega))$ by
\begin{equation}\label{eq:widths}
  (1+o(1))\frac1{R N\lambda a_0}
      \cdot\frac1{N\lambda a_0}
      \cdot\frac{\sqrt{2\pi}}{R\sqrt N\,a_0\sqrt{\kappa_\perp}} .
\end{equation}
Indeed \eqref{eq:vr} gives integrable exponential bounds
after rescaling $v$ and $1-r$, uniformly in the angle.
At $v=0,r=1$ use \eqref{eq:rotH} in the angle alone,
giving Gaussian domination. The gaps from the boundaries
of the integration box in the scaled variables tend to
infinity, since $\theta(\omega)-\theta_0=o(\eta)$
on this range. These arguments give dominated convergence
also for bounded continuous tests. Levels further out
in the box cost at least $j_0+c_2 R^2\eta^2$ by
\eqref{eq:rotH} and \eqref{eq:vr}, reducing $c_2$ if
needed.

\subsection{Two independent choices of sign}

One sign has already been fixed by parity in
\eqref{eq:decisive}. The other, the sign of $y$, is
retained in the two lattices. Each lattice has a point
within $\pi/H$ of $\omega_*$. Its cost is at most
$j_0+\rap$ by \eqref{eq:latticeH}, so
\eqref{eq:outsiderot} is negligible relative to
this single contribution. But
\begin{equation}\label{eq:coarse}
             \frac{NR^2}{H^2}
                    =\frac{D^{2s-1}R^3}{\alpha^2}
                       \longrightarrow\infty .
\end{equation}
After the bracketing points, the next step on either
side costs at least $c_3 NR^2/H^2$ more in the
exponent. Subsequent costs grow at least quadratically
in the number of steps from the bracket by the positive
lower bound in \eqref{eq:latticeH}. At exact equality
with a lattice point one can compare both adjacent
points directly to that minimum. The sum of all discarded
terms is negligible relatively, even if the two lattices
are extremely close.

Combining \eqref{eq:pairdensity} and \eqref{eq:widths}
and using $\Omega=H/\sqrt N$ proves \eqref{eq:Rot}
and \eqref{eq:rotmain} for the random model. For a check
on the constant, \eqref{eq:power} in degree zero gives
\[
       (K_\perp)_{00}=a_0/\lambda,\qquad
       (K_\parallel)_{00}=(1-s)a_0/(s\lambda).
\]
Inverting these two blocks gives an alternative expression
for the constant multiplying $R^2/\sqrt N$,
\[
          \frac{\sqrt{s\kappa_\parallel/(1-s)}}
                            {(2\pi)^{3/2}\lambda}.
\] Finally \eqref{eq:j0}
gives the second rate in \eqref{eq:costs}.

\begin{cor}\label{cor:rotlaw}
For a rotating start choose $\omega$ with its lattice
label from $\mathcal W$ with weights proportional to
$\exp(-NJ(\omega))$. This gives the law of the labelled
level up to $o(1)$ in total variation. Given these
weights, the following marks are asymptotically independent
of the level and of one another,
\begin{equation}\label{eq:rotmarks}
   D\lambda a_0(\Re w-s),\qquad N\lambda a_0(1-r),\qquad
      R\sqrt N\,a_0\sqrt{\kappa_\perp}(\theta-\theta(\omega)).
\end{equation}
Their limiting laws are two exponentials of mean one
and a real standard Gaussian, respectively. The statement
means that the joint expectations of bounded continuous
tests of these marks, multiplied by any function of the
labelled level of modulus at most one, differ by $o(1)$
from the product prediction. The same holds in height
under $D=o(L)$.
\end{cor}

\begin{proof}[Proof on the torus and conclusion of Theorem~\ref{thm:rotshape} there]
The marked form of \eqref{eq:widths} proves the corollary.
In particular the decisive solution has distance
$h(1-O_{\PP}(1/N))$. The splitting in
\eqref{eq:signsplit} has relative size $\gg1/H$, larger
than this margin. For even $m$ the other sign stays
outside with probability tending to one. The closer one
has $k=l\,\sgn y$ in \eqref{eq:period}, so
$Z_k=-2\pi\ii k H/(cz)+o(1)$ tends to $-1$ for either
sign of $y$. For odd $m$
both are included. The next levels lie a fixed relative
distance outside by \eqref{eq:affine}. The logarithm
is injective and has nonvanishing derivative on every
fixed rescaled disc by the proof of
Proposition~\ref{prop:geometry}. Substituting
$\omega=a_0+o_{\PP}(1)$ into \eqref{eq:affine} gives
\eqref{eq:rotgerm} after conjugation when necessary,
and the limiting positions follow. The proof allows
changes $o(1/D)$ in the depth boundary and $o(1/N)$
in the relative radial boundary, by the same continuous
limiting laws.
\end{proof}

\section{The location and width of the transition}
\label{sec:transition}

\subsection{Width despite the lattice}

Hold the target fixed temporarily, so that $c$ varies
through the radius alone. The two expected counts on
the torus are continuous in $c>0$ near $c_*$. For a
fixed radius the boundary events in the distance test
have measure zero by \eqref{eq:rice}, and equality in
\eqref{eq:test} has measure zero by the same calculation
with one position and a continuous density of value and
derivative. In the distance test only pairs at distance
near $h$ matter. One may apply the two-node block proof
at any abscissa in a compact strip by using the local
scale $\alpha D^{-\sigma}$ at that abscissa. Jensen's
bound gives dominated convergence. The rates
\eqref{eq:costs} on opposite sides of $c_*$ give a point
$c_D$ of equality by continuity. Every such point in a
fixed small neighbourhood tends to $c_*$.

For $c\to c_*$ and $|\Delta c|\le C'/N$, we claim
\begin{align}
       \log\frac{\cS(c+\Delta c)}{\cS(c)}&=o(1),
                                               \label{eq:Schange}\\
       \log\frac{\cR(c+\Delta c)}{\cR(c)}
           &=\frac{\beta_m N}{c_*}\Delta c+o(1).
                                               \label{eq:Rchange}
\end{align}
For the first, changing $c$ at fixed $u$ in
\eqref{eq:envelope} costs $O(N|\Delta c|/H)$ by the
gradient bound of Lemma~\ref{lem:moving}.
The free minimum satisfies the same bound.
Also $|(\log V_n)'|\le2n$ by differentiation under
the integral, and $A=O(N/H)$ varies proportionally
to $c$. This proves \eqref{eq:Schange}.

For the second, at $r=1$ we have $\partial_c j=j_r/c$
by \eqref{eq:rotcost}. Taking the angular minimum with
$\omega$ fixed gives
\begin{equation}\label{eq:Jslope}
          \partial_c J(\omega)=-\lambda a_0/c+o(1)
                         =-\beta_m/c_*+o(1)
\end{equation}
throughout the inner box. The last equality uses
$\lambda a_0=\beta_1 a_0^{1/(1-s)}$ and
\eqref{eq:cstar}. To keep the set of lattice points
fixed throughout this calculation, use all the points
with $|\omega-\omega_0|\le\eta/3$ at the initial $c$.
The omitted contribution is relatively negligible
by \eqref{eq:outside} and \eqref{eq:latticeH} also for
the new $c$. Indeed $\omega_0$ changes by $O(|\Delta c|)$.
Differentiate the scalar equation for $\lambda_D$,
whose derivative in that parameter is bounded below
by the block covariance, and then \eqref{eq:means} and
\eqref{eq:roughcentre}. The auxiliary and true centres
differ by $\rap$. Thus the retained points contain
the leading lattice terms throughout the displacement.
Integrating \eqref{eq:Jslope} at each fixed lattice point
and using continuity of the prefactor in \eqref{eq:Rot}
proves \eqref{eq:Rchange}.

At equality of the expected counts the ratio
$\cR/\cS$ tends to one. The two changes now prove
\eqref{eq:logistic} on the torus. For $\Delta c=o(1)$
sum the estimates in steps of length $1/N$ and one
shorter step. Uniformity gives an error
$o(1+N|\Delta c|)$, proving uniqueness of the centre
to $o(1/N)$ in the stated sense. Since all these
arguments concern the two explicit terms, the relative
height estimates will give the same transition without
any continuity assumption on counts in height.

\subsection{A smooth approximation to the two costs}

We now seek the location of the centre in powers of
$1/R$. Throughout this calculation $s$ may range over
any fixed compact subinterval of $(1/2,1)$, with
$m$ fixed. The estimates so far are uniform there.
Write $\delta=1-s$, $u=\log(c/c_*)$,
$a_*=2\pi l/c_*$ and $\lambda_*=\beta_1a_*^{s/\delta}$.
Thus $\lambda_* a_*=\beta_m$. We shall use
$\epsilon$ as a real variable near zero, ultimately
equal to $1/R$.

Fix a smooth cutoff $0\le\chi\le1$, equal to one on
$[-1/3,1/3]$ and supported in $(-1/2,1/2)$. Put
$w_\epsilon(x)=\chi(\epsilon x)/(1-\epsilon x)$,
extended by zero off the support. Define
\begin{align}
 F_\epsilon^{\,0}(P)&=\int_\R w_\epsilon(x)
          \e^{-x}f_0(\e^{sx}|P(x)|)\dd x,\label{eq:Feps}\\
 B_\epsilon(v)&=\int_\R w_\epsilon(x)
          \e^{-x}f_0(v\e^{sx}(1-\epsilon x))\dd x .
                                                   \label{eq:Beps}
\end{align}
Let $v_\epsilon=(\epsilon^n,\epsilon^{n-1},\ldots,1)$.
The two real optimizations of interest are
\begin{align}
 p_{\rm f}(s,\epsilon)&=\max_{P\in\R^m}
              (v_\epsilon\cdot P-F_\epsilon^{\,0}(P)),
                                                   \label{eq:pf}\\
 p_{\rm r}(s,\epsilon,u)&=\max_{v>0}
              (v a_*\e^{-u}-B_\epsilon(v)).         \label{eq:pr}
\end{align}
Both are smooth near $\epsilon=u=0$. At zero the
Hessians in the optimizing variables are nonsingular.
The critical points given by the implicit function
theorem give the maxima by strict convexity of the
integrals.

For smoothness, at positive arguments $b\ge1$ we have
$|f_0^{(j)}(b)|\ll_j b^{-j}$ for $j\ge2$.
These are cumulants of the cosine, unchanged up to
sign on replacing it by one minus the cosine for
$j\ge2$. The latter variable has $k$-th moment
$O_k(b^{-k})$ by the Gaussian comparison of
Section~\ref{sec:optimize}. Expand the cumulant in
moments. For $x$ large positive the leading coefficient
of a polynomial near $P_*$ is bounded away from zero,
and on the support $1-\epsilon x\ge1/2$. Thus any
fixed order of differentiation has an integrable
bound with polynomial factors in $x$ against exponential
decay. For large negative $x$ use the quadratic zero
of $f_0$. At polynomial roots use the analytic even
function of the real argument. The same reasoning gives
smoothness of the limiting optimizers in $s$.

At $\epsilon=1/R$ and $u$ in a fixed small neighbourhood
of zero we have
\begin{equation}\label{eq:rapidprices}
   -N^{-1}\log\cS=p_{\rm f}(s,1/R)+\rap,\qquad
   -N^{-1}\log\cR=p_{\rm r}(s,1/R,u)+\rap .
\end{equation}
Recall $\rap$ means $O_B(R^{-B})$ for every fixed $B$.
Here is the prime approximation in detail. For a desired
precision keep $|x|\le C_B\log R$ by the tail bounds
of Lemma~\ref{lem:primes}. Use the classical prime
number theorem
$\pi(v)=\operatorname{li}(v)+O_A(v/(\log v)^A)$
for every fixed $A$. On the truncated range the
supremum and total variation of the first-harmonic
summand are bounded by a fixed power of $R$ by
\eqref{eq:basicbessel}. Partial summation with $A$
sufficiently large therefore replaces the prime sum
divided by $N$ by the integral with density
\begin{equation}\label{eq:primeexp}
                  \e^{-x}\frac{R}{R-x}\dd x .
\end{equation}
Inserting the cutoff and extending the integral back
to $\R$ affects only tails below the chosen precision.
In particular we never integrate through a pole at
$x=R$.

For the flat cost at depth zero and the principal
level this gives \eqref{eq:Feps}. Indeed higher
harmonics and displacements $O(h)$ cost $\rap$ on
compact sets by the calculation of \eqref{eq:rapF}
with fixed extra powers of $x$. The target after
multiplying by $e$ differs from $v_\epsilon$ by $\rap$
by \eqref{eq:b}. The approximation holds for each
fixed configuration in the polydisc, uniformly there.
The complex optimization of the approximation has a
real optimizer by conjugation and uniqueness. For
rotation use the scalar problem of \eqref{eq:j0},
in which the multiplier $\log p/R$ gives the extra
factor $1-\epsilon x$ in \eqref{eq:Beps}. By
Proposition~\ref{prop:locate} and \eqref{eq:latticeH}
the cost of the best lattice point differs from $j_0$
by $\rap$, since $R^2/H^2$ does. Finally the logarithms
of the prefactors divided by $N$ are $\rap$ in both
problems. This proves \eqref{eq:rapidprices}.
Such errors in the normalized costs can still have a
large effect on the counts.

\subsection{One translation gives every coefficient}

There is a simplification in \eqref{eq:pf}. After
solving once for $P_*$, it suffices to solve just one
scalar equation for all orders of the expansion.
Write $P_{[b_0]}(x)=\e^{s b_0}P_*(x+b_0)$ as in
Lemma~\ref{lem:dual}. Choose $b_0$ near zero by
\begin{equation}\label{eq:singletranslation}
              \partial_n F_\epsilon^{\,0}(P_{[b_0]})=1 ,
\end{equation}
where $\partial_j$ differentiates in the coefficient
of $x^j$. At $\epsilon=0$ the left side is
$\e^{\delta b_0}$ by translation and
\eqref{eq:orthog}. Hence $b_0$ exists and is smooth.
For $j<n$, at this same polynomial,
\[
     \partial_j F_\epsilon^{\,0}
                 -\epsilon\partial_{j+1}F_\epsilon^{\,0}
        =\partial_j\cF+O_A(|\epsilon|^A)=O_A(|\epsilon|^A)
\]
for every fixed $A$. The difference cancels the
denominator in $w_\epsilon$ and the omitted tails are
exponentially small in $1/|\epsilon|$. The translated
lower moments vanish. Induction downwards recovers
$v_\epsilon$ to every order. The inverse Hessian is
locally bounded, so $P_{[b_0]}$ gives the optimizer
to the same accuracy.

At $\epsilon=0$ the difference $p_{\rm r}-p_{\rm f}$
is $\delta\beta_m(\e^{-u/\delta}-1)$. There is thus a
smooth function $U(s,\epsilon)$ with $U(s,0)=0$ and
\begin{equation}\label{eq:implicitU}
       p_{\rm r}(s,\epsilon,U(s,\epsilon))=p_{\rm f}(s,\epsilon).
\end{equation}
The derivative in $u$ at $\epsilon=u=0$ is $-\beta_m$.
It follows from \eqref{eq:rapidprices} at the centre that
\begin{equation}\label{eq:allorders}
                    \log(c_D/c_*)=U(s,1/R)+\rap .
\end{equation}
In particular every Taylor coefficient is independent
of the cutoff, the phase and sign of the target and
the parameter $\alpha$.

\subsection{First displacement}

Write $\cF_j(P)$ for \eqref{eq:functional} with an
extra factor $x^j$ in the integral. Put
\begin{align}
    B_{\rm f}&=(P_*)_{n-1}-\cF_1(P_*),\label{eq:Bflat}\\
    B_{\rm r}&=\int_\R x\e^{-x}
             \{v\mu(v)-f_0(v)\}\dd x,\quad v=\lambda_*\e^{sx},
                                                     \label{eq:Brotcorr}\\
    \gamma_m(s)&=\frac{B_{\rm r}-B_{\rm f}}{\beta_m}.
                                                     \label{eq:gamma}
\end{align}
These two corrections are the $\epsilon$ derivatives
of \eqref{eq:pf} and \eqref{eq:pr} at $\epsilon=u=0$.
Differentiate at fixed optimizer since the gradient
of the objective vanishes there. For \eqref{eq:pf}
only the penultimate target component has nonzero
derivative. For \eqref{eq:pr} differentiating the
argument and the denominator produces the difference
in \eqref{eq:Brotcorr}. Thus $U_\epsilon(s,0)=\gamma_m(s)$,
giving \eqref{eq:drift}. Also, at $c=c_*$,
\begin{equation}\label{eq:atstar}
      \log(\cR/\cS)=-\beta_m\gamma_m(s)N/R+O(N/R^2).
\end{equation}
This leaves two questions, the sign of $\gamma_m$ and
the comparison at its zeros.

\section{Why the drift changes sign in every degree}
\label{sec:sign}

The signs of the two corrections in \eqref{eq:gamma}
are hard to read from the original optimum. It is
helpful to fix the leading coefficient first. Near
one end of the strip the problem becomes quadratic,
while at the other it is a problem in the integral
of an absolute value.

\subsection{Monic normalization}

Let $\Phi_n$ be the minimum of $\cF(Q)$ over real
monic polynomials of degree $n$ and $Q_n$ its unique
minimizer, including $Q_0=1$. Put
\[
             b_n=\frac{\log(\Phi_n/s)}{1-s}.
\]
The translation identity in Lemma~\ref{lem:dual} gives
\begin{equation}\label{eq:monic}
 P_*(x)=\beta_m Q_n(x-b_n),\qquad
       \beta_m=\e^{-s b_n},\qquad a_*=(\Phi_0/\Phi_n)^s .
\end{equation}
Indeed at leading coefficient $\e^{-s b_n}$ the minimum
is $\e^{-b_n}\Phi_n$, and equating this to
$s\e^{-s b_n}$ gives $b_n$. The uniqueness of the
coefficient giving this equality follows either from
the displayed equation or the scaling of the optimum.

Write $S_n$ for the sum of the roots of $Q_n$, and $M_n$
in this section for the mean of $x$ under the density
proportional to $\e^{-x}f_0(\e^{sx}|Q_n(x)|)$. This
mean is distinct from the function of $a$ in
\eqref{eq:Mm}. Write $L_s$ for the mean under the
normalized density proportional to
\[
 D_s(x)=\e^{-x}\{\e^{sx}\mu(\e^{sx})-f_0(\e^{sx})\}.
\]
The expression in braces is strictly positive by
convexity. Set $b_\lambda=-(\log\lambda_*)/s
=b_n+(\log a_*)/s$, since $\lambda_*a_*=\beta_m$.
Translating the integrals in
\eqref{eq:Bflat}--\eqref{eq:Brotcorr} gives
\begin{equation}\label{eq:translateB}
 \frac{B_{\rm f}}{\beta_m}=-(n+s)b_n-S_n-sM_n,\qquad
 \frac{B_{\rm r}}{\beta_m}=(1-s)(b_\lambda+L_s).
\end{equation}
For the second identity the mass of the unshifted
integrand without $x$ in \eqref{eq:Brotcorr} is the
scalar cost $(1-s)\beta_m$. All these constants are
continuous for $1/2<s<1$. Indeed the objectives converge
locally uniformly when $s$ varies in this interval and
the minimizers stay in a compact set locally by the
sphere argument and uniqueness. The same integrable
bounds work for the first moments.

\subsection{The quadratic limit}

As $\epsilon=2s-1\downarrow0$, set
$p(y)=(-\epsilon)^n Q(-y/\epsilon)$, again monic.
Uniformly on compact sets of its coefficients,
\begin{equation}\label{eq:Lag}
        \epsilon^{2n+1}\cF(Q)\longrightarrow
                  \tfrac14\int_0^\infty \e^{-y}p(y)^2\dd y .
\end{equation}
For $x<0$ substitute $y=-\epsilon x$. The bound
$f_0(v)\le v^2/4$ gives domination and for each $y>0$
the argument tends to zero. For $x>0$ the linear bound
and $|Q(x)|\ll\epsilon^{-n}(1+\epsilon x)^n$ give
$O(\epsilon^{n+1})$ after normalization. The same
argument with a factor $-\epsilon x$ gives the first
moment. Uniformity follows by applying these bounds to
each converging sequence of coefficients.

The limit is coercive. Choose a sphere of free coefficients
where the limit exceeds its value at the centre.
Convexity confines the minimizers to that sphere's
interior for all sufficiently small $\epsilon$. Thus
the scaled minimizer tends to the monic Laguerre polynomial
$p_n=(-1)^n n! L_n$ for the weight $\e^{-y}$.
From
\[
       p_n(y)=(-1)^n\e^y\frac{d^n}{dy^n}(\e^{-y}y^n)
\]
one gets orthogonality to lower degrees by integration
by parts, the two leading coefficients $1,-n^2$
for $n\ge1$, and squared norm $(n!)^2$.
The coefficient of $p_n$ in $yp_n-p_{n+1}$ is $2n+1$.
It follows that
\[
 \Phi_n\sim\frac{(n!)^2}{4\epsilon^{2n+1}},\qquad
        \epsilon S_n\to-n^2,\qquad
        \epsilon M_n\to-(2n+1).
\]
Thus $\epsilon b_n,\epsilon b_\lambda\to0$.
For $D_s$ the same substitution gives $\epsilon L_s\to-1$,
since $v\mu(v)-f_0(v)\sim v^2/4$ at zero and
$0\le v\mu(v)-f_0(v)\ll\min(v^2,v)$.
Substituting into \eqref{eq:translateB} proves
\eqref{eq:left}.

\subsection{The absolute-value limit}

Write $\delta=1-s\downarrow0$ and
$p(y)=\delta^n Q(y/\delta)$. Uniformly on compact
sets of coefficients,
\begin{equation}\label{eq:Lone}
        \delta^{n+1}\cF(Q)\longrightarrow
                 \int_0^\infty\e^{-y}|p(y)|\dd y .
\end{equation}
On $x\ge0$ put $y=\delta x$ and use the linear majorant
and $f_0(v)/v\to1$ at infinity. The bound suffices also
at zeros of a limiting polynomial. For
$-K_0\log(1/\delta)\le x\le0$ use the linear bound,
at cost $O(\delta\log(1/\delta))$. On the remaining
negative half-line the quadratic bound gives
\[
  O\left(\delta^{1-n}
       \int_{K_0\log(1/\delta)}^\infty
        \e^{-(2s-1)u}(1+\delta u)^{2n}\dd u\right)=o(1)
\]
for $K_0$ sufficiently large. These estimates also
hold with a factor $\delta x$.

Equivalence of norms on polynomials of bounded degree
gives coercivity and a strictly positive minimum for
the limit. In fact its minimizer is unique. First
variation gives
$\int_0^\infty\e^{-y}\sgn(p(y))q_0(y)\dd y=0$ for
all $q_0$ of degree less than $n$. As in \eqref{eq:orthog}
there are $n$ changes of sign. Equality in the convexity
inequality for two minimizers forces the same signs
almost everywhere and hence the same roots. The sphere
argument gives $S_n,M_n=O(1/\delta)$ and
$\Phi_n\sim c_n\delta^{-(n+1)}$ with $c_n>0$.
Consequently
\[
    b_n\sim\frac{n+1}{\delta}\log(1/\delta),\qquad
    b_\lambda=b_n+O(\log(1/\delta)).
\]
Finally $L_s=O(1)$. On the positive half-line use
$v\mu(v)-f_0(v)\le v-f_0(v)\ll1+\log v$ for $v\ge1$.
On the negative half-line the quadratic bound is
uniform for $s\ge3/4$, and the mass is bounded below
on a fixed interval by strict positivity. Now
$(n+s)b_n$ dominates in the difference
\eqref{eq:translateB}, giving \eqref{eq:right}.
This completes the endpoint calculations for
Theorem~\ref{thm:transition}. We next show that the
two signs are separated by just one abscissa.

\section{A variance identity for the drift}\label{sec:drift}

To prove uniqueness of the sign change we will
differentiate $(1-s)\gamma_m$. The optimal polynomial
moves with $s$, but all the derivatives of its roots
will cancel. In Sections~\ref{sec:drift}--\ref{sec:zeros}
use the abbreviations
\[
        \delta=1-s,\qquad \eta=2s-1,\qquad
                  \beta=\beta_m,\qquad P=P_* .
\]
In particular $\eta$ here is a function of $s$,
unrelated to the localization box for rotation.
Write $r_i$ for the $n$ real roots of $P$ and
$S=\sum_i r_i$.

\subsection{Two probability densities}

With $v=\e^{sx}|P(x)|$, put
\begin{equation}\label{eq:Wdef}
    dW=\beta^{-1}\e^{-x}v\mu(v)\dd x,\qquad
    Q=\frac{f_0(v)}{v\mu(v)} .
\end{equation}
Use the continuous value $Q=1/2$ at zero.
Write $M,V$ for the mean and variance of $x$ under
$W$. A tilde denotes the corresponding quantities
with $P$ replaced by the constant $\lambda_*$ and the
same normalizing factor $\beta$. Both measures have
mass one by the optimality equations and
$\lambda_* a_*=\beta$. The mean of $Q$ is $s$ in each
case, by \eqref{eq:power}. We have $1/2\le Q\le1$.
The upper bound is convexity. For the lower bound
$\mu(v)/v$ is decreasing, so integrate from zero to $v$.
To check the decrease, in the series in $v^2/4$ of
$I_1(v)/v$ and $I_0(v)$ the ratios of corresponding
coefficients are $1/(2j+2)$. The derivative of a
quotient of such series with positive coefficients
has the sign of the differences of these ratios,
by pairing the two orders of each pair of indices.

Test \eqref{eq:orthog} with $P(x)/(x-r_i)$ to get
$\EE_W(1/(x-r_i))=0$. Consequently
\begin{align}
   \EE_W (x-M)Q&=n+s,\label{eq:Wone}\\
   \EE_W (x-M)^2 Q&=sV+2(n+s)+S-nM .\label{eq:Wtwo}
\end{align}
Indeed, writing $w$ for the density, we have
$(Qw)'=(s+P'/P)w-Qw$ in the spatial variable.
Integrate against $x-M$ and $(x-M)^2$, using
\[
    \EE_W\frac{x-M}{x-r_i}=1,\qquad
    \EE_W\frac{(x-M)^2}{x-r_i}=r_i-M .
\]
There is no boundary term at a polynomial root, and
both tails decay exponentially. The tilded identities
hold with $n=S=0$. In particular
\begin{equation}\label{eq:gammamean}
             \gamma_m=S+n+sM+\delta\widetilde M
\end{equation}
by \eqref{eq:Bflat}--\eqref{eq:gamma}.

\subsection{Cancellation under differentiation}

Put $B=\log\beta$ and $\widetilde B=\log\lambda_*$.
The envelope derivative of $\delta\beta$ gives
$\delta B'=1-M$. Here primes denote derivatives in
$s$. Differentiation in the formulas below is justified
by the smoothness argument for \eqref{eq:Feps}.
The simple real roots also depend smoothly on $s$.
In differentiating $S+\EE_W xQ$, the derivatives
$r_i'$ cancel since $\EE_W x/(x-r_i)=1$. In detail,
away from the roots
\[
         \partial_s\log v=x+B'-\sum_i r_i'/(x-r_i).
\]
Insert this in the integral of $x\e^{-x}f_0(v)/\beta$.
After adding $S'$ the result is
\[
  \EE_W x^2+B'(M-\EE_W xQ)
                = V+1+(n+1)(M-1)/\delta .
\]
For the tilded density $\widetilde w$ we have
\[
 \partial_s\widetilde w=\frac{x+\widetilde B'}s
                (\partial_x\widetilde w+\widetilde w)
                                           -B'\widetilde w .
\]
Integrating and then integrating against $x-\widetilde M$
gives
\[
      \widetilde B'=1-\widetilde M+sB',\qquad
           \widetilde M'=(\widetilde V-1-sB')/s .
\]
Now $\gamma_m=S+\EE_W xQ+\delta\widetilde M-s$.
Combining the derivatives just found yields
\[
 \delta\gamma_m'=\delta V+\frac{\delta^2}s\widetilde V+
          (n+1+\delta)M-\delta\widetilde M-n-1/s .
\]
Use \eqref{eq:Wtwo} to eliminate $\delta V$ and
\eqref{eq:gammamean} to eliminate $S$. We obtain
\begin{equation}\label{eq:gammaderivative}
 \boxed{\displaystyle
  (\delta\gamma_m)'=\EE_W (x-M)^2(1-Q)+2s-\frac1s
             +2\delta(M-\widetilde M)+\frac{\delta^2}s\widetilde V .}
\end{equation}

By Cauchy--Schwarz and \eqref{eq:Wone},
$\EE_W (x-M)^2(1-Q)\ge(n+s)^2/\delta$.
The remaining obstacle is a possibly large negative
difference of means. To estimate it introduce two more
probabilities
\begin{equation}\label{eq:plus}
        dW_+=\frac{2Q-1}{\eta}\,dW,\qquad
        d\widetilde W_+=\frac{2\widetilde Q-1}{\eta}\,d\widetilde W .
\end{equation}
Their densities involve $2f_0(v)-v\mu(v)$, in which
the quadratic term at zero cancels. By \eqref{eq:Wone},
\begin{equation}\label{eq:Dplus}
  \widetilde M-M=\frac{2n}\eta+D_0,\qquad
          D_0=\EE_{\widetilde W_+}x-\EE_{W_+}x .
\end{equation}
We will control the remainder $D_0$ without a further
loss of order $1/\eta$ near the left endpoint.

\section{A mixture of exponentials and a Laguerre bound}
\label{sec:laguerre}

Translate both problems by $b_\lambda=-(\log\lambda_*)/s$
as in Section~\ref{sec:sign}. Put $y=x-b_\lambda$,
$p(y)=P(y+b_\lambda)/\lambda_*$. The two Bessel
arguments are now $\e^{sy}|p(y)|$ and $\e^{sy}$.
The common normalizing constant in these coordinates is
\begin{equation}\label{eq:Wnorm}
   C_0=\beta\e^{b_\lambda}
         =\int_\R \e^{-\delta y}\mu(\e^{sy})\dd y,\qquad
     c_0=\eta C_0\le\frac12+\frac{\eta}\delta .
\end{equation}
Use $\mu(v)\le\min(v/2,1)$ on the two half-lines.
The difference of means $D_0$ is unchanged by translation.

\subsection{The constant polynomial}

The function $\mu$ is strictly concave on $(0,\infty)$.
Indeed the Bessel series gives $\mu'=1-\mu^2-\mu/v$.
Near zero $\mu''<0$, and at a possible zero of $\mu''$
we would have
\[
        \mu'''=2\mu'/v^2-2\mu/v^3-2(\mu')^2<0
\]
by decrease of $\mu/v$. This precludes a first zero.
Using $\mu(0)=0$, $\mu(\infty)=1$ and $\mu'(v)=O(v^{-2})$
at infinity, integration gives
\[
        \mu(v)=\int_0^\infty\min(v,u)(-\mu''(u))\dd u,
                          \qquad \int_0^\infty u(-\mu''(u))\dd u=1 .
\]

Insert this representation in $\e^{-\delta y}\mu(\e^{sy})$.
For fixed $u$ the two exponentials meet at $(\log u)/s$
at height $u^{\eta/s}$. Their exponents in the translated
variable have slopes $\eta$ on the left and $-\delta$
on the right. Thus under $\widetilde W$,
\begin{equation}\label{eq:mix}
              y\ \stackrel{\rm law}{=}\
              \frac{\log U_0}s+E_\delta-E_\eta ,
\end{equation}
where the three variables are independent, $E_j$ is
exponential of rate $j$, and $U_0$ has density proportional
to $u^{\eta/s}(-\mu''(u))$ on $u>0$. The difference
of the two exponentials has the indicated two-sided
density by direct convolution. It follows that
\begin{equation}\label{eq:tildeplus}
 \widetilde V\ge\delta^{-2}+\eta^{-2},\qquad
 \EE_{\widetilde W_+} y=1+\delta^{-1}+s^{-1}\EE\log U_0 .
\end{equation}
For the second formula add $2s/\eta$ to the mean
in \eqref{eq:mix} by \eqref{eq:Wone}.

The log moments converge by the series at zero and
integration by parts at infinity. Increasing the
power of $u$ in the density of $U_0$ to one increases
the mean of $\log u$ since $\eta/s<1$ and the additional
factor is increasing. With $t_0=\mu(u)$ we get
\begin{align*}
    \EE\log U_0
      &\le\int_0^\infty u\log u\,(-\mu''(u))\dd u
        =1+\int_0^1\log(\mu^{-1}(t_0))\dd t_0\\
      &\le 1+\int_0^1\log\frac{2t_0}{1-t_0^2}\dd t_0
                         =2-\log2<4/3 .
\end{align*}
Indeed $\mu'\le\mu/u$ in the Bessel equation gives
$1-\mu^2\le2\mu/u$.

\subsection{The polynomial of degree $n$}

For $K(v)=2f_0(v)-v\mu(v)$ we will use
\begin{equation}\label{eq:Kfour}
       0\le K(v)\le v^4/32,\qquad
                   \frac{\mu(v)}v\ge\frac1{2+v^2/4} .
\end{equation}
The Bessel recurrence gives
$w(v)=\mu(v)/v=1/(2+v^2 r(v))$ with
$r(v)=I_2(v)/(v I_1(v))$. For clarity,
$I_j(v)=\sum_{k\ge0}(v/2)^{2k+j}/(k!(k+j)!)$.
The ratios of the corresponding coefficients for $r$
after cancellation of $v^2$ are $1/(2k+4)$.
Thus $r$ decreases from $1/4$, and
$0\le w(t_0)-w(v)\le(v^2-t_0^2)/16$ for $0\le t_0\le v$.
Integrate $2t_0(w(t_0)-w(v))$ to get the first bound.

We need the pointwise inequality
$\e^{-u/2}|L_j(u)|\le1$ for $u\ge0$ and the Laguerre
polynomials of Section~\ref{sec:sign}. For a short proof
let $X$ be real standard Gaussian and expand in $z,w$
the identity
\[
 \EE\e^{\ii\sqrt u X}\e^{zX-z^2/2}\e^{wX-w^2/2}
                  =\exp(-u/2+\ii\sqrt u(z+w)+zw).
\]
The coefficient of $z^jw^j$ on the right, multiplied
by $j!$, is $\e^{-u/2}L_j(u)$. On the left it is
the expectation of $\e^{\ii\sqrt u X}$ times a
nonnegative multiple of a squared real polynomial in
$X$. Its modulus is at most its value at $u=0$, namely
one.

For $b_0\ge0$ let $U_{b_0}$ be the supremum of
$\e^{\eta y/2}|p(y)|$ over $y\le-b_0$. Expand $p$
in the basis $L_j(\eta(-b_0-y))$ on this half-line.
After changing variables these polynomials are orthonormal
for the weight $\e^{-u}$. Cauchy--Schwarz and the
pointwise bound give
\begin{align}
 U_{b_0}^2
   &\le(n+1)\eta\int_{-\infty}^{-b_0}\e^{\eta y}p(y)^2\dd y
      \le(n+1)c_0(2+\e^{-b_0}U_{b_0}^2/4).
                                               \label{eq:Ub}
\end{align}
Here $v=\e^{y/2}\e^{\eta y/2}|p(y)|$ and
$\int_\R\e^{\eta y}p(y)^2 w(v)\dd y=C_0$, so the
second inequality uses \eqref{eq:Kfour}.

When $\e^{b_0}>(n+1)c_0/4$, solve \eqref{eq:Ub} for
$U_{b_0}^2$. The density of $W_+$ in $y$ is
$\e^{-y}K(v)/c_0$, at most $\e^y U_{b_0}^4/(32c_0)$
on the given half-line. Consequently
\[
  \PP_{W_+}(y<-b_0)\le
     \frac{(n+1)^2 c_0\e^{-b_0}}
                    {8(1-(n+1)c_0\e^{-b_0}/4)^2}.
\]
Set $b_1=\log^+((n+1)(n+3)c_0/8)$, where
$\log^+ t_0=\max(0,\log t_0)$. Integrate the tail
bound starting there to get
\[
     -\EE_{W_+}y\le b_1+
       \frac{(n+1)^2 c_0}{8(\e^{b_1}-(n+1)c_0/4)}
                                   \le b_1+1 .
\]
By concavity $\log((n+1)(n+3)/8)\le3(n-1)/4$ for
$n\ge1$, and \eqref{eq:Wnorm} gives
$\log^+ c_0\le\eta/\delta$. Together with
\eqref{eq:tildeplus} this proves
\begin{equation}\label{eq:Dbound}
         D_0\le 2+\frac1\delta+\frac4{3s}
                         +\frac{3(n-1)}4+\frac\eta\delta .
\end{equation}

\section{One sign change}\label{sec:positive}

The last inequality in the proof of monotonicity is
elementary but close enough in small degrees that
we give the details. Equations \eqref{eq:gammaderivative},
\eqref{eq:Dplus} and \eqref{eq:tildeplus} give
\[
  (\delta\gamma_m)'\ge
  \frac{(n+s)^2}\delta+2s-\frac1s-\frac{4\delta n}\eta
       -2\delta D_0+\frac{\delta^2}s(\eta^{-2}+\delta^{-2}).
\]
Complete the square $(\delta/\eta-2sn)^2/s$ and use
$1-4s\delta=\eta^2$. Set $t_0=\eta/\delta$ and write
$t$ for $t_0$ in the rest of this section. Thus
$\delta=1/(t+2)$ and $s=(t+1)/(t+2)$.
By \eqref{eq:Dbound} we have
\[
   \frac{(\delta\gamma_m)'}{2\delta}
                           \ge L(n,t)-U(n,t),
\]
where
\begin{align*}
 L(n,t)&=\frac{n^2t^2}2+n(t+1)(t+2)+\frac{(t+1)^2}2+t+1
                      +\frac{(t+2-2nt(t+1))^2}{2t^2(t+1)},\\
 U(n,t)&=4+2t+\frac{4(t+2)}{3(t+1)}+\frac{3(n-1)}4 .
\end{align*}
For $n\ge4$ we have
$L(n,t)\ge2n+3/2+(3n+2)t$ and
$U(n,t)\le4+2t+8/3+3(n-1)/4$. The difference of
these bounds is at least $7/12$.

For $n=1,2,3$ let $P_n(t)=12t^2(t+1)(L(n,t)-U(n,t))$.
The coefficients in increasing order are displayed
below, with one splitting point $b_0$ for each row.
\begin{center}
\begin{tabular}{crrrrrrc}
\toprule
$n$&$1$&$t$&$t^2$&$t^3$&$t^4$&$t^5$&$b_0$\\
\midrule
1&24&$-24$&$-80$&38&84&24&$3/5$\\
2&24&$-72$&$-65$&209&222&54&$2/5$\\
3&24&$-120$&$-2$&476&420&96&$2/7$\\
\bottomrule
\end{tabular}
\end{center}
For each row all coefficients of
\[
          P_n(b_0+u),\qquad
             (1+u)^5 P_n\!\left(\frac{b_0 u}{1+u}\right)
\]
are strictly positive by expansion. For example,
writing $p_j$ for the entries, the two coefficients
at $u^k$ are $\sum_{j\ge k}\binom jk p_j b_0^{j-k}$
and $\sum_{j\le k}\binom{5-j}{k-j}p_j b_0^j$.
The smallest coefficients of the second polynomials
in the three rows are respectively $5502/3125$,
$13788/3125$ and $61088/16807$. The two substitutions
for $u\ge0$ cover the nonnegative half-line.

Thus $(\delta\gamma_m)'>0$ for all $m\ge2$. The limits
\eqref{eq:left}--\eqref{eq:right} imply one zero $s_m$,
where $\gamma_m'(s_m)>0$. By \eqref{eq:atstar} this
settles the comparison of the two counts at $c=c_*$
except at $s_m$ itself.

\subsection{Which side is the example on?}\label{sec:threequarters}

In Theorem~\ref{thm:pairs} we need the sign at $s=3/4$.
We show $\gamma_m(3/4)>0$ for every $m$. The argument
uses the two half-lines differently. The positive
half-line forces a substantial translation, and on
the negative half-line we control the sum of the
roots by traces for two consecutive degrees.

Here $s=3/4$, $\delta=1/4$ and $\eta=1/2$. Use $y=x-b_\lambda$
and $p$ from Section~\ref{sec:laguerre}. The polynomial
$p$ has leading coefficient $a_*$ and is orthogonal to
all lower degrees for the measure
\[
     \dd\sigma(y)=\e^{\eta y}\frac{\mu(v)}{v}\dd y,\qquad
             v=\e^{sy}|p(y)|,
\]
by \eqref{eq:orthog}. We have
\[
    \int p^2\dd\sigma=C_0,\qquad
    b_\lambda=4\log(C_0/a_*)
\]
by \eqref{eq:Wnorm} and $\beta=\lambda_*a_*$.
Use subscripts $y$ for the sum of roots and the means
in the translated coordinates. Then
\begin{equation}\label{eq:translatedgamma}
   \gamma_m=(n+1)b_\lambda+S_y+n+\tfrac34 M_y
                                       +\tfrac14\widetilde M_y .
\end{equation}

Since $1-\mu^2\le 2\mu/v$ for $v>0$,
$v(1-\mu(v))<1$. Thus $3\le C_0\le5$, integrating
$\e^{-y/4}-\e^{-y}$ on $y\ge0$ for the lower bound
in \eqref{eq:Wnorm}. Also $\widetilde M_y\ge-2/C_0\ge-2/3$
by integrating $|y|\e^{y/2}/2$ on $y\le0$.
For the polynomial itself,
\begin{align*}
     C_0+1&\ge\int_0^\infty \e^{-y/4}|p(y)|\dd y\\
      &\ge\left|\int_0^\infty \e^{-y/2}L_n(y/2)p(y)\dd y\right|
           =2^{n+1}n!\,a_* .
\end{align*}
The first inequality uses $v\mu(v)\ge v-1$ in
$\int p^2\dd\sigma$. The second uses the pointwise
Laguerre bound, then orthogonality. For $n\ge2$ use
$n!\ge2^{n-1}$ to get
\[
  b_\lambda\ge4(2n\log 2-\log(4/3))\ge (16n-4)/3 .
\]
For $n=1$ the first integral is at least $16a_*\log2$.
Indeed the median $4\log2$ of an exponential of
rate $1/4$ minimizes the mean absolute deviation from
a constant, and direct integration gives this bound.
Thus $b_\lambda\ge4\log(12\log2)>8$ in this case.

For the negative half-line put $d_1=n+3/2$.
On $y\le-d_1$ the ratio of $\sigma$ to the measure
$\dd\sigma_0=\e^{\eta y}\dd y/2$ lies in $[7/8,1]$.
Indeed by \eqref{eq:Ub},
\[
     v^2/8\le\frac{\rho_0}{1-\rho_0},\qquad
        \rho_0=(n+1)c_0\e^{-d_1}/4\le1/8 ,
\]
since $c_0\le5/2$ and $\e^{n+3/2}\ge5(n+1)$.
Apply \eqref{eq:Kfour}.

Let $q_i$ be the orthonormal polynomials of positive
leading coefficient for $\sigma$, so $q_n=p/\sqrt{C_0}$.
Use this same measure, defined by $p$, in every degree.
Write
\[
  K_j(y)=\sum_{i=0}^j q_i(y)^2,\qquad
               T_j=\int y K_j(y)\dd\sigma(y).
\]
Then $T_{n-1}=S_y$ and $T_n=S_y+M_y$. Indeed in the
monic normalizations the penultimate coefficient at
degree $i$ minus that at degree $i+1$ is
$\int y q_i(y)^2\dd\sigma(y)$ by orthogonality.
Take the coefficient at degree $-1$ to be zero.

By Cauchy--Schwarz with equality, $K_j(y)$ is the maximum
of $|q(y)|^2/\int q^2\dd\sigma$ over nonzero real
polynomials of degree at most $j$. Restrict the denominator
to $y\le-d_1$ and bound it below there using
$(7/8)\dd\sigma_0$. For this half-line with measure
$\sigma_0$ the orthonormal basis is given up to a common
normalization by $L_i(u)$ with $u=-\eta(y+d_1)$.
Using also $\dd\sigma\le\dd\sigma_0$ gives
\[
  \int_{y\le-d_1}(-y-d_1) K_j(y)\dd\sigma(y)
      \le\frac8{7\eta}\sum_{i=0}^j
           \int_0^\infty u L_i(u)^2\e^{-u}\dd u
      =\frac{16}7(j+1)^2 ,
\]
since the integrals equal $2i+1$.
Hence $T_j\ge-(j+1)d_1-16(j+1)^2/7$. Take
$(T_{n-1}+3T_n)/4$ to obtain
\[
    S_y+\tfrac34 M_y\ge
       -(n+3/4)(n+3/2)-\tfrac{16}7(n^2+3n/2+3/4).
\]
Inserting these estimates into \eqref{eq:translatedgamma}
gives $\gamma_2(3/4)\ge845/168$ and, for $n\ge2$,
\[
   \gamma_m(3/4)\ge
       \tfrac{43}{21}(n-2)^2+\tfrac{631}{84}(n-2)
                                      +\tfrac{419}{168}.
\]
In particular $s_m<3/4$, and the flat configuration
prevails at $c=c_*$ in Theorem~\ref{thm:pairs}.

\section{Resolving the equality case}\label{sec:second}

We continue one more order in \eqref{eq:implicitU}.
Denote the coefficients of $\epsilon^2$ in
$p_{\rm f}(s,\epsilon)$ and $p_{\rm r}(s,\epsilon,0)$
by $D_{\rm f}$ and $D_{\rm r}$ respectively.
For a smooth objective $A_0+\epsilon A_1+\epsilon^2 A_2
+O(\epsilon^3)$ at an interior maximum of $A_0$, put
$K=-\nabla^2 A_0$ there. For $K$ positive definite
the optimizer moves by $\epsilon K^{-1}\nabla A_1
+O(\epsilon^2)$ by stationarity. Thus the coefficient
in the maximum is
\begin{equation}\label{eq:secondrule}
              A_2+\tfrac12\nabla A_1^{\mathsf T}K^{-1}\nabla A_1 .
\end{equation}

\subsection{The two corrections}

For \eqref{eq:pf}, apply \eqref{eq:secondrule} to
the first correction as a function of the polynomial.
At $P=P_*$,
\[
            e_{n-1}-\grad\cF_1(P)=-(M+S)e_n .
\]
Indeed the lower coordinates cancel by \eqref{eq:orthog}
with $x^{j+1}$. For the last one use
$xP(x)=\beta(x^{n+1}-Sx^n+\cdots)$ in the integral
for $M$. The second-order target contributes
$\beta(S^2-\sum_i r_i^2)/2$, zero also for $n=1$
where there is no such coordinate. By \eqref{eq:Kinv},
\eqref{eq:Wone} and \eqref{eq:Wtwo},
\begin{align}
 \frac{D_{\rm f}}\beta
    &=\frac{S^2-\sum_i r_i^2}2-\EE_W x^2 Q
                            +\frac{s}{2\delta}(M+S)^2\notag\\
    &=\frac{S^2-\sum_i r_i^2}2-s(V+M^2)-2(n+s)
            -(n+2s)M-S+\frac{s}{2\delta}(M+S)^2 .\label{eq:Dflat}
\end{align}

For \eqref{eq:pr} write $v=\lambda_*\e^{sx}$ and
$k(v)=v\mu'(v)/\mu(v)$. The coefficient of
$\epsilon^2$ in the integral at the limiting optimizer
is the integral against $x^2\e^{-x}\dd x$ of
$f_0(v)-v\mu(v)+v^2\mu'(v)/2$. The derivative of the
first correction of the objective in the optimizing
variable is $(\beta/\lambda_*)\EE_{\widetilde W} xk(v)$.
The scalar inverse Hessian in \eqref{eq:secondrule}
is $s\lambda_*^2/(\delta\beta)$ by \eqref{eq:power}.
Consequently
\begin{align}
 \frac{D_{\rm r}}\beta
   &=\EE_{\widetilde W}x^2(1-\widetilde Q-k(v)/2)
           +\frac{s}{2\delta}(\EE_{\widetilde W}xk(v))^2\notag\\
   &=\delta\widetilde M^2+
     \frac{\delta\eta}{2s}\widetilde V
               -2s(1+\widetilde M)+\frac1{2s\delta} .\label{eq:Drot}
\end{align}
For this calculation use the tilded moment identities
and $\partial_x\widetilde w=(s k(v)-\delta)\widetilde w$,
so that $s\EE_{\widetilde W}xk(v)=\delta\widetilde M-1$
and $s\EE_{\widetilde W}x^2k(v)=
\delta(\widetilde V+\widetilde M^2)-2\widetilde M$.

\subsection{The residual has a definite sign}

At general $u$ in \eqref{eq:pr}, the zeroth term is
$\delta\beta\e^{-u/\delta}$. In the first correction
the mass $\lambda a_0$ becomes $\beta\e^{-u/\delta}$
and the tilded mean shifts by $u/\delta$ since the
limiting optimizer is $\lambda_*\e^{-su/\delta}$.
The first correction is thus
$\beta\e^{-u/\delta}(\delta\widetilde M-s+u)$.
Substituting $U=\epsilon\gamma_m+\epsilon^2\kappa_m
+O(\epsilon^3)$ in \eqref{eq:implicitU} gives
\begin{equation}\label{eq:kappa}
  \kappa_m=\frac{D_{\rm r}-D_{\rm f}}\beta
               +(1/\delta-\widetilde M)\gamma_m+
                        \frac{\gamma_m^2}{2\delta}.
\end{equation}
Insert $S=\gamma_m-n-sM-\delta\widetilde M$ from
\eqref{eq:gammamean} in \eqref{eq:Dflat}. The terms
quadratic in $\gamma_m$ cancel in \eqref{eq:kappa}.
The result is
$\kappa_m=G_m+(n+2-s)\gamma_m/\delta$, where
\begin{equation}\label{eq:secondpositive}
 \begin{aligned}
 G_m={}&sV+\frac{\delta\eta}{2s}\widetilde V+
         \frac12\sum_i r_i^2+\frac{s}2 M^2+(n+s)M\\
       &+\frac{\delta}2\widetilde M^2-(n+s+1)\widetilde M
                   -\frac{n^2}{2\delta}+n+\frac1{2s\delta}.
 \end{aligned}
\end{equation}
To see its sign, $\Var_W Q\le\delta(s-1/2)$ since
$1/2\le Q\le1$ with mean $s$. Thus
$V\ge(n+s)^2/(\delta(s-1/2))$ by \eqref{eq:Wone}.
Drop the nonnegative terms in $\widetilde V$ and the
squared roots, then minimize the two quadratics in
$M,\widetilde M$ separately. After multiplication by
$2s\delta\eta$ this gives
\[
   2s\delta\eta G_m\ \ge\
     n(n+2s)(1+s\eta)
             +\tfrac14(1+3\eta-2\eta^2+\eta^3+\eta^4)>0 .
\]
This proves \eqref{eq:logdrift} by \eqref{eq:allorders}.
In particular at $s=s_m$ and $c=c_*$,
$\log(\cR/\cS)\sim-\beta G_m N/R^2$. This proves
the remaining sign assertion of
Theorem~\ref{thm:criticalabscissa}.

\section{The transition in the left edge of the strip}
\label{sec:abscissa}

We prove Theorem~\ref{thm:path}. Throughout this section
$D$ is fixed during a change of $s$ as in \eqref{eq:path}.
In particular $u=0$ in \eqref{eq:pr}. Write
\[
        P_0(s,\epsilon)=p_{\rm r}(s,\epsilon,0)-p_{\rm f}(s,\epsilon).
\]
We have $P_0(s,0)=0$, and $P_0(s,\epsilon)/\epsilon$
extends smoothly to $\epsilon=0$ with value
$\beta_m(s)\gamma_m(s)$. Its derivative in $s$ at
$(s_m,0)$ is $\beta_m(s_m)\gamma_m'(s_m)>0$.
Thus the equation $P_0(s,\epsilon)/\epsilon=0$
defines a smooth function of $\epsilon$ giving the
abscissa near $s_m$. Its first displacement is
$-G_m(s_m)\epsilon/\gamma_m'(s_m)$ by \eqref{eq:kappa}.

In the random model the actual expected counts are
continuous on this path for fixed large $D$. In addition
to the boundary tests used in Section~\ref{sec:transition},
the edges of the strip have zero expected count. At
each fixed parameter almost surely the roots in a
sufficiently large compact neighbourhood are simple
and no relevant boundary equality occurs. They vary
continuously with the target there by Rouch\'e, and
the count is locally unchanged. Jensen's bound on an
enlargement gives dominated convergence. The signs at
fixed points on either side near $s_m$ are opposite
by \eqref{eq:atstar}. Hence centres of equality exist.
At each such centre near $s_m$, \eqref{eq:rapidprices}
gives $P_0(s,1/R)=\rap$, since the relative equivalents
have log errors $o(1)$ before division by $N$.
Dividing by $1/R$ and using the positive derivative
just proved shows that the centre differs from the
smooth solution by $\rap$. This gives \eqref{eq:spath}
and the assertion at every fixed order.

\subsection{A moving lattice on a much finer scale}

For the limiting proportion, it remains to show,
when $s\to s_m$ and $|\Delta s|\le C' R/N$, that
\begin{equation}\label{eq:finestep}
 \Delta\log(\cR/\cS)=
       -\beta_m(s_m)\gamma_m'(s_m) N\Delta s/R+o(1).
\end{equation}
Here $\Delta$ means the increment from $s$ to
$s+\Delta s$. The estimate on values in
\eqref{eq:rapidprices} alone is insufficient. We
will take derivatives on small intervals with fixed
positions or fixed lattice labels.

First record bounds on second derivatives along the
path. At depth zero, the cost $I_0(u',\phi)/N$ with
fixed $u'\in\disk^n$ has second derivative in $s$
bounded by a fixed power of $R$. The same holds for
$J(\omega)$ on the interior half of the box of
Proposition~\ref{prop:locate} when we keep the
logarithm label fixed, so $\omega'=R\omega$.
Here and below use $R^{-12}$ for the box radius.

To verify these bounds, in units $q$ each differentiation
of a harmonic at the reference abscissa contributes
$R-k\log p$. The displacements depend on $h$, with
$h'=O(Rh)$ and $h''=O(R^2h)$. In the integrals for
divided differences we acquire only fixed polynomials
in $R$, $1+|x|$ and $k$, still allowing $p^{O(kh)}$.
In the covariance and mean arguments of
Lemmas~\ref{lem:moving} and \ref{lem:rotreg} the extra
powers of $1+|x|$ are integrable in the tail bounds.
At bounded primes the powers of $k$ are absorbed
by the geometric decay, and the loss from the factor
$\log p/R$ in \eqref{eq:rotintensity} is at most
polynomial in $R$. Thus all the derivatives through
order two of the objectives at their optimizers cost
at most a power of $R$. The targets satisfy the same
bounds directly. In differentiating the optimized
values we use the bounded inverse Hessian in the tilt
and, for $J$, the inverse angular curvature $O(R^{-2})$.
This proves the asserted bounds. The auxiliary scalar
mean equations \eqref{eq:means} and \eqref{eq:roughcentre}
give a polynomial bound on $\omega_0'$ along the path
by the same argument.

For the flat cost, subtract $p_{\rm f}(s,1/R)$ at
fixed $u'$. The difference is $\rap$ uniformly by the
proof of \eqref{eq:rapidprices}. Its derivative is also
$\rap$ by a difference quotient at step $R^{-K}$ with
$K$ sufficiently large for any desired precision, using
the second derivative bound. Compare increments before
minimizing in $u'$. In \eqref{eq:S} the change in the
log of $V_n$ is $O(A R^2/N)=o(1)$ since $A=O(N/H)$.
The other prefactors have log changes $o(1)$ too.
For the fold in \eqref{eq:weightsflat}, use boundedness
of $x/(\e^x+1)$ for $x\ge0$ and that the argument of
the exponential, if nonzero, has logarithmic derivative
$O(R)$ in absolute value. Hence
\[
                    \Delta\log\cS=-N\Delta p_{\rm f}+o(1).
\]

For rotation keep all labels with
$|\omega-\omega_0|\le R^{-K}$ at the initial point,
for a sufficiently large fixed $K$. They stay inside
the box throughout the increment. At both ends the
omitted terms are relatively negligible by
\eqref{eq:outside} and \eqref{eq:latticeH}. Indeed
$N R^{2-2K}$ dominates $\log D$ and both the lattice
step and the motion of its centre relative to the
labels are smaller than any fixed inverse power of
$R$ over this increment.

On each retained label the difference of $J(\omega)$
from $p_{\rm r}(s,1/R,0)$ is $O(R^{2-2K})+\rap$ by
the curvature bound and the scalar prime approximation.
To differentiate this difference, use a step $R^{-K}$.
Over that auxiliary step the level and the centre
change by $O(R^{b_1-K})$ for a fixed $b_1>0$. Thus at
the second evaluation the value bound is
$O(R^{2+2b_1-2K})+\rap$ by the same curvature estimate.
If $O(R^{b_2})$ bounds the second derivatives, the
derivative difference is
\[
                    O(R^{2+2b_1-K}+R^{b_2-K})+\rap=o(1/R)
\]
for $K$ large enough. Both $b_1,b_2$ are independent
of $K$. This use of a quadratic error in the values
is important. We can now multiply all the retained
terms by the same exponential factor up to $1+o(1)$,
even when the largest term changes label. The prefactor
in \eqref{eq:Rot} varies by $1+o(1)$, giving
$\Delta\log\cR=-N\Delta p_{\rm r}+o(1)$.

Subtract and use the smooth extension of
$P_0(s,\epsilon)/\epsilon$ to get \eqref{eq:finestep}.
At a centre the log ratio tends to zero, proving
\eqref{eq:secondwindow}. Summing increments of length
$R/N$ and one shorter increment as in
Section~\ref{sec:transition} proves the claimed
agreement of centres. The uniform relative estimates
in height will give the same proportions under the
stated conditions.

\section{What changes with the order of the group?}
\label{sec:order}

We study the constants as $n=m-1$ grows. This part
is independent of the remaining proofs about critical
points and height. The two limits used so far, $D\to\infty$
at fixed $s,m$ and $s\downarrow1/2$ at fixed $m$, do
not control the position of $s_m$ as $m$ grows.
We need uniform estimates in both variables. Fix
$\eta_0<1$ and allow
\begin{equation}\label{eq:orderrange}
                    1/n\le\eta=2s-1\le\eta_0 .
\end{equation}

\subsection{The two slopes}

Use $p(y)=P(y+b_\lambda)/\lambda_*$ from
Section~\ref{sec:laguerre}. Its leading coefficient is
$a_*=\beta/\lambda_*$. With $C_0,c_0$ of \eqref{eq:Wnorm},
$c_0\asymp1$ since $\mu(v)\asymp\min(v,1)$,
and $b_\lambda=\log(C_0/a_*)/\delta$. The polynomial
$p$ maximizes the leading coefficient among those with
$\cF(p)\le s C_0$, with equality in the constraint.
Indeed the inverse translation and scaling take this
condition to $\cF(P)\le s\beta$ and we can apply
\eqref{eq:dual}. We may also maximize the modulus of
the leading coefficient by changing sign.

Write $t=-\eta y/n$ in this part of the proof, and set
\begin{equation}\label{eq:twoslopes}
       r(t)=p(-nt/\eta),\qquad
       Q_s(t)=
        \begin{cases}t/2,& t\ge0,\\
                  -\delta t/\eta,&t<0 .
        \end{cases}
\end{equation}
Thus $r$ has leading coefficient of modulus
$A_n=a_*(n/\eta)^n$, and roots
$t_i=-\eta(r_i-b_\lambda)/n$. Put
$X(t)=|r(t)|\e^{-nQ_s(t)}$ and $v=\e^{-snt/\eta}|r(t)|$.
We have
\begin{equation}\label{eq:twobounds}
  \e^{nt/\eta}f_0(v)\asymp\e^{nt/\eta}v\mu(v)
      \asymp\min(\e^{-nt}|r(t)|^2,\e^{\delta nt/\eta}|r(t)|).
\end{equation}
The integrals of the first two functions on $\R$ are
$s c_0/n$ and $c_0/n$ respectively. On $t\ge0$ the
minimum is between $\min(X^2,X)$ and $X^2$.
On $t<0$ it is between $\min(X^2,X)$ and $X$.
Thus the two slopes come from quadratic and linear
growth in a single integral constraint.

\subsection{Uniform norm and a bound on all roots}

On any interval $I_0$ of length $\eta/n$, the exponential
weight varies by a bounded factor, and
$\int_{I_0} X\ll1/n$ by using \eqref{eq:twobounds}
on $X\ge1$. For a polynomial of degree at most $n$,
\[
      \sup_{I_0}|r|\ll n^2 |I_0|^{-1}\int_{I_0}|r|.
\]
For example Markov's polynomial inequality bounds
$\sup_{I_0}|r'|$ by $2n^2/|I_0|$ times the supremum
of $|r|$. Integrate where the value stays above half
that supremum. We conclude that
\begin{equation}\label{eq:suporder}
            \sup_\R X\ll n^2/\eta\ll n^3.
\end{equation}

For fixed $K$ sufficiently large, on $|t|\ge K$
we have $X(t)\le\e^{-c n|t|}$ for some $c>0$.
Indeed on $[0,1]$ the polynomial is
$O(n^3\e^{n/2})$. Lagrange interpolation at $j/n$,
$0\le j\le n$, gives
\[
      |r(t)|\le \sup_{[0,1]}|r|\,(2\e(1+|t|))^n
\]
since the sum of the reciprocal absolute denominators
is $n^n2^n/n!$. Both slopes of $Q_s$ are bounded
away from zero in modulus. This tail argument works
for any polynomial of degree at most $n$ with the
same bound on $[0,1]$.

The density of $W$ in $t$ is $(n/c_0)\e^{nt/\eta}v\mu(v)$.
Thus the tails outside $[-K,K]$ have exponentially small
mass and first absolute moment. In particular
\begin{equation}\label{eq:meanslarge}
           M=b_\lambda+O(n/\eta),\qquad
             \widetilde M=b_\lambda+O(1/\eta),
\end{equation}
the second bound by direct integration of the scalar
density in \eqref{eq:Wnorm}.

In fact all $|t_i|\le2K$ for $n$ large. Otherwise in
$\EE_W(1/(t-t_i))=0$ the contribution from $[-K,K]$
has one sign and modulus $\gg1/|t_i|$. The part of
opposite sign has $|t|\ge |t_i|$. The polynomial
$r(t)/(t-t_i)$ satisfies the same bound on $[0,1]$
as $r$, so $X(t)/|t-t_i|$ has the exponential bound
there in the tails. By \eqref{eq:twobounds} the
opposite contribution is bounded by the integral of
$C n(X+X^2)/|t-t_i|$ on these tails, exponentially
small in $n|t_i|$. This contradiction proves the
claim.

\section{The logarithmic potential for the two slopes}
\label{sec:potential}

We give the calculation for the weight in
\eqref{eq:twoslopes}. Besides the value of the optimum
we need a bound on the mean of the roots with a small
enough error to locate the sign change. Write
\begin{equation}\label{eq:intervalslope}
       d_0=\frac{2\pi\eta}{\sin(\pi\eta)},\qquad
       z_0=d_0\cos(\pi\eta),\qquad I=[z_0-d_0,z_0+d_0].
\end{equation}
Here $z_0,d_0$ are bounded and $d_0\ge2$.
Let $\Theta$ be uniform on $[0,\pi]$ and $U_0$ uniform
on $[0,1]$, independently. Put
\begin{equation}\label{eq:mixturelaw}
         X_0=z_0+d_0\cos\Theta,\qquad
                       \nu=\operatorname{law}(U_0 X_0).
\end{equation}
Its mean is $z_0/2$.

\subsection{A classical measure}

For fixed $\eta$ this same measure describes the limiting
zeros of the Meixner--Pollaczek polynomials. To check the
normalization, take a fixed shape parameter $\lambda>0$,
angle $\vartheta=\pi(1-\eta)$ and variable $t=2\pi\eta x/n$
in \cite[(18.19.8) and (18.22.8)]{DLMF}. The monic
polynomials $P_j$ in $t$ then satisfy
\[
 tP_j=P_{j+1}+\frac{z_0(j+\lambda)}n P_j
         +\frac{d_0^2 j(j+2\lambda-1)}{4n^2}P_{j-1},
 \qquad P_{-1}=0,\quad P_0=1.
\]
At $j/n\to u>0$ the middle coefficient tends to $u z_0$
and twice the square root of the last tends to $u d_0$.
The theorem of Kuijlaars and Van Assche \cite{KuijVan},
as stated in \cite[Theorem~1.3]{CoussVan}, thus gives
\eqref{eq:mixturelaw} for the normalized zeros of $P_n$.

For the general theory of logarithmic potentials with
external fields see Saff and Totik \cite{SaffTotik}.
For convergence of zeros of asymptotically extremal
polynomials at a fixed weight see Mhaskar and Saff
\cite[Theorem~2.3]{MhaskarSaff}. Here we need estimates
for the polynomial selected by the integral of $\log I_0$,
uniformly even when $\eta$ varies and the negative slope
in \eqref{eq:twoslopes} becomes unbounded. We establish
the required potential identity and error bounds directly.

\subsection{A constant potential after subtracting the weight}

For $V_0(t)=\int\log|t-w|\dd\nu(w)$ we have
\begin{equation}\label{eq:potential}
     V_0(t)-Q_s(t)\le v_0:=\log(d_0/2)-1,
                         \qquad\text{with equality on }I .
\end{equation}
Indeed the mean of $\log|t-uX_0|$ for $u>0$ equals
$\log(ud_0/2)$ on $uI$ and on the exterior adds
$\operatorname{arcosh}(|t-uz_0|/(ud_0))$.
Factor the quadratic in $\e^{\ii\Theta}$ and use the
circle mean of $\log|z-\alpha_0|$ on $|z|=1$,
which is $\log^+|\alpha_0|$. At $t=0$ integration in
$u$ gives $v_0$. For $0<t<z_0+d_0$,
\begin{align*}
 V_0'(t)&=\int_0^{t/(z_0+d_0)}
                \frac{\dd u}{\sqrt{(t-uz_0)^2-u^2d_0^2}}\\
         &=\int_0^{1/(z_0+d_0)}
            \frac{\dd y}{\sqrt{1-2z_0 y-(d_0^2-z_0^2)y^2}}
            =\frac{\arccos(z_0/d_0)}{\sqrt{d_0^2-z_0^2}}
            =\frac12 .
\end{align*}
One can integrate the nonnegative spatial derivative
from zero first and use Tonelli, which also handles the
integrable endpoint singularity. For $t>z_0+d_0$ the
integral in $y$ stops at $1/t$ and the slope is smaller.
On the negative side replace $z_0$ by $-z_0$ and
reverse the sign to obtain slope $-\delta/\eta$ inside
and smaller modulus outside. This proves
\eqref{eq:potential}. Also $\EE Q_s(X_0)=1$ by integrating
the equality over the law of $X_0$, since the potential
of that law equals $\log(d_0/2)$ on the support of $\nu$.

\subsection{A polynomial with the required size}

Every interval of length $\ell$ has $\nu$-mass
$O(\sqrt\ell)$. Indeed for $uX_0$ its mass is
$O(\sqrt{\ell/(ud_0)})$ by the arcsine density.
Integrate over $u$. Choose the $n$ quantiles $x_j$
of $\nu$ of ranks $(j-1/2)/n$, $1\le j\le n$.
Uniformly on $\R$,
\begin{equation}\label{eq:quantiles}
          \sum_{j=1}^n\log|t-x_j|\le n V_0(t)+O(\log n).
\end{equation}
Truncate the logarithm from below at $-4\log n$.
Its total variation on $I$ as a function of the
second argument is $O(\log n)$ uniformly in $t$,
using a bounded derivative at distance at least one.
The quantiles have distribution function within
$1/n$ of that of $\nu$, so integration by parts gives
the stated error for the truncated sum. The cost of
truncation in the integral is $O(n^{-2})$ before
multiplication by $n$, by integrating
$\nu([t-u,t+u])$ against $\dd u/u$ up to $n^{-4}$.

Consequently $\exp(-nv_0)\prod_j(t-x_j)$ has supremum
after weighting by $\e^{-nQ_s}$ at most $n^{C_1}$.
Divide by $n^{C_1+3}$. The resulting polynomial is
admissible in the scaled constraint of
Section~\ref{sec:order} for large $n$. On a fixed
compact interval its integral in \eqref{eq:twobounds}
is $O(n^{-3})$, and beyond a large fixed interval use
the same exponential tail bound by interpolation.
Thus $\log A_n\ge -n v_0-O(\log n)$.

\subsection{The matching bound and a residual in mean}

For the actual optimizer consider
\[
             H_0(\Theta)=\log|r(X_0)|-nQ_s(X_0).
\]
By \eqref{eq:suporder}, $H_0\le O(\log n)$ pointwise.
The arcsine calculation gives
\[
 \EE H_0=\log A_n+n v_0+\sum_i g_i,\qquad
      g_i=\operatorname{arcosh}\max(1,|t_i-z_0|/d_0).
\]
All logarithmic singularities are integrable. Since
$g_i\ge0$, the lower bound just proved now yields
\begin{equation}\label{eq:residual}
 \log A_n=-n v_0+O(\log n),\qquad
   \sum_i g_i=O(\log n),\qquad \EE|H_0|=O(\log n).
\end{equation}
The second estimate measures the cost of roots lying
outside $I$. The last will give the distribution of
all the roots.

\section{Zeros of the optimizing polynomial}\label{sec:zeros}

In the range \eqref{eq:orderrange} we claim
\begin{equation}\label{eq:zeromean}
 \frac1n\sum_i t_i=\pi\eta\cot(\pi\eta)
                                   +O\left(\frac{\log n}{n}\right).
\end{equation}
In fact for the measure $\nu$ in \eqref{eq:mixturelaw},
\begin{equation}\label{eq:rootmeasure}
  \sup_{\operatorname{Lip}(f)\le1}
      \left|\frac1n\sum_i f(t_i)-\int f\dd\nu\right|
                                  \ll\frac{(\log n)^2}{n},
\end{equation}
where $\operatorname{Lip}$ denotes the Lipschitz
seminorm on $\R$. We prove the more precise first
moment separately since it enters the expansion for
$s_m$.

\subsection{Cosine coefficients}

For a root in $I$ let $Z_i=t_i$. For a root outside
put $\rho_i=\sgn(t_i-z_0)\exp(-g_i)$ and let
$Z_i=z_0+d_0\cos\Theta_i$ with angular density relative
to uniform measure on $[0,\pi]$ given by
\[
          \frac{1-\rho_i^2}{1-2\rho_i\cos\theta+\rho_i^2}.
\]
The $k$-th cosine moment is $\rho_i^k$, by the geometric
series. The sign of $t_i-Z_i$ is fixed, so
$\EE|Z_i-t_i|=d_0\sinh(g_i)\ll g_i$ since all roots
are bounded by Section~\ref{sec:order}. With
$\widehat\nu_n=n^{-1}\sum_i\operatorname{law}(Z_i)$,
the average distance moved is $O(\log n/n)$ by
\eqref{eq:residual}.

Write $T_k(\cos\theta)=\cos k\theta$ for the Chebyshev
polynomial. For $k\ge1$ the circle expansion gives
\[
 \EE\!\left[\cos(k\Theta)\log|X_0-t_i|\right]
             =-\frac1k\EE T_k((Z_i-z_0)/d_0).
\]
On the exterior, the smaller root in modulus of the
reciprocal quadratic is $\rho_i$. Expand
$\log|1-\rho_i\e^{\ii\Theta}|^2$.
On the interior use the two unit roots
$\exp(\pm\ii\arccos((t_i-z_0)/d_0))$, taking radial
limits. The logarithms converge in the integral,
since the singularities are dominated by translates
of $C+|\log|\sin(\Theta/2)||$ on the circle.
The same argument applies at the endpoints. Integrate
also with respect to a root distributed according to
$\nu$ and use \eqref{eq:potential} on $I$. This gives
\begin{equation}\label{eq:cosine}
  \int T_k((t-z_0)/d_0)\dd(\widehat\nu_n-\nu)(t)
                   =-\frac{k}{n}\EE[H_0(\Theta)\cos(k\Theta)] .
\end{equation}
Taking $k=1$ in \eqref{eq:cosine} proves
\eqref{eq:zeromean} by \eqref{eq:residual} and
$\int t\dd\nu=z_0/2$.

For \eqref{eq:rootmeasure} take the Fej\'er sum
$b_0+\sum_{k=1}^n b_k\cos(k\theta)$ of the even function
$g(\theta)=f(z_0+d_0\cos\theta)$, using multipliers
$1-k/(n+1)$. Its uniform error is $O(\log n/n)$ by
integrating $|\theta|$ against the kernel bounded by
$C\min(n,1/(n\theta^2))$ on $[-\pi,\pi]$.
Also
\[
        \sup_\theta\left|\sum_{k=1}^n k b_k\cos(k\theta)\right|
                                                     \ll\log n .
\]
Indeed this is the supremum of the convolution of the
bounded derivative $g'$ with the conjugate kernel
$2\sum_{k=1}^n(1-k/(n+1))\sin(k\theta)$, up to sign.
The kernel is an average of partial sums bounded by
$C\min(n,1/|\theta|)$ by the geometric series.
Apply \eqref{eq:cosine} to the Fej\'er sum and use
$\EE|H_0|\ll\log n$, then restore the original roots.
This proves \eqref{eq:rootmeasure}.

When $\eta\to0$, the limiting distribution in
\eqref{eq:mixturelaw} is that of $U_0(2+2\cos\Theta)$.
Integrating the arcsine density over $U_0$ gives
$\sqrt{(4-t)/t}/(2\pi)$ on $(0,4)$, the
Marchenko--Pastur law of parameter one. These are
roots of the auxiliary extremal polynomial. The
tangential law \eqref{eq:gue} concerns the actual
neighbours and has a different origin.

\subsection{The critical abscissa at large orders}

Since $A_n=a_*(n/\eta)^n$, equation \eqref{eq:residual}
gives
\[
       \log a_*=n\left(1-\log\frac{\pi n}{\sin(\pi\eta)}\right)
                                                   +O(\log n).
\]
Use $b_\lambda=\log(C_0/a_*)/\delta$,
$S=n b_\lambda-(n/\eta)\sum_i t_i$ and
\eqref{eq:meanslarge} in \eqref{eq:gammamean}. By
\eqref{eq:zeromean} we obtain
\begin{equation}\label{eq:orderimplicit}
   \frac{\delta\gamma_m(s)}{n^2}
       =\log\frac{\pi n}{\sin(\pi\eta)}-1
            -\delta\pi\cot(\pi\eta)
                        +O\left(\frac{\log n}{\eta n}\right).
\end{equation}
For $\eta=c_1/\log n$ with $c_1>0$ fixed the right
side is $(1-1/(2c_1))\log n+O(\log\log n)$.
Uniqueness of the sign change shows that
$\eta_m=2s_m-1\sim1/(2\log n)$.

At the zero the error in \eqref{eq:orderimplicit} is
therefore $O((\log n)^2/n)$. Set $Y_0=1/(2\eta_m)$
and $v=\log n$. Taylor expansion of the sine and
cotangent gives
\[
    Y_0=v+\log(2Y_0)-\tfrac12+\frac{\pi^2}{12 Y_0}
                                            +O(Y_0^{-2}) .
\]
First $Y_0=v+O(\log v)$, then
$Y_0=v+B+O((\log v)/v)$ with $B=\log v+\log2-1/2$.
Substituting once more proves \eqref{eq:orderlimit}
and Theorem~\ref{thm:order}. The same equation permits
expansion to any fixed order in $1/v$ with polynomial
coefficients in $\log v$. The derivative of the
difference of the two sides without the error tends
to one.

\section{The first unconstrained derivative}\label{sec:free}

From now through Section~\ref{sec:common} we consider
flat starts. The positions in \eqref{eq:flatgerm}
already give the macroscopic locations of the critical
points in units of $h$. To go further we need to know
what randomness remains once the positions are known.

\subsection{A fitted mean}

Use the observed start $w$, logarithm $z$ and neighbours
$u_j$ to specify the nodes $\xi(x,u)$ of
Section~\ref{sec:flat} with $x=\Re w-s$. Translate
vertically by the starting ordinate. On the main region
let $\bar g$ be the mean of the random logarithm under the
tilt attaining \eqref{eq:Ixi}, translated back so that
\begin{equation}\label{eq:fit}
           \bar g(w)=\bar g(w+hu_j)=z,\qquad 1\le j\le n.
\end{equation}
In \ref{case:height} exactly the same integrals over
prime phases define $\bar g$ from the observed data.
It is a deterministic function of these data. In
particular it is defined without conditioning the
height measure on exact positions. On the negligible
exception where the construction fails we make no
assertion about the fit.

Put $\bar X_j=(\partial+R)^j\bar g$. For $k\ge m$
extend the blocks of \eqref{eq:K} through degree $k$
and call their direct sum $K^{(k)}$. In the order with
real and imaginary parts for indices $0,\ldots,n$
first, write
\begin{equation}\label{eq:schur}
 K^{(k)}=
 \begin{pmatrix}K_m&C\\ C^{\mathsf T}&B\end{pmatrix},
             \qquad K^{(k)}_{\rm free}
                        =B-C^{\mathsf T}K_m^{-1}C .
\end{equation}

\begin{thm}[Fluctuations of the free coordinates]\label{thm:free}
For any fixed $k\ge m$, at a flat start,
\begin{equation}\label{eq:free}
      \left(\frac{X_j(w)-\bar X_j(w)}{\Omega}\right)_{m\le j\le k}
         \ \Longrightarrow\ \Gau(0,K^{(k)}_{\rm free}) .
\end{equation}
The Gaussian in real coordinates is nondegenerate and
asymptotically independent of the depth, the choice in
\eqref{eq:weightsflat} and the neighbour coordinates
in Theorem~\ref{thm:flatshape}. In height we assume
\eqref{eq:sharp}, and $X_j$ is taken on the good local
logarithm. Independence here means convergence of
product tests to the corresponding product predictions,
also along sequences where the level weights vary.
\end{thm}

\begin{proof}[Proof on the torus]
Use the weighted area formula of Section~\ref{sec:lists}
with any bounded continuous test of the displayed
variables. At fixed positions in the main region,
apply Proposition~\ref{prop:clt} to $Y(\xi)$ and the
extra coordinates, all centred under the specified
tilt. Set the first $m$ complex coordinates of this
density equal to zero in centred units. Integrate
against the test in the remaining coordinates. The
tails are uniformly small after normalization because
\eqref{eq:twoblocks} bounds the density in the first
coordinates weighted by any fixed moment of the
centred extra coordinates. The same argument as for
\eqref{eq:Li} removes the derivative weights up to
their common factor, even with the bounded test.
Dividing by the unweighted Gaussian density of the
first coordinates at zero gives exactly the covariance
in \eqref{eq:schur}, by completing the square.
Positive definiteness follows from the moment
integrals. These replacements are uniform along
all sequences in the region $Rx=o(1)$, $y/T=o(1)$.
The domination and localization of
Section~\ref{sec:flat} now give the joint assertion.
\end{proof}

\subsection{Stability of the centring}

For the sole purpose of \eqref{eq:free} we may compute
the means at depth zero with all neighbours at $h u_*$
and the derivative taken at this reference start,
retaining the observed $z$. This statement does not
replace the nodes in \eqref{eq:fit} for locating
critical points. The change of the nodes in units $1/R$
is
\begin{equation}\label{eq:fitnodes}
       O_{\PP}\left(\frac{1+\sqrt A}{N}\right).
\end{equation}
Indeed $Rx=O_{\PP}(1/N)$, $Rh\asymp A/N$ and
$|u_j-u_*|=O_{\PP}((1+A)^{-1/2})$. By the bounded
derivatives of the means in Lemma~\ref{lem:moving}
the change in the centring in units $\Omega$ is
$O_{\PP}((1+\sqrt A)/\sqrt N)=o_{\PP}(1)$.
We used $A=O(N/H)$ and $H\to\infty$.
This observation will permit transfer of the additional
coordinates in Section~\ref{sec:edges}.

\section{Critical points at the edge and in the interior}
\label{sec:critical}

We prove Theorem~\ref{thm:crit}. All limits below can
be taken first on compact sets of the displayed marks
away from the exceptional algebraic equalities, then
by exhaustion. At a flat start $F$ has a local logarithm
$g$ and $F'$ vanishes exactly where $g'$ vanishes.
In the random model the good cells of
Lemma~\ref{lem:control} suffice. In height the same
controls hold on the relevant cells when $A\to\infty$,
as shown in Sections~\ref{sec:input}--\ref{sec:edges}.
For bounded $A$ the local factor convergence in
\eqref{eq:Bfactor} suffices.

If $A$ is bounded, the derivative of $Z\prod_j(Z-u_j)$
has $n$ simple zeros strictly inside the unit disc
with probability tending to one. Indeed in the limiting
density the roots are distinct and interior almost
surely. The critical points are interior by Gauss--Lucas,
and their discriminant is a nonzero polynomial in
the positions, as can be checked at distinct real
roots. Differentiating \eqref{eq:flatgerm} on compact
sets and applying Rouch\'e on separated configurations
proves the claim, including the exclusion of other zeros
out to any fixed larger radius.

Suppose $A\to\infty$. The polynomial tends to $Z(Z+1)^n$.
Hence there is one critical point tending to $-1/m$
and $n-1$ tending to $-1$. In particular there are just
$n$ in any fixed disc of radius larger than one in these
coordinates. The limiting polynomial does not tell us
whether the last $n-1$ remain inside the unit circle.

\subsection{The intervening points}

Use $Z=u_*(1+\ii\tau_0/\sqrt A)$ with $\tau_0$ now a
complex coordinate. In this coordinate the start is
$\ii\sqrt A$ and the other points are
\begin{equation}\label{eq:tangents}
        t_j=v_j+\frac{\ii}{\sqrt A}(r_j+v_j^2/2)+O(A^{-1}).
\end{equation}
The logarithmic derivative in $\tau_0$ of the right
side of \eqref{eq:Bfactor} is
\[
       \frac1{\tau_0-\ii\sqrt A}
          +\sum_j\frac1{\tau_0-t_j}
          +\frac{\ii u_*}{\sqrt A}\frac{B'(Z)}{B(Z)} .
\]
The last term is $o(A^{-1/2})$, by the nonzero constant
limit of $B$ and Cauchy's estimates. The limiting
rational function $\sum_j(\tau_0-v_j)^{-1}$ has one
simple zero $p$ in each open interval between consecutive
ordered $v_j$. On a compact set of bounded $r,v$ with
the $v_j$ separated, each such zero stays uniformly
away from the poles and the other zeros. With
$S_p=\sum_j(p-v_j)^{-2}$ the derivative at $p$ is
$-S_p$. Rouch\'e and then Taylor expansion at $p$
give the nearby critical point at
\begin{equation}\label{eq:tauexp}
      \tau_0=p+\frac{\ii}{\sqrt A}
        \frac{1+\sum_j(r_j+v_j^2/2)(p-v_j)^{-2}}{S_p}
                       +o(A^{-1/2}).
\end{equation}
The one in the numerator is from the start itself.

Passing to the modulus of $Z$ subtracts $p^2/2$
from the coefficient of $\ii/\sqrt A$ in
\eqref{eq:tauexp} to give the scaled depth. Since
\[
         \sum_j\frac{v_j^2-p^2}{(p-v_j)^2}
                        =n-2p\sum_j\frac1{p-v_j}=n,
\]
we obtain \eqref{eq:interlace}--\eqref{eq:depthcritical}.
The resulting depths are strictly positive in the limit.
This proves inclusion of all the $n-1$ points with
probability tending to one, including their simplicity.
The condition on compact separated configurations is
removed using \eqref{eq:gue} and the radial laws.

\subsection{A bias in the interior position}

The first nonconstant term of $B$ now matters. From
\eqref{eq:Bformula} one has, on bounded discs,
\begin{equation}\label{eq:Bderiv}
                 \frac{B'(Z)}{B(Z)}
                        =-\frac{m}{m+1}Rh+o(Rh).
\end{equation}
Indeed the simplex weight of $Z$ has mean $1/(m+1)$.
The derivative of $\e^{Rh W}X_m(w+hW)$ equals the
weight of $Z$ times $h\e^{Rh W}X_{m+1}(w+hW)$.
It is $O(hH)$ by \eqref{eq:control}. The term containing
$R^mz$ gives relative derivative
$Rh/(m+1)+O((Rh)^2)$ before the outside exponential.
Its size dominates that of $X_m$ by a factor of
order $R$ or more. The outside exponential subtracts
$Rh$, proving \eqref{eq:Bderiv}.

Put $X=Z/u_*$ and $U_j=u_j/u_*$ locally in this
calculation. The interior critical point satisfies
\begin{equation}\label{eq:criticaleq}
       \frac1X+\sum_{j=1}^n\frac1{X-U_j}
              -\frac{m u_*}{m+1}Rh+o(Rh)=0 .
\end{equation}
At $U_j=1$, $X=1/m$, the derivative of the rational
part in $X$ is $-m^3/n$. If all $U_j$ change by the
same amount, the zero of the rational part follows
their common value divided by $m$. Write
\[
  U_j=1+\frac{\ii v_j}{\sqrt A}
                   -\frac{r_j+v_j^2/2}{A}+O(A^{-3/2}).
\]
Expand at the mean of the $U_j$ divided by $m$.
The centred linear terms cancel. The contribution
of the centred squares to the rational part is
$m^3\sum_j(v_j-\bar v)^2/(n^3 A)+O(A^{-3/2})$.
Thus the solution of \eqref{eq:criticaleq} is
\begin{align}
 \frac{\xi}{u_*}
  &=\frac1m+\frac{\ii\bar v}{m\sqrt A}
     +\frac1A\left(\frac{\overline{(v-\bar v)^2}}n
                       -\frac{\bar r+\overline{v^2}/2}{m}\right)
       \notag\\
  &\hspace{2em}-\frac{n u_* Rh}{m^2(m+1)}
                           +o_{\PP}(A^{-1}+Rh).\label{eq:interiorcomplex}
\end{align}
The derivatives used in this expansion are bounded on
a fixed neighbourhood of $1/m$ away from the poles.
Taking the modulus adds $\bar v^2/(2mA)$ at second order
before multiplying by $m$. Since $u_*\to-1$ we get
\eqref{eq:interior}, completing the proof.

For example, when $n=1$ the random term in
\eqref{eq:interior} is $-r_1/A$, opposing the
positive shift $Rh/6$. In general the two random
quantities $n\bar r$ and $n\overline{(v-\bar v)^2}$
tend independently to a gamma variable of shape $n$
and rate one, and a chi-square variable with $n^2-1$
degrees of freedom, the latter zero for $n=1$.
For the second assertion split off the constant
direction in \eqref{eq:gue}. The squared Vandermonde
on its orthogonal complement of dimension $n-1$ is
homogeneous of degree $n(n-1)$. Polar coordinates give
the stated distribution.

\section{One fluctuation for all the critical points}
\label{sec:common}

Define $\bar B$ by \eqref{eq:Bformula} with $\bar g$ from
\eqref{eq:fit}. This time keep the actual positions of
the neighbours in both the interpolation and the tilt.
The logarithmic derivative of $\bar g(w+hZ)-z$ in $Z$ is
\begin{equation}\label{eq:predict}
       \cL(Z)=\frac1Z+\sum_j\frac1{Z-u_j}
                                   +\frac{\bar B'(Z)}{\bar B(Z)} .
\end{equation}
Let $\Gamma$ be the complex Gaussian formed from the
two real coordinates of \eqref{eq:free} with $k=m$.
Its real and imaginary parts need not have equal variances.

\begin{thm}\label{thm:common}
For a flat start, assume \eqref{eq:sharp} in height.
With probability tending to one the zeros of $\cL$ in
$|Z|<2$ are simple, number $n$, and can be matched to
the critical points of Theorem~\ref{thm:crit} by proximity.
Write $\xi_i^*$ and $\xi_i$ for the matched positions,
predicted and actual, in the $Z$ coordinate. Then
\begin{equation}\label{eq:common}
   \left(-\frac{\sqrt N}{h}\cL'(\xi_i^*)(\xi_i-\xi_i^*)\right)_{i=1}^n
          \ \Longrightarrow\ \frac{e\Gamma}{m+1}(1,\ldots,1).
\end{equation}
The convergence is joint with the marks of
Theorem~\ref{thm:free}, using the same first free
coordinate. For $A\to\infty$ the size of the
displacement in $Z$ is $O_{\PP}(h/\sqrt N)$ in the
interior and $O_{\PP}(h/(A\sqrt N))$ at the edge.
\end{thm}

Thus the fluctuation is common after multiplication by
the local slope in \eqref{eq:predict}. The centring uses
the observed positions. The claim is about their joint
law with these displacements and does not prescribe a
conditional law at every fixed configuration.

\begin{proof}
First, for $j=m,m+1$ and fixed $C'$ we have
\begin{equation}\label{eq:extrauniform}
 \sup_{|v|\le C'h}|(X_j-\bar X_j)(w+v)|=O_{\PP}(\Omega).
\end{equation}
To verify it use the Taylor expansion of
$\e^{Rv}X_j(w+v)$ through any sufficiently high fixed
degree. Its derivatives are $\e^{Rv}X_{j+i}(w+v)$ at
order $i$. Take $k$ in Theorem~\ref{thm:free} so large
that $h^{k-m}H=o(\Omega)$. This is possible because
$h\ll D^{-(1-s)}$. The remainder for the terms through
index $k$ is negligible by \eqref{eq:control} with
$J=k+1$ and \eqref{eq:globalmoment} for the fitted mean.
For the very small radii in Section~\ref{sec:tiny} in
height the bound $O(R^{k+1}\log(D+1/h))$ there suffices
in place of $O(H)$. This proves \eqref{eq:extrauniform}.
Integrating once, uniformly on the same range,
\[
      \e^{Rv}(X_m-\bar X_m)(w+v)
          =(X_m-\bar X_m)(w)+O_{\PP}(h\Omega).
\]

Remove the factor $\e^{-RhZ}/m!$ common to $B$ and
$\bar B$, writing the remaining functions as $P_1(Z)$
and $\bar P_1(Z)$. In the main region $z/T=e+o(1)$.
The simplex formula and \eqref{eq:extrauniform} give
\begin{align*}
 \bar P_1&=-e+o(1),&
       \bar P_1'&=-e Rh/(m+1)+o(Rh),\\
 P_1-\bar P_1&=\frac{(X_m-\bar X_m)(w)}{RH}
                +O_{\PP}\left(\frac h{R\sqrt N}\right),&
 (P_1-\bar P_1)'&=O_{\PP}\left(\frac h{R\sqrt N}\right).
\end{align*}
These estimates are uniform on each fixed disc.
In the difference of logarithmic derivatives it is
therefore the change in the denominator that matters.
We obtain
\begin{equation}\label{eq:diffderivative}
 \frac{\sqrt N}{h}\left(\frac{B'}B-\frac{\bar B'}{\bar B}\right)
        =\frac{e}{m+1}\frac{(X_m-\bar X_m)(w)}{\Omega}
                                                 +o_{\PP}(1).
\end{equation}
In particular the right side, to first order, is
independent of $Z$. The error can be differentiated
on smaller compact sets by Cauchy's estimates.

For bounded $A$, work on compact sets where the
neighbours, the start and the zeros of the polynomial
derivative are all separated. On sufficiently small
discs about these last zeros, $\cL'$ is bounded away
from zero and $\cL''$ is bounded. The same holds
at the interior zero when $A\to\infty$. Existence,
simplicity and matching follow by Rouch\'e and
\eqref{eq:Bformula} for both factors. At the edge when
$A\to\infty$, use the coordinate $\tau_0$ of
\eqref{eq:tangents}. After multiplying by
$\ii u_*/\sqrt A$, the logarithmic derivative
\eqref{eq:predict} has the same limit there as the
actual one in the proof of \eqref{eq:tauexp}.
On separated sets of tangent positions, this gives
$|\cL'|\asymp A$, $|\cL''|=O(A^{3/2})$ in small discs
of radii comparable to $A^{-1/2}$ around its edge zeros.
There are no other zeros by the degree of the limiting
polynomial derivative on the circle $|Z|=2$.

Apply Rouch\'e on discs about $\xi_i^*$ with radii
a large multiple of $h/(\sqrt N|\cL'(\xi_i^*)|)$.
The estimates on the second derivative show that the
linear term dominates the quadratic remainder there.
By \eqref{eq:diffderivative}, increasing the multiple
gives arbitrarily high limiting probability of a
matching on all these discs. Taylor expansion at the
matched zeros gives \eqref{eq:common} with a common
$o_{\PP}(1)$ error relative to the vector with all
coordinates equal to the leading term on the right
of \eqref{eq:diffderivative}. The compact separation
conditions can now be removed as in
Section~\ref{sec:critical}.
\end{proof}

A comparison in height that only estimated the movements
of the roots under perturbation at the scale of $h$
would not directly give \eqref{eq:common}. Instead we
will transfer the free Taylor coordinates. The
calculation just made then takes place on the actual
function at its own observed roots.

\section{An approximation criterion for vertical intervals}
\label{sec:criterion}

We turn to the proofs in height. In the rest of the
paper ordinary probabilities in height refer to a
uniform translation parameter $u$ in
$[U-C_0,U+Y+C_0]$ for a sufficiently large fixed $C_0$.
Use $\EE_u,\PP_u$ for this measure. All arguments
hold for any fixed bounded enlargements required
for cells and endpoint estimates. Write
$F_u(w)=F(w+\ii u)$ and use
\[
       J_X(w,u)=\alpha\sum_{p^k\le X}
                 \frac{f(p)^k p^{-\ii ku}}{k p^{kw}} .
\]
For $\zeta$ take $\alpha=1$ and $f=1$.
Use $P_X$ for the section \eqref{eq:section}.
All functions in this part are considered on fixed
compact rectangles in $\Re w>s-\gamma$ with
$0<\gamma<s-1/2$ sufficiently small. We need a
neighbourhood of the strip up to a large fixed abscissa,
with room for the anchor discs of Section~\ref{sec:exception}.
These can be chosen with arbitrarily small fixed loss
on the left by first choosing the margin and then
placing the anchor sufficiently far right. We always
leave an additional margin to take derivatives.

\subsection{Two inputs}

For some fixed $\delta\in(0,1/2)$ let $X_0=Y^\delta$.
It suffices to have for a fixed $\delta_1>0$ either
\begin{align}
  \EE_u\sup_K|F_u(w)-P_{X_0}(w+\ii u)|^2
                                      &\ll Y^{-\delta_1},
                                                \label{eq:direct}\\
  \EE_u\sup_K|\log F_u(w)-J_{X_0}(w,u)|^2
                                      &\ll Y^{-\delta_1}.
                                                \label{eq:loginput}
\end{align}
Here $K$ denotes the required enlarged rectangle and
the second input uses a holomorphic logarithm.
In either case the right edge uses the determination
obtained by starting at large real part where $F$ is
near one. It is the branch going to zero as $\Re w$
tends to infinity. In applying the criterion we have
absolute convergence there, $F_u$ uniformly near one,
and no extreme solutions further right. We prove
the following consequences.
\begin{enumerate}
\item Outside a set of probability $O(Y^{-\delta_2})$
for some $\delta_2>0$, there is a holomorphic logarithm
$g$ of $F_u$ on the rectangle with
\begin{equation}\label{eq:logapprox}
              g(w)=J_{X_0}(w,u)+O(Y^{-\delta_2}).
\end{equation}
We use $g$ also in height for this function, with the
translation suppressed. Branches agree on the overlap
of good rectangles by their normalization on the right.
\item The number of indices of $F_u=a$ on any required
unit cell has bounded second moment. This bound holds
without removing the exceptional set.
\end{enumerate}

We use two elementary inequalities. For any finite sequence
of complex coefficients,
\begin{equation}\label{eq:mean}
       \EE_u\left|\sum_j b_j j^{-\ii u}\right|^2
                    \ll\sum_j(1+j/Y)|b_j|^2 .
\end{equation}
Majorize normalized interval measure by a constant times
a translated squared sinc function of scale $Y$ divided
by $Y$. Its Fourier transform is bounded and supported
in $[-C/Y,C/Y]$. At most $O(1+j/Y)$ integers $k$
satisfy $|\log(j/k)|\le C/Y$, so the assertion follows
from $2|b_jb_k|\le |b_j|^2+|b_k|^2$. For independent
prime phases with the same multiplicative extension,
orthogonality gives $\sum_j |b_j|^2$ exactly.
Also, on compact rectangles $K\subset\operatorname{int}K'$
and for holomorphic $V$,
\begin{equation}\label{eq:submean}
     \sup_K|V|^p\le C_{K,K'}\int_{K'} |V|^p\area,
                                             \qquad p>0,
\end{equation}
by the area submean inequality, uniformly in $p$.

For the direct input, write $P=P_{X_0}(w+\ii u)$ and
let $P_-$ be the corresponding section with exponent
$-\alpha$. Its coefficients are bounded in modulus by
$d_\alpha(j)$ by the local binomial expansions. Recall
$d_\alpha(j)\ll_{\alpha,\eta} j^\eta$ for each $\eta>0$.
To see this, majorize by a fixed integral divisor power.
Its prime-power coefficients grow polynomially in the
exponent and are at most exponential with a fixed base.
Absorb the exponential bound for large primes and use
the polynomial bound for the remaining finite set.
Write $J=J_{X_0}(w,u)$. The coefficients of both
\[
                    P P_--1,\qquad P'-J'P
\]
vanish through $X_0$ by the Euler identities. The other
terms have indices at most $X_0^2$ and coefficients
$O_\eta(j^\eta)$ before multiplication by $j^{-w-\ii u}$,
by the divisor bound, absorbing logarithms. Since
$X_0^2<Y$, \eqref{eq:mean} and \eqref{eq:submean} give
power savings in both squared suprema and a bounded second
moment for each individual section. Thus outside a
power-saving exception one can divide by $P$ with
arbitrarily small fixed power loss. Indeed one may
impose $|P_-|\le Y^{\epsilon_1}$ and $|P P_--1|<1/2$
there. Integrate $P'/P-J'$ horizontally, starting at a
right edge where the estimate follows by absolute
convergence with a power saving. This gives
\eqref{eq:logapprox} for $P$. The ratio $F_u/P$ is
$1+O(Y^{-\delta_2})$ outside a power-saving exception
by \eqref{eq:direct}, decreasing $\delta_2$ if necessary.
Its logarithm completes the proof. Under
\eqref{eq:loginput} apply Markov directly.

For the count use Jensen's bound on the anchor discs.
In \eqref{eq:direct} apply it to $(F_u-a)/\max(1,|a|)$.
At the anchor its modulus is bounded below, uniformly
for extreme targets, and the positive part of its log
modulus is at most $O(1+\sup_K |F_u|)$.
In \eqref{eq:loginput} use the bound in terms of
$1+\sup_K|\log F_u|$. Both controlling variables have
bounded second moment by \eqref{eq:mean}--\eqref{eq:submean}
and the respective input.

\subsection{Where the inputs hold}

For \eqref{eq:section} take
$\delta<\min(\eps,1/2)$. The bound from
\eqref{eq:mean}--\eqref{eq:submean} for the left side
of \eqref{eq:direct} is
\begin{equation}\label{eq:trim}
   \ll_\eta X_0^{1-2(s-\gamma)+\eta}
                  +Y^{-1}X^{2-2(s-\gamma)+\eta}.
\end{equation}
Both terms save powers of $Y$ under the conditions
of Section~\ref{sec:intervals} for $\gamma,\eta$
small enough. Here the same lower bound $s-\gamma$
is used on the enlarged rectangle. For $\exp J_{X_0}$
the input \eqref{eq:loginput} holds with zero error.

For $\zeta$ first suppose $Y\ge U^{2(1-s)+\eps}$,
including $Y=U$ if $\eps$ is chosen small. Use
Euler--Maclaurin summation with cutoff
$X=\lfloor U^{1+\epsilon_0}\rfloor$ for sufficiently
small fixed $\epsilon_0>0$. At $w+\ii u$,
$\sigma=\Re w$, the integral term has modulus
$O(X^{1-\sigma}/U)$, endpoint terms are $O_j(X^{-\sigma})$
and the remainder at fixed order $2j$ is
$O_j(X^{1-\sigma}(C U/X)^{2j})$ by integrating the
absolute value of the last derivative. Taking $j$
large in terms of $\epsilon_0$ gives a uniform power
saving in the approximation by this section. Trim by
\eqref{eq:trim} to obtain \eqref{eq:direct}.

For all four ranges of Section~\ref{sec:intervals} we use
the approximation results of
\cite[(36.1)--(36.3) and Section~37]{PoulyMax},
also stated in \cite[(7.5)--(7.6), Sections~7--8]{PoulyPoints}.
In those formulas translate the real displacement from
$s$ to the abscissa $w$ here, take the summation
length called $N$ there to be $X_0$, and keep the
same fixed margins. For \ref{case:bw} and
\ref{case:lh} the input is \eqref{eq:direct}.
The required second moment of $\zeta$ on the critical
line in an interval of length $2Y$ is
$O(Y^{1+\theta})$ for some $\theta<(s-1/2)/(1-s)$.
For \ref{case:bw} the bound
$O_\eta((Y+U^{\nu+\eta})\log U)$ used there follows from
Bourgain and Watt \cite[Theorem~3]{BouWatt}.
Here $(\nu+\eta)/(2\nu(1-s)+\eps)<1/(2(1-s))$
for small $\eta$, as required. For \ref{case:lh}
use $|\zeta(1/2+\ii u)|\ll_\eta u^\eta$.
The Mellin shift for a smooth cutoff of length $Y^\beta$
in \cite[Section~36]{PoulyMax} gives the two inequalities
$\theta<2\beta(s-\gamma-1/2)$ and
$2\beta(1-s+\gamma)<1$ for a power saving before and
after trimming. They are compatible by the bound on
$\theta$. One can take $\delta<\min(\beta,1/2)$.

For \ref{case:rh} the input is \eqref{eq:loginput}
on the branch from the right. In the notation of
\cite[Section~37]{PoulyMax} the loss $(\log U)^2$
in the squared error on shifting the logarithm can be
absorbed because $2/B<2\beta(s-1/2-\gamma-\eta)$
is compatible with $2\beta(1-s+\gamma)<1$ for
small $\gamma,\eta$. For \ref{case:almost} the input
is \eqref{eq:direct} simultaneously on the allowed
intervals. The proof there averages the long-interval
estimate over origins at dyadic lengths starting at
$Y_{\min}$, then uses positivity and \eqref{eq:trim}
to adjust the cutoff. The exceptional set is chosen
before any target or mark. In Theorem~\ref{thm:path}
apply this last input once with a fixed left edge
slightly smaller than $s_m$, retaining the margin
needed for the whole neighbourhood under consideration.
This gives one exceptional set also for varying $s$.
These arguments only need the
two displayed approximation bounds from the earlier
work, independently of any assertion there about a
neighbour. For context on the Riemann hypothesis see
the announcement by Alp\"oge \cite{AlpogeRH}.

\section{Preparing the short prime sum}\label{sec:input}

\subsection{A parameter for the smallest lengths}

For the full relative comparison put
\begin{equation}\label{eq:Zplus}
    Z_+=D+h^{-1},\qquad R_+=\log Z_+,\qquad
    N_+=N+R_+,\qquad L_0=\min(L,Z_+^{B_0})
\end{equation}
where $B_0$ is a sufficiently large fixed constant.
These are auxiliary parameters for the transfer only.
The shift of each $X_j$ is still $R$.
For rotating groups alone or for \eqref{eq:weak} we
have $c\asymp1$, so $Z_+\asymp D$.

Under \eqref{eq:sharp}, for some fixed $\eta_0>0$,
\begin{equation}\label{eq:scaleroom}
 L_0^s\hF\to\infty,\quad
 \frac{L_0}{R_+N_+}\to\infty,\quad
 \frac{\hF R_+^n}{q}\to0,\quad L_0^s\Omega\gg Z_+^{\eta_0}.
\end{equation}
Indeed $\hF$ increases with $h$ and is $O(D^{-1})$
at the largest allowed $h$. For $h\ge D^{-1}$ use
$Z_+\asymp D$, $N_+R_+\asymp D$ and
$\Omega=\alpha D^{1/2-s}/\sqrt R$.
For $h<D^{-1}$ use $Z_+\asymp1/h$,
$\hF\asymp D^{1-s}h^m\ll Z_+^{-(m-1+s)}$
and $N_+R_+\ll Z_+$. Also $1/\hF$ is at most a fixed
power of $Z_+$, which justifies the cap on $L_0$.
For the rotating comparison or for \eqref{eq:weak}
we need only the second and fourth estimates, both
following from $D=o(L)$ in that setting.
In particular $N_+=o(L)$ throughout.

\subsection{A cutoff much shorter than a power of the height}

For any fixed $A_0,B_1>0$ and $C_1$ large enough set
\begin{equation}\label{eq:short}
           j(w)=J_{Z_+^{C_1}}(w,u)
\end{equation}
in height, and use independent phases in place of
$f(p)p^{-\ii u}$ on the torus. On slightly smaller
rectangles than in \eqref{eq:logapprox}, in either
setting, we have
\begin{equation}\label{eq:precision}
  \sup |g-j|\le Z_+^{-B_1}
    \quad\text{outside probability }O(\e^{-A_0N_+}).
\end{equation}
The constants can be chosen for any fixed finite
number of derivatives as well.

To prove this it remains after \eqref{eq:logapprox}
to shorten the polynomial from $X_0$, or the infinite
series on the torus. Higher powers are absolutely
summable with a power saving in the cutoff, since we
can decrease the lower abscissa by a fixed margin and
still stay to the right of $1/2$. For the first harmonics
in a dyadic block $P<p\le2P$ beyond $Z_+^{C_1}$, take
\[
                   k=\left\lceil C_2N_+/\log P\right\rceil.
\]
In height truncate the last block at $X_0$.
Then $(2P)^k\le 2P\exp(2C_2N_+)\ll Y$, since $C_2$
is fixed first. Apply \eqref{eq:mean} to the $k$-th
power. The sum of squared coefficients is at most
$k!$ times the $k$-th power of the sum of the original
squared coefficients, by prime factorization and the
multinomial formula. In conjunction with
\eqref{eq:submean} this bounds the $2k$ norm of the
supremum by $C\sqrt{k}P^{1/2-s_0}$, with a fixed
$s_0>1/2$. The bound on the torus needs no length
restriction. Choose $\eta>0$ small compared with
$s_0-1/2$. For $C_1$ large enough this norm is at most
$P^{-3\eta}$. Markov's inequality for threshold
$P^{-\eta}$ costs at most
$P^{-\eta}\exp(-A_0N_+)$ for $C_2$ sufficiently large.
Summing the thresholds and the probabilities and
increasing $C_1$ gives \eqref{eq:precision}.

A second application to the entire short sum, with
$k=\lceil N_+\rceil$ and \eqref{eq:scaleroom}, gives
a bound $O(\sqrt{N_+})$ for the $2k$ norm of its
supremum, the higher powers costing $O(1)$.
Hence one can also require $\sup|g|\le C_{A_0}N_+$
with the same exceptional probability. The local
count on good cells is then $O_{A_0}(N_+)$ by Jensen.
The second moment bound of Section~\ref{sec:criterion}
handles the discarded cells by Cauchy--Schwarz.
Only starts will be counted in height. We do not need
an $m$-th moment for ordered lists there.

\section{Comparing rare events by a local positive kernel}
\label{sec:kernel}

Here is the measure estimate we will use. Truncating
a rapidly decreasing kernel by an absolute tail bound
could require a power of the large parameter between
the Fourier resolution and the allowed spatial error.
We need a comparison even when their ratio diverges
arbitrarily slowly.

\begin{lem}[Relative comparison]\label{lem:kernel}
Let $\mu,\mu_*$ be probability measures on $\R^k$,
$k$ fixed. Let $Z_+\to\infty$. The numbers
$M\ge1$, $r>0$ and $r^{-1}$ are bounded by powers of
$Z_+$ and $Mr\to\infty$. Let $E$ lie in a ball about
the origin of radius bounded by a power of $Z_+$, and
let $E^r$ be its open $r$-neighbourhood.
For each $y\in E^r$ assume that for some $\lambda$
the following bounds hold uniformly:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Write $\Psi=\log\int \exp(\lambda\cdot x)\dd\mu_*(x)$.
For a common number $W$,
$\lambda\cdot y-\Psi\ge W-O(\log Z_+)$ and
$|\lambda|r=o(1)$.
\item There are finite positive measures $\nu,\nu_*$,
where $d\nu_*=\e^{\lambda\cdot x-\Psi}d\mu_*$
and on $|x-y|\le r$ one has
$d\nu=(1+o(1))\e^{\lambda\cdot x-\Psi}d\mu$.
Their Fourier transforms differ by at most $Z_+^{-A_0}$
for $|\xi|\le M$.
\item The measure $\nu_*$ has a density $p$ of the required
differentiability.
For some fixed $B,\eta>0$, the derivatives of each
fixed order $j$ needed below are bounded everywhere by
$C_j Z_+^B(M Z_+^{-\eta})^j$.
\end{enumerate}
For any fixed $A>0$, if $A_0$ and the available
derivative order are sufficiently large, then
\begin{align}
     \mu(E)&\le(1+o(1))\mu_*(E^{2r})
                       +O(Z_+^{-A}\e^{-W}),\label{eq:oneway}\\
     \mu_*(E)&\le(1+o(1))\mu(E^{2r})
                       +O(Z_+^{-A}\e^{-W}).\label{eq:otherway}
\end{align}
On the left one may take outer probabilities, or,
for images of events, the probabilities of the
original events.
\end{lem}

\begin{proof}
Use the Fourier convention with phase $\e^{\ii\xi\cdot x}$.
Take a nonnegative Schwartz function $K$ of integral
one, positive near zero, whose smooth Fourier transform
is supported in the unit ball. One can square the
modulus of the Fourier transform of a smooth nonnegative
function supported in a sufficiently small ball and
normalize. Set $K_M(x)=M^k K(Mx)$ and write
\[
          B(\mu,y)=\int_{|x-y|\le r}K_M(x-y)\dd\mu(x).
\]
The truncated kernel lies between the two functions
\[
        K_M(x-y)(1-|x-y|^2/r^2),\qquad K_M(x-y).
\]
Both have Fourier support in $|\xi|\le M$ and Fourier
$L^1$ norms $O(M^k)$ since $Mr\ge1$. Positivity lets
us use the two full-space integrals as lower and upper
bounds for $B(\nu,y)$. Fourier inversion replaces
$\nu$ in both by $\nu_*$ with error $O(M^k Z_+^{-A_0})$.
The same bounds with $\nu_*$ hold for $B(\nu_*,y)$.

To compare the two bounding integrals, put
$p_0(u)=p(y+u/M)$. Their difference is
\begin{equation}\label{eq:gap}
         (Mr)^{-2}\int_{\R^k}|u|^2K(u)p_0(u)\dd u .
\end{equation}
Let $Q$ be the Taylor polynomial of $p_0$ of degree
$j-1$ at zero. The remainder is bounded on all of
$\R^k$ by $C'_j Z_+^{B-j\eta}|u|^j$. On polynomials of
this bounded degree,
\begin{equation}\label{eq:norms}
       \int |u|^2 K(u)|Q(u)|\dd u
          \le C_{j,k,K}\int_{|u|\le1}K(u)|Q(u)|\dd u .
\end{equation}
Indeed the functional on the right is a norm since $K$
is positive near zero, and the space is finite dimensional.
Return to $p_0$ on both sides of \eqref{eq:norms}.
It is nonnegative and $Mr\ge1$, so the integral
in \eqref{eq:gap} before its prefactor is at most
\[
             C_{j,k,K} B(\nu_*,y)+O_j(Z_+^{B-j\eta}).
\]
This is where a bound relative to the local mass replaces
an absolute tail estimate.

It follows that the two truncated weighted measures
agree on the kernel up to $o(1)B(\nu_*,y)$ and an
error smaller than any prescribed inverse power of
$Z_+$ by suitable choices of $A_0,j$. Only now remove
the weights. Throughout the truncated integral they
are uniformly equivalent to $\e^{\lambda\cdot y-\Psi}$.
By (i) the reciprocal costs at most a power of $Z_+$
times $\e^{-W}$. Thus, for any prescribed $A'$,
\begin{equation}\label{eq:localcomparison}
  |B(\mu,y)-B(\mu_*,y)|
           \le o(1)B(\mu_*,y)+O(Z_+^{-A'}\e^{-W}).
\end{equation}
The inequality is between functions independent of the
choice of tilt, so no measurability of the choice is
required.

Integrate over $E^r$. Each point of $E$ contributes
the full mass $\int_{|u|<Mr}K(u)\dd u=1+o(1)$,
and only points of $E^{2r}$ can contribute. Use Fubini
and choose $A'$ to absorb the volume. For an arbitrary set $E$, the integrated kernel is
a measurable majorant of its indicator times
$\int_{|u|<Mr}K(u)\dd u$. This proves the assertion
with outer probabilities on the left, and hence the
one for original events under a measurable map.
\end{proof}

The proof before removal of the weights also compares
the tilted measures themselves when a single tilt is
used on a box. We will use this observation for the
larger range \eqref{eq:weak}.

\section{Which linear tests are needed?}\label{sec:jets}

Fix a centre $w_0$ on the real axis after translation
by the height variable. We first restrict it to
$s-O(h)\le w_0\le s+C_3/R$. For sufficiently small
radii we will allow any $w_0$ in the fixed rectangle.
Take the finite Taylor data
\begin{equation}\label{eq:jettransfer}
          \mathcal U=(R_+^{-i}j^{(i)}(w_0))_{0\le i\le J},
\end{equation}
in real coordinates, for a sufficiently large fixed $J$.
Let $\mu$ be their law in height and $\mu_*$ their law
on the torus. We use $M=c_0 L_0^s$ with a sufficiently
small fixed $c_0>0$. To distinguish the smoothing radius
in Lemma~\ref{lem:kernel} from the relative distance $r$
in \eqref{eq:decangle}, denote the former by $\epsilon$.

\subsection{Real tests on the torus}

We use the following family of real random variables $Q_0$.
Write them first for the exact logarithm on the torus.
\begin{enumerate}
\item Take $P\cdot Y(\xi)/q$ in \eqref{eq:Y} at any of
the positions of a flat list with $|z|\ll T$. Use
the optimizer in Lemma~\ref{lem:moving}.
\item Take $P\cdot Y/q$ for the two coordinates
of \eqref{eq:Yrot} at a rotating pair in
\eqref{eq:rotcompact}. Use the optimizer inside the
box of Proposition~\ref{prop:locate}, and the test of
\eqref{eq:outside} elsewhere. In either case
$|P_0|\ll1$, $|P_1|\ll1/R$.
\item We also use $\Re(\omega X_i(w))/q$ for fixed $i$,
bounded $\omega$ and $\Re w\ge s-C_4/R$ in the
rectangle, to prove the cell bounds.
\end{enumerate}
In the first two cases the start may have nonzero
imaginary part relative to the centre. Translate the
formulas for the linear tests accordingly. All nodes
are within a fixed multiple of $h$ of $w_0$. Conjugation
as in Section~\ref{sec:rotation} is a real linear map.
In the third case we can use $w$ itself as centre.

Replace $g$ by the degree $J$ Taylor polynomial of
$j$ at $w_0$, giving $Q=\lambda'\cdot\mathcal U$.
Here and below $\lambda'$ denotes a vector, unrelated
to the scalar $\lambda$ in \eqref{eq:rotparams}.
In the two group tests we have respectively
\begin{equation}\label{eq:testnorms}
       |\lambda'|\ll R_+^n/q,\qquad |\lambda'|\ll 1/q .
\end{equation}
Indeed \eqref{eq:simplex} differentiates the Taylor
polynomial at most $n$ times. In the second case
$R_+\asymp R$ and $P_1$ absorbs the one derivative.
There is no inverse power of a node separation.
For the single point test the truncation in Taylor
degree is exact when $J\ge i$.

We record the following accuracy convention. For each
fixed $B_2>0$, $J$ and $C_1$ can be taken large enough
that
\begin{equation}\label{eq:psijet}
       \Psi=\log\int \e^Q\dd\mu_*
          =\log\EE \exp Q_0+O(Z_+^{-B_2}).
\end{equation}
On cells satisfying \eqref{eq:precision} and the bound
$\sup|g|\ll N_+$ the test on the actual function in
either problem differs from $Q$ by $O(Z_+^{-B_2})$ as
well. We can require these accuracies for any fixed
finite set of additional Taylor derivatives needed at
the start.
Indeed $R_+h\ll Z_+^{-\eta_1}$ for some fixed $\eta_1>0$,
by splitting at $h=1/D$. Cauchy's estimates on a fixed
disc, or a disc of radius $1/R_+$, give a factor
$(C R_+h)^{J+1-i}$ for the Taylor remainder through
derivative $i$, besides fixed powers of $Z_+$. Take
$B_1$ in \eqref{eq:precision} sufficiently large too.

For \eqref{eq:psijet} apply the Taylor bound to each
prime separately. With $s_1>1/2$ just below the smallest
abscissa on the enlarged set, the local suprema of the
tests are bounded by
$C(1+R_+)^{C_5}p^{-s_1}/q$. The Taylor errors have
in addition the small factor just exhibited. For
omitted terms $p^k>Z_+^{C_1}$, decrease $s_1$ slightly
in the majorant to gain a fixed negative power of
$Z_+^{C_1}$. These bounds apply to the angular first
derivative too by the geometric decay in $k$.
Thus the sum of the squares of the local errors can
be made smaller than any prescribed inverse power
of $Z_+$. Every local error has mean zero before
tilting. To bound its mean in differentiating the
log integral along the segment between the tests,
interpolate once more from zero tilt. This gives a
covariance, bounded by twice the product of the local
suprema of the error and the interpolated test.
Cauchy--Schwarz over primes proves \eqref{eq:psijet}.
The same proof works for any fixed multiple of the
test. For the single point test no factor depending
on the Taylor degree is needed.

\subsection{Moments and densities}

For $k=\lceil K N_+\rceil$ with $K\ge1$ fixed and
$\|\cdot\|_p$ taken on the torus,
\begin{equation}\label{eq:Qmom}
     \EE \e^{4|Q|}\le \e^{C_6N},\qquad
          \|Q\|_{8k+4}\le C_7(1+\sqrt K)N_+ .
\end{equation}
Here $C_6,C_7$ are independent of $K$.
For $Q_0$ the first harmonics in units $q$ have
majorants
\[
       C(1+|x|)^{C_8}\exp(sx+C_9|x|/R),\qquad x=\log(D/p).
\]
Use the multiplier \eqref{eq:multip} or its two-node
version. Below $D$ the sum of the majorants is $O(N)$.
Above $D$ the sum of their squares is $O(N)$ by the
prime estimates of Section~\ref{sec:primes}. The
higher powers have absolute sum $O(R^{C_{10}}/q)=o(N)$.
The difference between $Q$ and $Q_0$ has arbitrarily
small square sum of local bounds, as just proved.
For independent centred variables bounded by $b_p$
in modulus, the exponential moment at $v\in\R$ is
at most $\exp(v^2\sum b_p^2/2)$ by the chord bound
and $\cosh x\le\e^{x^2/2}$. Integrating the corresponding
tail bound gives a norm of order $a\ge2$ at most
$C\sqrt{a\sum b_p^2}$. This proves \eqref{eq:Qmom}.

On each fixed block of primes comparable to $D$, the
local exponent $Q$ is bounded in angular $C^1$ norm.
Under the weight $\e^{Q-\Psi}$ the hypotheses on the
phases in Lemma~\ref{lem:block} hold. Apply the lemma
to the $J+1$ coordinates $(\partial+R)^i j(w_0)$.
Omitting the high prime powers on that block leaves
the same lower bound on the first harmonic and the
same small error in angular $C^2$. The change from
these coordinates to \eqref{eq:jettransfer} and its
inverse have norms at most a fixed power of $R_+$.
Thus Fourier inversion gives for the density of
$\mathcal U$ under the tilt, in dimension $k'=2(J+1)$,
\begin{equation}\label{eq:jetdensity}
        \|\nabla^a p\|_\infty
           \ll_a R_+^{C_J(1+a)}\Omega^{-k'-a}.
\end{equation}
This holds for any prescribed finite range of orders
once $D$ is sufficiently large. It implies the derivative
requirement of Lemma~\ref{lem:kernel} by
\eqref{eq:scaleroom}. When $R_+\gg N$ and $Q=0$, we
can also use any centre in the fixed rectangle. Use
the same block with scale $\alpha D^{-w_0}\sqrt N$
as in the proof of the fixed-block assertion. The extra
powers of $D$ are then $Z_+^{o(1)}$ at every fixed order
and the required bounds still hold.

\section{Fourier comparison in height}\label{sec:compare}

\subsection{A positive weight on the height interval}

For the tests in Section~\ref{sec:jets} put
\begin{equation}\label{eq:weights}
  E_{2k}(x)=\sum_{i=0}^{2k}\frac{x^i}{i!},\qquad
  \dd\nu=\e^{-\Psi} E_{2k}(Q)\dd\mu,\qquad
  \dd\nu_*=\e^{Q-\Psi}\dd\mu_* .
\end{equation}
We also allow $Q=0$. The polynomial is positive on
the real axis by Taylor's formula for negative $x$
and by its coefficients for positive $x$. For
$k=\lceil K N_+\rceil$ with $K$ sufficiently large,
it is equivalent to $\e^x$ on $|x|\le C N_+$, for
any given $C$, with exponentially small relative error.
By \eqref{eq:Qmom}, on the torus we have, for any
prescribed $A_3$ after increasing $K$,
\begin{equation}\label{eq:weightloss}
 \|E_{2k}(Q)-\e^Q\|_2
    \le \|\e^{|Q|}\|_4\,
       \frac{\|Q\|_{8k+4}^{2k+1}}{(2k+1)!}
                         \ll \exp(-A_3 N_+).
\end{equation}
Here $(1+\sqrt K)/K\to0$. The normalization
$\e^{-\Psi}\le1$ follows by Jensen's inequality.

Take
\[
  k_0=\lfloor c_1 L_0/R_+\rfloor,\qquad M=c_0 L_0^s
\]
with $c_1$ small enough, then $c_0$ small enough.
By \eqref{eq:scaleroom}, $k_0/N_+\to\infty$.
The following moment comparison will be used several
times. For real linear forms in $\mathcal U$ with
coefficients bounded by fixed powers of $Z_+$, each
prime-power index and the sum of moduli of the
coefficients in the exponential sum are bounded by
fixed powers of $Z_+$. The conjugates are included.
Thus in products through degree $2k_0+4k$ the
frequencies are $\log(a/b)$ with $a,b\in\N$ and the
indices and coefficient sums are bounded by
\[
            \exp(C_{11}(k_0+k)R_+)\le Y^{1/4}.
\]
This includes the Taylor polynomials below, since the
factorial denominators can only decrease the bounds.
First fix the powers, including the cutoff $C_1$.
Then $c_1$ can be chosen to give the last inequality.
The terms with $a=b$ give exactly the integrals on
the torus by unique factorization. Each term with
$a\ne b$ has average $O(Y^{-3/4})$ before multiplication
by its coefficient since $|\log(a/b)|\gg Y^{-1/4}$.
The total error is $O(Y^{-1/2})$. Applying this to
$E_{2k}(Q)^2$ and using \eqref{eq:weightloss} shows
that the $L^2$ norms of the polynomial weight in both
measures are at most $\exp(C_{12}N)$.

\subsection{The available frequencies}

In either measure
\begin{equation}\label{eq:Umoment}
                \|\mathcal U\|_{2k_0}
                         \ll L_0^{1-s}/R_+ .
\end{equation}
Indeed $\log L_0\asymp R_+$ by the bounds on $L_0$
in Section~\ref{sec:input}. The factor
$(\log(p^j)/R_+)^i$ is bounded at the cutoff for each
$i\le J$. The higher powers cost $O(1)$. Sum the first
powers up to $L_0$ absolutely, obtaining the right
side by the prime number theorem and $w_0\ge s-O(h)$.
Here $h\log L_0=o(1)$. For the rest apply
\eqref{eq:mean} to the $k_0$-th power, as in
Section~\ref{sec:input}, and use
\[
        \sqrt{k_0}
       \left(\sum_{p>L_0}p^{-2w_0}\right)^{1/2}
          \ll \sqrt{\frac{L_0}{R_+}}
              \frac{L_0^{1/2-s}}{\sqrt{\log L_0}}.
\]
This proves \eqref{eq:Umoment}, including when the
upper part is empty.

For $|\xi|\le M$, expand $\exp(\ii\xi\cdot\mathcal U)$
through degree $k_0-1$. The $L^2$ norm of the error
is at most
\[
       \frac{(C M L_0^{1-s}/R_+)^{k_0}}{k_0!}
                    \le 4^{-k_0}
\]
by the choice of $c_0$. Multiply by the weight and
apply Cauchy--Schwarz, then compare the polynomials
and use \eqref{eq:weightloss}. This yields, with any
prescribed $A_4$ by the choice of $K$,
\begin{equation}\label{eq:Fourierheight}
  \sup_{|\xi|\le M}|\widehat\nu(\xi)-\widehat\nu_*(\xi)|
                      \ll\exp(-A_4 N_+).
\end{equation}
The use of $N_+$ in this error gives any required power
saving in $Z_+$, even when its logarithm is large.

\subsection{Good cells in height}

Fix $C_{13}>C_m+2$ before choosing the control constants.
If $s$ varies on a compact interval, use the supremum
of $C_m$ there. The choice ensures \eqref{eq:Ssmall}
when $R_+>C_{13}N$. For $R_+\le C_{13}N$ the bounds
in Lemma~\ref{lem:control} hold in height on cells
satisfying \eqref{eq:precision}, outside probability
$O(\exp(-A_5N_+))$ for any fixed $A_5$ by the choice
of the control constants. In fact apply the moment
comparison to $E_{2k}(Q)$ for the third family of
tests in Section~\ref{sec:jets}. Its mean is bounded
by the torus exponential mean plus the errors in
\eqref{eq:weightloss} and the polynomial comparison.
Use the cumulant estimates of Lemma~\ref{lem:control}
and \eqref{eq:psijet} there. For the supremum,
$E_{2k}$ is convex since $E_{2k}''=E_{2k-2}>0$.
Applied to a real part it gives a subharmonic function.
Its value for a positive argument above the chosen
threshold is bounded below by the value at the
threshold, equivalent there to the exponential by
the choice of $K$. Apply the disc argument of
Lemma~\ref{lem:control} to this function of the
short sum. The error of \eqref{eq:precision} is
absorbed by leaving room in the thresholds. This
argument avoids a grid whose size could depend on
the cutoff. We can impose the controls through any
fixed derivative order. As on the torus, on these
good cells Proposition~\ref{prop:geometry} applies.

\subsection{The cost at a qualifying start}

Consider the image under \eqref{eq:jettransfer}
of an event on good cells with at least one qualifying
start within $h$ of $w_0$. Take one class at a time.
For flat starts set $W=-\log\cS$, for rotating starts
$W=-\log\cR$ with $c\asymp1$. The corresponding test
of Section~\ref{sec:jets} at that start satisfies
\begin{equation}\label{eq:witness}
    |Q|\ll N,\qquad Q-\Psi\ge W-O(R_+).
\end{equation}
Indeed the exact linear test at the prescribed values
is $O(N)$, by \eqref{eq:b} or \eqref{eq:Brot} and the
bound on $P_1$. For the flat group its excess over
the log integral is $I_x(u,y)$, bounded below by
$E_h(\phi)$ by \eqref{eq:flatlimit}, the depth derivative
and \eqref{eq:Epp}. The logarithm of the remaining
factor in \eqref{eq:S} is $O(R_+)$. For rotation, inside
the box use the two monotonicities in \eqref{eq:vr}
and the minimum over the lattices. Outside use
\eqref{eq:outside} and the comparison to the closest
lattice point in Section~\ref{sec:spacing}. Finally
\eqref{eq:psijet} and the approximation on good cells
change the bounds by $o(1)$.

Choose $\epsilon=o(\hF)$ for flat groups, and
$\epsilon=o(q)$ for rotation, with $M\epsilon\to\infty$.
For instance use the geometric mean of the indicated
upper scale and $M^{-1}$. This is possible by
\eqref{eq:scaleroom}, or for rotation by $D=o(L)$.
The product $|\lambda'|\epsilon$ tends to zero by
\eqref{eq:testnorms}. Thus throughout the
$2\epsilon$-neighbourhood of each such image point
the same test satisfies \eqref{eq:witness} with
unchanged orders. Lemma~\ref{lem:kernel} applies by
\eqref{eq:weights}, \eqref{eq:jetdensity} and
\eqref{eq:Fourierheight}. All choices needed for
inverse powers of $\epsilon$ can be made before
fixing the small constants in $M,k_0$ since
$M\le Z_+^{sB_0}$. In particular, two good cells with
data within $2\epsilon$ of each other have logarithms
$g,\widehat g$ satisfying on every fixed dilation of
the $h$-disc
\begin{equation}\label{eq:close}
   |(g-\widehat g)^{(i)}|\ll_i R_+^i\epsilon
\end{equation}
for every fixed range of $i$ specified in advance.
This follows by evaluating the Taylor polynomials,
using $R_+h=o(1)$ and the accuracy convention of
Section~\ref{sec:jets}. It also holds without a tilt
for the good cells of Section~\ref{sec:tiny} below.

\section{From local events to counts of starts}
\label{sec:roots}

Assume first $R_+\le C_{13}N$ for an arbitrary fixed
$C_{13}$. We use \eqref{eq:sharp} for flat groups
and only $D=o(L)$ when considering rotation alone at
$c\asymp1$.

\subsection{Averaging the centres}

Integrate over $w_0$ from $s-h$ to the right end of the
strip plus $h$, cutting off at a fixed large real part
if necessary. At each centre count the qualifying starts
of the chosen class in $|w-w_0|\le h$ after translation
by $u$. Retain the real-part condition on the start,
leaving both coordinates of its neighbours unrestricted
apart from proximity. Write $K(w_0,u)$ for this count.
Then the density of starts of the class is
\begin{equation}\label{eq:centres}
     \frac{1+O(1/Y)}{\pi h^2}
         \int\EE_u K(w_0,u)\dd w_0 + O(Y^{-1/2}).
\end{equation}
Indeed each interior start contributes a full area
$\pi h^2$ in the two centre coordinates. The endpoints
cost at most the count on a bounded number of unit cells
divided by $Y$. The integral of the cell count squared
over the enlarged interval is $O(Y)$. To bound the count
at an endpoint, use a cell enlarged by a fixed constant,
containing the same points for an interval of translations
of length one, then apply Cauchy--Schwarz. This proves
the error in \eqref{eq:centres}. On the torus the formula
holds exactly without endpoint errors, by stationarity
and Fubini. The argument works with bounded weights on
starts. A branch-dependent weight in height is defined
by continuation from the right at the start wherever
available. On good cells these choices agree.

In \eqref{eq:centres} we can discard all bad cells.
Indeed $\cS,\cR\ge\exp(-C_{14}N_+)$ in the respective
ranges, by \eqref{eq:S} and \eqref{eq:Rot}. Since
$N_+=o(L)$, the endpoint error is negligible. For
the other errors use the second moment and the
arbitrarily large rates of the good-cell bounds,
allowing also for $h^{-2}\le Z_+^2$. In particular
$w_0$ need only range up to $s+C_3/R$ by
Proposition~\ref{prop:geometry}.

On good cells the presence of one such start bounds
the number of indices in the centre disc by a fixed
constant $K_0$. For flat starts, the proof of
Proposition~\ref{prop:geometry} excludes any other index
even in a fixed dilation of the disc. For rotation
use injectivity there and the bounded image diameter
in \eqref{eq:affine}. Write
\[
          K(w_0,u)=\sum_{i=1}^{K_0}
                        {\bf1}_{\{K(w_0,u)\ge i\}} .
\]
For each event intersected with the good cells apply
\eqref{eq:oneway} to its image. The bound
\eqref{eq:witness} at any one of the starts suffices.
After integration the additive error is negligible
by taking the power in \eqref{eq:oneway} greater than
three. To obtain an upper bound it thus suffices to
count on the torus the images of all these starts
under perturbations \eqref{eq:close}, allowing a
negligible exceptional contribution there. More
precisely, if every good torus cell near an image
with $i$ starts has at least $i$ starts with relaxed
conditions, or belongs to a specified exceptional
event, use the relaxed counts and $K_0$ times that
exceptional probability. These bounds are measurable
on the original spaces.

For the reverse inequality start on the torus with
slightly stricter conditions and apply \eqref{eq:otherway}.
In each case we match distinct indices to distinct
indices. Replacing the centre disc radius by
$h(1+o(1))$ changes its area by a factor $1+o(1)$.
No such relative tolerance on the qualification
radius itself may be assumed in advance.

For joint laws it suffices to prove the lower comparison
for every continuous weight taking values in $[0,1]$ on
a compact set of typical marks. In fact upper comparison
for the total and lower comparison for the complement
then suffice, by exhaustion. One can use the same event
argument, integrating the events that the weighted
sum exceeds $t_0$ over $0\le t_0\le K_0$. A change
$o(1)$ of each weight on matched points decreases the
test threshold by at most $K_0 o(1)$, with the resulting
error bounded by $o(1)$ times the mass of nonempty
events. It suffices to start the integration above this
small loss. The marks below include discrete labels
that agree exactly, so arbitrary bounded factors in
these labels are allowed.

\subsection{Rotation and the common motion of the points}

Near a rotating group $|g'|\asymp RH$ and
$|g''|\ll R^2 H$ on each fixed dilation, with variation
of $g'$ of relative order $O(1/H)$. The same holds
along $g_\tau=g+\tau(\widehat g-g)$ for $0\le\tau\le1$
by \eqref{eq:close}, since $R_+\asymp R$.
Each solution at a fixed level continues uniquely, at
distance
\[
                  O(\epsilon/(RH))=o(1/D)
\]
from its original position. This follows by Rouch\'e
on a circle of a sufficiently large multiple of that
order, and injectivity. Distinct levels remain distinct.
For two such indices at distance $O(h)$ the difference
of their displacements is much smaller. Their velocities
are values at the current points of
\[
                  -\frac{\widehat g-g}{g_\tau'} .
\]
Its derivative is $O(\epsilon/H)$ by \eqref{eq:close}.
Integrate the difference in velocities to find a change
of the relative displacement in units $h$ of
\begin{equation}\label{eq:commonmotion}
                      O(\epsilon/H)=o(1/N).
\end{equation}
The individual displacement bound would not suffice
for this conclusion.

Thus the membership of the decisive solution can be
tested with radius tolerance $o(1/N)$ in relative units
and the depth with tolerance $o(1/D)$. The angular change
is $o(1/N)=o(1/(R\sqrt N))$. The level and hence the
centring $\theta(\omega)$ stay fixed. By the last
assertion of Section~\ref{sec:spacing} the enlarged and
contracted pair integrals have the same equivalent and
marked laws. The next sign, when excluded, is farther
out by order $1/H$ on the typical configurations.
These comparisons prove \eqref{eq:rotmain} and
Corollary~\ref{cor:rotlaw} in height. The arguments
using \eqref{eq:affine} and \eqref{eq:signsplit} there
now give Theorem~\ref{thm:rotshape} as well.

\subsection{One logarithm with bounded $A$}

Put
\begin{equation}\label{eq:epsilonflat}
       \epsilon_0=\frac{\epsilon}{RH h^m}
                         =o((1+A)^{-m/2}).
\end{equation}
By \eqref{eq:Bfactor} and \eqref{eq:Bformula} the
normalized function has a factor $B$ bounded above
and bounded away from zero on fixed discs. Therefore
the two sets of $m$ roots of the specified level can be
matched to within $O(\epsilon_0^{1/m})$ in units $h$.
Indeed take the union of discs of radius
$C\epsilon_0^{1/m}$ about the roots in those units.
On the boundary the product of the $m$ distances is
at least $C^m\epsilon_0$. Rouch\'e on each component
preserves the number of indices and each component has
diameter $O(\epsilon_0^{1/m})$. Radii can be perturbed
slightly to avoid tangencies. The procedure matches
the entire multiset at once, even if several indices
serve as starts for overlapping groups. All nearby
solutions belong to this one level by the variation
bound in Proposition~\ref{prop:geometry}.

For bounded $A$ this gives $o(h)$ accuracy and hence
$o(1/D)$ in depth. The margin estimates following
\eqref{eq:Bformula} and the centre averaging give
\eqref{eq:flatmain} and the position law in this
range. For the lower bound we can use configurations
with all relative separations bounded below, losing
arbitrarily little limiting mass by \eqref{eq:disklaw}.
Their matched points are simple. We return to the
additional derivative marks below.

\section{Stability when the neighbours concentrate}
\label{sec:edges}

Suppose $A\to\infty$. The first matching in
Section~\ref{sec:roots} moves the roots by
$o(A^{-1/2})$ in units $h$. This is enough for
the tangential positions. The radial tolerance is
smaller, of order $1/A$. We prove a finer assertion
outside sets negligible in the count.

\subsection{Isolating the start}

For the upper bound, start with a qualifying group
in height and consider any good torus cell with data
within $2\epsilon$. Use a tilde for the resulting torus
positions. It suffices first to work with $Rx$ and
$|y|/T$ smaller than a sufficiently small fixed constant,
where $x=\Re w-s$. Indeed the upper bound in
Proposition~\ref{prop:list} applies to the matched
positions, with $\widetilde x\ge-o(\sqrt A/D)$ and
$|\widetilde u_j|\le1+o(A^{-1/2})$. Outside this region
\eqref{eq:flatlimit} still gives a fixed gap in units
$N$, since $A=o(N)$. All other factors in comparison
to \eqref{eq:S}, after keeping $h^d$ in both integrals,
cost at most powers of $D$.

Rotate both sets of displacements by
$\e^{-\ii\vartheta_h(y)}$, writing $u_j'$ and
$\widetilde u_j'$ for the new coordinates. The
logarithm $z$ is unchanged. Set
\begin{equation}\label{eq:edgeE}
               E=A\sum_j(1+\Re u_j')\ge0 .
\end{equation}
If $E\ge c_1 A$ for any small fixed $c_1>0$, the
cost over the minimum is $\gg A$ by
\eqref{eq:variation}. The rough perturbation in all
positions, depth included, costs at most $o(\sqrt A)$
by the derivative bounds in Lemma~\ref{lem:moving}.
More explicitly the depth integral from
$-o(\sqrt A/D)$ contributes at most
$C\exp(o(\sqrt A))/D$ times the depth-zero exponential,
by the positive depth derivative. Sum over $y$ by
\eqref{eq:Epp} and \eqref{eq:fold}. The remaining
volume integral has bounded Vandermonde and bounded
area. Compared to \eqref{eq:S} we thus lose at most
a power of $A$ against the exponential gap in $A$.
This suffices however slowly $A$ grows.

For $E<c_1 A$, each neighbour satisfies
\[
               |1+u_j'|^2\le2(1+\Re u_j')\le2E/A .
\]
Choose $c_1$ so that the neighbours are within $1/4$
of $-1$. The isolated start moves by $O(\epsilon_0)$
in units $h$, by the lower bound for its distance to
all other roots in \eqref{eq:Bfactor}. In particular
its depth changes by $o(1/D)$. Every coefficient of
the monic polynomial of the $n$ neighbours changes
by $O(\epsilon_0)$ as well. To see this, on the circle
$|Z+1|=1/2$ in these rotated units, the ratio of the
perturbed to the original function after subtracting
$z$ is $1+O(\epsilon_0)$ by \eqref{eq:Bfactor}.
Integrate $Z^i$ against the logarithmic differential
of the ratio for $1\le i\le n$. Integration by parts
using the small logarithm on the circle bounds the
changes of the power sums by $O(\epsilon_0)$. Newton's
identities give the coefficient bound, and changing
the origin to the perturbed start preserves it.
This argument permits repeated neighbours.

Consequently, with $\widetilde x_+=\max(0,\widetilde x)$,
\begin{equation}\label{eq:edgeupper}
 I_{\widetilde x}(\widetilde u,y)
      \ge E_h(y)+c_2 E+c_2D\widetilde x_+-o(1)
\end{equation}
for some $c_2>0$. At the minimizing configuration the
gradients in the rotated coordinates are equal, real,
positive and of size comparable with $A$. Thus the
linear term at the perturbed positions still contributes
at least a positive multiple of $E$ minus $O(A\epsilon_0)$,
using the sum of the roots. Here $A\epsilon_0=o(1)$.
By \eqref{eq:variation} the Hessian in the Cartesian
coordinates is $o(A)$, and the sum of squared distances
to $-1$ of the perturbed neighbours is $O((E+1)/A)$
by the rough perturbation bound. The quadratic error
is therefore $o(1+E)$. Use the depth derivative and
$\widetilde x\ge-o(1/D)$ to finish \eqref{eq:edgeupper}.

\subsection{Volume in coefficient coordinates}

On the slice $j\le E<j+1$, $j$ a nonnegative integer,
use coordinates
\[
           W_i=-\ii\sqrt A(1+u_i'),\qquad
           \widetilde W_i=-\ii\sqrt A(1+\widetilde u_i').
\]
Then $|W_i|\ll\sqrt{1+j}$ and
$|\Im W_i|\le(1+j)/\sqrt A$. The affine change of
variable multiplies the coefficient error by at most
$O(A^{n/2})$, so the two monic polynomials with roots
$W_i$ and $\widetilde W_i$ have coefficient differences
\begin{equation}\label{eq:smallcoeff}
             O(A^{n/2}\epsilon_0)=o(A^{-1/2})
\end{equation}
by \eqref{eq:epsilonflat} and $n=m-1$. The real parts
of the perturbed coefficients are $O((1+j)^m)$,
and their imaginary parts are $O((1+j)^m/\sqrt A)$
by expanding the elementary symmetric functions.

In the torus list integral use the upper bound of
Proposition~\ref{prop:list}. The distance factors to
the start are bounded. Scaling the remaining squared
Vandermonde and areas to $\widetilde W$ gives the
factor $A^{-n(n+1)/2}$. Now change variables to the
coefficients of the monic polynomial. Its real
Jacobian is $|\Delta(\widetilde W)|^2$ by the complex
Vandermonde determinant, and the multiplicity is $n!$
off the discriminant. Thus the entire positional
integral on the indicated coefficient box, before
the exponential, is bounded by
\begin{equation}\label{eq:boxvolume}
        C A^{-n(n+1)/2}(1+j)^{C'} A^{-n/2}
                       \ll (1+j)^{C'} V_n(A).
\end{equation}
Indeed there are $n$ thin imaginary directions and
\eqref{eq:Vlarge} gives the last bound.

These are bounds by measurable sets of torus lists
alone. For each $j$ use the coefficient box together
with \eqref{eq:edgeupper} with $E$ replaced by $j$,
and the indicated depth restriction. Integrating in
depth and summing over the levels as before, the ratio
to \eqref{eq:S} is $O((1+j)^{C'}\e^{-c_2j})$.
Integration over centres costs only a bounded factor
since the matched start is in the centre disc enlarged
by $o(h)$. Thus the contribution from unbounded $j$
is controlled by a summable tail.

For bounded $j$, multiply the imaginary parts of all
the coefficients by $\sqrt A$ in the volume calculation.
In this fixed box the part with two $\widetilde W_i$
within $\delta$ of each other has volume tending to
zero as $\delta\downarrow0$ after taking the limit
superior in $A$. Indeed every limit point as $A\to\infty$,
$\delta\to0$ has real coefficient vector on the
discriminant of real monic polynomials. This is a
null set since the discriminant polynomial is not
identically zero. Use compactness and neighbourhoods
of that null set. For $n=1$ there is no such exception.
Off it the roots vary with the coefficients with
uniformly bounded derivatives, up to a permutation,
by separation and the implicit function theorem.
Thus \eqref{eq:smallcoeff} gives a matching with
\begin{equation}\label{eq:fineroot}
           |\widetilde W_i-W_i|=o(A^{-1/2}),\qquad
           |\widetilde u_i-u_i|=o(1/A).
\end{equation}

For the good part of the upper bound, the enlarged
torus count now has precisely the tolerances allowed
at the end of Section~\ref{sec:boundary}. The matching
is simultaneous for the whole group. In fact in this
region only the isolated point can have all its
neighbours near $-1$ as seen from itself. For the lower
bound use the torus configurations of bounded scaled
coordinates with separated tangential positions, away
from the depth and radial boundaries. Equations
\eqref{eq:smallcoeff}--\eqref{eq:fineroot} hold in
that direction by the same coefficient estimate.
These sets exhaust the mass by \eqref{eq:edgecost}
and \eqref{eq:gue}. We have proved \eqref{eq:flatmain}
and the positional laws for $A\to\infty$.

\subsection{The other marks}

For every fixed $i$ required in Theorem~\ref{thm:free},
the change of $X_i$ at a common point is
$O(R_+^i\epsilon)=o(\Omega)$ by \eqref{eq:close}
and $\epsilon=o(\hF)$. The latter estimate follows
for $h\ge1/D$ from $\hF\ll D^{-1}$, and for smaller
$h$ from $\hF\ll Z_+^{-(m-1+s)}$. Changing to the
matched start costs $o(RH/D)=o(\Omega)$ by
\eqref{eq:control}. The reference centring at the end
of Section~\ref{sec:free} depends only on the unchanged
level once the start is translated vertically. The error
in \eqref{eq:fitnodes} holds on the matched compact
sets in both problems. Hence the centred variables
in \eqref{eq:free} differ by $o(1)$ there. The weighted
comparison of Section~\ref{sec:roots} proves the joint
law. Equations \eqref{eq:Bfactor}--\eqref{eq:Bformula}
prove the germ statement directly in height. The
proofs of Theorems~\ref{thm:crit} and \ref{thm:common}
now apply to the actual height functions. In particular
the latter proof uses their own fitted positions,
not the perturbation bound \eqref{eq:fineroot} at
the much finer fluctuation scale.

For $c\to0$ the bounds on bad cells and
Proposition~\ref{prop:geometry} show that rotation
is negligible throughout the range of $R_+$ considered
in this section.

\section{Arbitrarily small radii}\label{sec:tiny}

We now take $R_+>C_{13}N$ with $C_{13}$ a sufficiently
large fixed constant. Then $Z_+\asymp1/h$, $A=o(1)$
and $D^B=Z_+^{o(1)}$ for every fixed $B$. In particular
\begin{equation}\label{eq:Ssmall}
       \cS\asymp D^{m-1}R^m h^d
                  \exp(-J_m(s,t+\ii\phi))\gg Z_+^{-d-1}
\end{equation}
for $C_{13}$ large, by \eqref{eq:variation},
\eqref{eq:Jlimit} and \eqref{eq:S}. Now the desired
accuracy is polynomial in $Z_+$. Use
Lemma~\ref{lem:kernel} with $Q=W=0$, the same
$\epsilon=o(\hF)$ with $M\epsilon\to\infty$, and
arbitrarily large powers of precision. Equations
\eqref{eq:jetdensity} and \eqref{eq:Fourierheight} apply
on the full fixed rectangle. Keep \eqref{eq:precision}
and $\sup |g|\ll R_+$ on good cells by
Section~\ref{sec:input}, with exceptional probability
smaller than any prescribed inverse power of $Z_+$.
We no longer impose Lemma~\ref{lem:control} in height.
The number of indices per cell is $O(R_+)$ by Jensen
and distinct levels in a fixed dilation of the $h$-disc
are impossible since $hR_+=o(1)$. In particular all
qualifying starts on good cells are flat.

\subsection{More than $m$ indices}

If there are at least $m+1$ indices within $2h$ of
$w_0$ in height, the torus functions in the comparison
must satisfy, for some level $z$,
\begin{equation}\label{eq:manytiny}
  |(\widetilde g-z)^{(i)}(w_0)|
        \ll R_+^{C_1}h^{\min(m,m+1-i)},\qquad 0\le i\le m .
\end{equation}
This follows from \eqref{eq:jetbox} with $m+1$ roots,
then \eqref{eq:close} with $\epsilon=o(RH h^m)$.
There are $O(R_+)$ choices for $z$. By the fixed
block of Lemma~\ref{lem:block} the density is uniformly
bounded. Multiply the box volumes, allow for the
count $O(R_+)$, and integrate as in \eqref{eq:centres}.
The resulting upper bound is
\[
              O(R_+^{C_2} h^{d+2m}).
\]
Indeed the list of powers of $h$ in the radii is
$m,m,m-1,\ldots,1$, each counted twice in the volume,
and we divide by $h^2$. This is $o(\cS)$ by
\eqref{eq:Ssmall}. The additive errors of the comparison
are also negligible. On the remaining part we need
count at most $m$ starts for each centre.

\subsection{Restoring the controls at the centre}

It suffices to impose the controls \eqref{eq:control}
and \eqref{eq:far} just at the centre $w_0$ through
a sufficiently high fixed order, with fixed slack in
the thresholds and the right cutoff. On each fixed
dilation of the $h$-disc, Cauchy's estimates using
the bound on the rectangle give variation
$O_i(R^i R_+h)=o(1)$ for $X_i$. Thus the controls
at the centre imply the local bounds needed in
Proposition~\ref{prop:geometry} and in the matching.
The reason for imposing them only there is that we can
now price a failure of control together with the presence
of the group.

Suppose a control fails at the centre in height and
there are $m$ indices of level $z$ within $2h$.
By \eqref{eq:close} the corresponding control at the
centre fails at half the threshold on all matching
good torus cells. Write
$\widetilde B=1+\sup|\widetilde g|$ on the fixed
enlargement on the torus. Divide $g-z$ in height by
the $m$ linear factors. On the disc of radius $3h$
the quotient is
\[
            g^{(m)}(w_0)/m!+O(hR_+)
\]
by \eqref{eq:simplex} for the roots and the variable
point and Cauchy's estimate for $g^{(m+1)}$.
Also $|g^{(m)}(w_0)|\ll \widetilde B+1$ by
\eqref{eq:close}. Restore the factors, apply Cauchy's
estimate and use \eqref{eq:close} again. We obtain
\begin{equation}\label{eq:tinybox}
   |(\widetilde g-z)^{(i)}(w_0)|
           \ll (\widetilde B+RH)h^{m-i},\qquad 0\le i<m .
\end{equation}
Indeed $\epsilon=o(RH h^m)$ and $(R_+h)^i$ is bounded.
There are $O(\widetilde B+RH)$ possible levels.

Use the fixed block of Lemma~\ref{lem:block} as in
Lemma~\ref{lem:bad}. Its contribution to $X_i$ is
$O_i(R^i)=o(H)$, so the complement alone fails the
control at a quarter of the original threshold.
The variable $\widetilde B$ is bounded by a constant
times its counterpart on the complement, with all
fixed moments bounded. Conditional on that complement
the box volumes supply $h^{m(m+1)}$ times a fixed power
of the controlling variable plus $RH$. The probability
of failure on the complement is $O(\exp(-A_0N))$ with
any prescribed $A_0$ by the choice of the initial
thresholds. Cauchy--Schwarz absorbs the moments and
the polynomial losses in $D$. Thus the count from
these images, after centre integration, is
$O(h^d\e^{-A_1N})$ up to negligible comparison errors,
for $A_1$ as large as needed. It was important to
bound the count by $m$ first. An extra factor $R_+$
here could be arbitrarily large relative to $\e^{A_1N}$.

\subsection{The same matching as at ordinary radii}

For the upper comparison the remaining centres satisfy
the local controls. For the lower comparison start with
typical torus groups satisfying them with slack.
On the torus the exceptions cost $O(h^d\e^{-A_1N})$
by Lemma~\ref{lem:bad}. The controls pass locally to the
matched functions by \eqref{eq:close} and the variation
bound above. The proof for bounded $A$ in
Section~\ref{sec:roots} applies in both directions,
including the factor bound and simplicity on separated
sets. In moving to the matched start the extra
coordinates change by $O_i(R^iR_+ h)=o(\Omega)$ on
these cells. Thus the argument of Section~\ref{sec:edges}
for the free coordinates and the critical points also
applies.

This completes the flat laws for arbitrary $h$ in
\eqref{eq:sharp}. Rotation in this last range is
negligible by the initial exceptional bound and the
second moment. We have proved Theorem~\ref{thm:sharp}
under \eqref{eq:sharp} and the separate assertion
\eqref{eq:rotmain} under $D=o(L)$. The relative
comparisons transfer \eqref{eq:logistic} and
\eqref{eq:secondwindow} with exactly the same centres
as in the random model.

\section{A larger range for the exponential rates}
\label{sec:cost}

We finish the proofs in height. Suppose $c\asymp1$.
For rotation the equivalent already holds if $D=o(L)$.
We first bound the flat count from above in this range,
then obtain a lower bound under \eqref{eq:weak}.
The last step will reach \eqref{eq:frac} by keeping
only a fixed number of inequalities from the comparison.

\subsection{Upper bound by a single linear test}

At a flat start on a good cell, $|z|\ll T$ by
Proposition~\ref{prop:geometry} and \eqref{eq:jetatstart}
holds. In particular the shifted derivatives through $n$
at the start differ from $R^jz$ by $O(RhH)$.
Use the coincident tilt there, with bounded coefficients
in the shifted variables divided by $q$. Its value
changes by $O(NRh)=o(N)$ from the target. The cost
at the target is at least $N(C_m-o(1))$ by
Lemma~\ref{lem:moving}. We explain how to take this
test at finitely many positions.

On the rectangle in the good-cell bounds take a square
grid of mesh $D^{-3}$, retaining a margin of one mesh
around the possible starts. The derivatives of the
coordinates are $O(RH)$ there. Move to the nearest
grid point, and use the coincident tilt for its abscissa
and the same $z$. This still gives excess over the
log integral at least $N(C_m-o(1))$. By
\eqref{eq:precision} and \eqref{eq:psijet} we can
replace the exact variables by the short sum. There
are at most polynomially many grid points and possible
levels. At each one apply \eqref{eq:weights} at zero
frequency, with $\mathcal U$ taken at the grid point.
On the event in question $|Q|\ll N$ and
$E_{2k}(Q)\sim\e^Q$, while the normalized mean is
$1+o(1)$. Thus the desired upper bound for the
probability follows by positivity and summation.
The good-cell count is $O(N)$ by Section~\ref{sec:input}.
With \eqref{eq:centres}, or with unit cells, the
remaining losses are polynomial, and the bad cells
have arbitrarily high exponential cost. Therefore
\begin{equation}\label{eq:weakupper}
                   \rho_{\rm f}\le\exp(-N(C_m-o(1))).
\end{equation}
This proves the last assertion of Theorem~\ref{thm:sharp}
for $c\ge c_*+\eps$ by comparison to \eqref{eq:Rot}.

\subsection{Lower bound by returning to one level}

Let $w_0=s+2h$, $z=t+\ii\phi$ and take the first $m$
coordinates of \eqref{eq:jettransfer}, through order $n$.
Use the exact coincident optimizer at $w_0,z$, applied
to the short sum for the weight. Take the box
\begin{equation}\label{eq:weakbox}
    |\mathcal U_0-z|\le u_0,\quad
    |\mathcal U_i|\le u_0\quad(1\le i\le n),\qquad
    u_0=\frac{\min(q,RH h^m)}{C_{15}}
\end{equation}
with a sufficiently large fixed $C_{15}$. Under
$\nu_*$ its mass is at least an inverse power of $D$.
Indeed the box has polynomial volume, and in shifted
coordinates its displacements are $O(R^n u_0)=o(\Omega)$.
The tilted density at all these points is bounded below
by a positive constant times $\Omega^{-2m}$ in those
coordinates, by Proposition~\ref{prop:clt}. The proof
applies directly to the short sum. The block used for
the density is retained up to a vanishing higher-harmonic
error, and the omitted terms change the tilted mean
and covariance by an arbitrarily small inverse power
of $D$ by the local bounds in \eqref{eq:psijet}.
For example the tails of the means at the omitted primes
are bounded by the sum of the products of the local
coordinate and exponent bounds, using zero untilted
means. For the covariance use squared coordinate bounds
there. The omitted higher powers at retained primes
have arbitrarily small absolute sum with the prescribed
finite derivatives, also after fixed polynomial losses.
The limiting Gaussian density is positive at zero.

Here we work with the projection to the first $m$
coordinates of \eqref{eq:jettransfer}. Projecting the
measures restricts their Fourier transforms to the
corresponding subspace. The density bounds follow from
the same block argument with $J=n$.

Under \eqref{eq:weak}, $Mu_0\to\infty$, since
$RH h^m\asymp D^{-(m-1)(1-s)}$. Choose
$\epsilon=o(u_0)$ with $M\epsilon\to\infty$.
Compare the two \emph{weighted} measures directly by
the proof of Lemma~\ref{lem:kernel} before removal
of the weights. Equations \eqref{eq:jetdensity}
and \eqref{eq:Fourierheight} give its hypotheses.
The enlarged box in height still has at least inverse
polynomial mass under $\nu$. The exponent varies by
$O(R^n u_0/q)=O(R^n)=o(N)$ on that box. This variation
is allowed here, although it need not be small in a
relative estimate. Its centre gives
\[
             Q-\Psi=J_m(s+2h,z)+o(1)=N(C_m+o(1))
\]
by \eqref{eq:psijet} and Lemma~\ref{lem:moving}.
We have $E_{2k}(Q)\sim\e^Q$ on the enlarged box. Removing
the weight gives probability at least
$\exp(-N(C_m+o(1)))$ in height. Discarding the bad
cells preserves this bound.

On these cells \eqref{eq:precision} gives the same
bounds for $g$ with radii $(1+o(1))u_0$. Hence
\[
       g^{(m)}(w_0)=-R^m z+O(H+R^m u_0),\qquad
       \sup_{|v|\le h}|g^{(m+1)}(w_0+v)|\ll R^{m+1}H
\]
by the definition and bounds of $X_i$. On $|v|=h/4$
the term of degree $m$ in $g(w_0+v)-z$ has modulus
asymptotic to $RH(h/4)^m/m!$. The lower terms cost
$O(u_0)$ and the remainder is a proportion $O(R^m h)=o(1)$
of the term of degree $m$. Choose $C_{15}$ large enough.
Rouch\'e gives $m$ indices in the disc. Each lies in the
real strip and qualifies as flat. We can omit translations
within a fixed distance of the vertical endpoints at
probability cost $O(1/Y)$. Each index serves for a set
of translations of length at most $h/2$. This proves
the lower bound matching \eqref{eq:weakupper} on the
logarithmic scale under \eqref{eq:weak}.

The extra condition in \eqref{eq:weak} enters here
through the value coordinate of a small Taylor box.
For relative counts the difficulty is different. The
radial margin at the cluster of neighbours must still be
resolved after a perturbation. The sufficient scale
$\hF$ in \eqref{eq:sharp} comes from the last thin
coefficient in \eqref{eq:smallcoeff}. We next enlarge the range
for the rates, leaving the hypotheses for the equivalents unchanged.

\subsection{A small fixed fraction of the logarithm}
\label{sec:fraction}

We now pass from \eqref{eq:weak} to \eqref{eq:frac}.
This distinction will matter for the size of the critical
values in the next section. Put
\[
           d_1=D/L,\qquad d_2=D^{(m-1)(1-s)}/L^s .
\]
We use the following elementary observation. Suppose a
fixed inequality holds eventually along every sequence
with $D,Y\to\infty$ and $\max(d_1,d_2)\to0$.
There is then a fixed $\kappa>0$ such that it holds for
all sufficiently large $D,Y$ with
$\max(d_1,d_2)\le\kappa$. Otherwise, for each integer
$j\ge1$ take a failure with $D,Y\ge j$ and
$\max(d_1,d_2)\le1/j$. The same applies to $d_1$ alone.
All sequences here are subject to the fixed conditions
on intervals and the compact range of $c$.
A finite set of inequalities is allowed. This
observation alone would only give a fixed accuracy in
a limiting formula, so we apply it before evaluating
the rate.

For rotation we already have \eqref{eq:rotmain} when
$d_1\to0$. Use the observation on
$\cR/2\le\rho_{\rm r}\le2\cR$. The rate of $\cR$ was
computed on the torus, with no dependence on $Y$.
This proves the required rate for $d_1\le\kappa$.

For the flat rate fix the constants in the preceding
proof, including the orders of truncation and the
constant $K$ in \eqref{eq:weights}. In defining the
good cells prescribe a failure probability at most
$\exp(-A_6 N)$ with $A_6>4(C_m+1)$. Keep a sufficiently
large fixed power of precision in \eqref{eq:precision}.
Goodness requires the normalized logarithm on the
enlarged rectangle, this precision for the prescribed
derivatives, the bound for $\sup|g|$ in Section~\ref{sec:input}
and the bounds of Lemma~\ref{lem:control}. All are
defined by the same conditions throughout the range.
For $d_1\to0$ the failure probability bound holds
eventually, and the masses of the measures $\nu$ for
all the grid tests in the upper bound are at most
two, by \eqref{eq:Fourierheight} at zero. This last assertion
is one inequality on a maximum, even when including
the additional grid of Section~\ref{sec:criticalvalues}.
Neither the definition of $\nu$ nor that of a good
cell uses the auxiliary order $k_0$. Thus these
two bounds hold for $d_1\le\kappa$ with $\kappa$ small
enough. On good cells the estimates in the upper bound,
including \eqref{eq:psijet} on the torus and the
approximation of $\e^Q$ at $|Q|\ll N$ by $E_{2k}(Q)$,
have errors controlled by $D$ alone. The endpoint error
is negligible since $N/L\le\kappa/R$.
Thus \eqref{eq:weakupper} holds for $d_1\le\kappa$.

For the lower bound keep the same chosen constants.
The conclusion about the enlarged box under \eqref{eq:weak}
implies, for a fixed $C_{16}$,
\begin{equation}\label{eq:doublebox}
      \nu\big(\text{box \eqref{eq:weakbox} with radii }
                             2u_0\big)\ge D^{-C_{16}} .
\end{equation}
The measure in \eqref{eq:weights} does not depend on the
smoothing radius. Thus \eqref{eq:doublebox} is a fixed
inequality and holds for $\max(d_1,d_2)\le\kappa$ after
possibly reducing $\kappa$. The change in $Q$ over
the double box is still $O(R^n)=o(N)$. Removing the
weight, discarding the bad cells and applying Rouch\'e
work as before, now with radii at most $3u_0$ for the
actual logarithm. Allow for this fixed factor in the
initial choice of $C_{15}$. The $o(1)$ in the rate
again comes from estimates independent of $Y$. This
proves Theorem~\ref{thm:price} in full.

The last calculation also works at $w_0=s+o(1/R)$
with $w_0\ge s$ and $z=eT+O(1)$ complex. Indeed the
mean equation in the shifted coordinates and its
limiting covariance are unchanged to leading order.
One may take any such fixed choices as functions of
the parameters before applying the observation above.
For later use, the conclusion up to the Rouch\'e step
is a probability at least $\exp(-N(C_m+o(1)))$ on
good cells for the inequalities in \eqref{eq:weakbox}
on the actual logarithm with radii $3u_0$.
On the torus this follows directly from the tilted
density and removal of the weight.

\section{Counting critical points with extreme values}
\label{sec:criticalvalues}

We prove Theorem~\ref{thm:criticalvalues}. Take $m=2$
so $H=RT$ and $RH=Dq$. In the estimates for cells
and the comparison in height we may put $c=1$.
The radius $h$ will not occur in the counts.

\subsection{An upper bound without specifying a phase}

First, the number of indices of zeros of $F'$ on a
unit cell has bounded second moment. Indeed Jensen's
bound with the anchor of Section~\ref{sec:exception}
applies to $F'$ itself. On a sufficiently far right
vertical line, the term of modulus
$\alpha(\log 2)2^{-\Re w}$ dominates the remainder of
the derivative of the Dirichlet series, uniformly in
the phases, by absolute convergence. This holds for
the sections, the random product and $\zeta$. For
the truncated exponential use its logarithmic derivative
in the same way and the lower bound for the exponential
there. Thus $|F'|$ at the anchor has a uniform positive
lower bound, and there are no zeros of $F'$ anywhere
to its right. By Cauchy's estimate with fixed margins,
$\log^+|F'|$ on the disc is bounded by a constant times
$1+\sup|F|$ under \eqref{eq:direct}, and by a constant
times $1+\sup|g|$ on the torus and under
\eqref{eq:loginput}. These variables have bounded second
moments by Section~\ref{sec:criterion} and its torus
counterpart in Section~\ref{sec:exception}.
On good cells we have the count bound $O(N)$ using
the logarithm. The other cells may thus be discarded
as in Section~\ref{sec:cost}, with an arbitrarily high
fixed rate in the error.

At a point counted in \eqref{eq:critlarge} on a good cell,
$g'=0$ implies $X_1=Rg$. Thus $T\le |g|\ll T$ and
$\Re w\le s+B/R$ by \eqref{eq:control}--\eqref{eq:far}.
Use the grid of positions in Section~\ref{sec:cost}
with abscissae restricted to $[s,s+B/R]$ including
both ends. Use a square grid of mesh one in the complex values
of $g$ in this annulus, allowing a bounded margin.
At the nearest grid point the pair $(g,X_1)$ differs
from $(z,Rz)$ for the chosen grid value $z$ by at
most
\[
                 O(R+RHD^{-3})=o(H).
\]
The cost of this double constraint is at least
$N(C_2-o(1))$. To verify it for arbitrary directions
of $z$, in \eqref{eq:Y} take both nodes equal at
depth $x$ from $s$. The target in units $H$ is
$\e^{Rx}(z/(RT),z/T)$, with
$\e^{Rx}|z/T|\ge1-o(1)$. The cumulant converges to
$\cF$ on compact sets by the proof of
Lemma~\ref{lem:moving}. Use \eqref{eq:power} in the
limiting direction. The optimizers stay bounded and
have nonzero leading coefficient bounded away from
zero, uniformly on the compact range in question.
The grid errors therefore cost $o(N)$.

The resulting tests, polynomially many, satisfy the
same bounds as the coincident tests in
Section~\ref{sec:jets}. In height include them in the
mass bound in Section~\ref{sec:fraction}. On the
torus use their exponential moments directly.
This proves $\rho_1'\le\exp(-N(C_2-o(1)))$.

\subsection{A prescribed critical value to relative accuracy $q$}

Put
\[
  w_0=s+R/(2D),\qquad
                 z=e(T+\lambda_0q/2)+\ii\phi .
\]
Moving the target into the required tail leaves a
margin in both \eqref{eq:critlarge} and
\eqref{eq:critclose}. Use the double box calculation
of Section~\ref{sec:fraction} at $w_0,z$ with
$u_0=\epsilon_1 q$, where
$\epsilon_1$ is sufficiently small and fixed first,
with $0<3\epsilon_1<\min(1,\lambda_0)/8$.
This is allowed in \eqref{eq:weakbox} since
$RHh^2/q\to\infty$ for $m=2$, $c=1$.
In the coordinates translated to the test height,
on good cells with probability at least
$\exp(-N(C_2+o(1)))$,
\[
         |g(w_0)-z|\le3\epsilon_1 q,\qquad
         |g'(w_0)|\le3\epsilon_1 R_+ q.
\]
Here $R_+\sim R$. The good-cell bounds give
\[
    g''(w_0)=-(e+o(1))RH,\qquad
       \sup_{|v|\le R/D}|g'''(w_0+v)|\ll R^3 H .
\]
Indeed $g''=X_2-2Rg'-R^2g$.
On $|v|=R/(4D)$ the linear term of $g'(w_0+v)$
has modulus asymptotic to $Rq/4$. The Taylor remainder
is a proportion $O(R^3/D)$ of that term.
In units of $Rq$, for large $D$ the constant term
is at most $1/7$ in modulus, the linear term at least
$1/5$ and the remainder at most $1/28$.
Rouch\'e gives exactly one zero inside, hence a simple
one, also for $F'$. The change in $g$ is $O(R^2q/D)=o(q)$
throughout the disc. At the zero $w$, put
$\delta=g(w)-eT-\ii\phi$ and $t_0=\lambda_0 q$.
Then
\[
   |\delta-e t_0/2|\le t_0/6,\qquad
         e\Re\delta>0,\qquad |\delta|\le 2t_0/3 .
\]
This gives $e\Re g(w)\ge T$ and
$|F(w)/a-1|=|\exp\delta-1|\le|\delta|+|\delta|^2\le t_0$
once $t_0\le1/2$.
The whole disc has real parts in the interval of
\eqref{eq:critclose}.

In height omit translations within a fixed margin
of the endpoints, then integrate in the translation.
Each critical point can serve for a set of translations
of length at most $R/(2D)$. On the torus use stationarity.
This gives $\rho_2'\ge\exp(-N(C_2+o(1)))$. Since
$\rho_2'\le\rho_1'$, both rates follow.

\section*{AI assistance and verification}

OpenAI Codex (GPT-6) developed the arguments, searched
the literature, wrote and reviewed the manuscript, and
prepared the sources. Lean 4.36.0 with Mathlib checked
seven elementary identities and inequalities for the
critical point calculations and five inequalities used
in the comparison of positive kernels. It also checked
fourteen algebraic steps for the first and second
displacements, including the polynomial certificates
for strict positivity, and five scalar inequalities
for the bound $s_m<3/4$. Four further checks cover
the sequential observation in Section~\ref{sec:fraction}
and three local inequalities for the critical values in
Section~\ref{sec:criticalvalues}, given the analytic
bounds there. The weighted list Jacobian
was tested on 42 configurations in exact complex
rational arithmetic. Numerical checks included the
choice of endpoint in 240 local examples, two computations
of the disc integral, and quadrature for the change of
mechanism. For degrees one through six the perturbed
integral optimization was compared with the translation
formula and the predicted corrections. There were 48 tests
of the critical point expansions in a local interpolation
model at 1,050 decimal digits of working precision.
The proofs of the analytic estimates, counts and
limiting laws are given in the text and have not been
formalized. No part of this manuscript has been
verified by a human reader.

\phantomsection

\end{document}